\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{xurl}
\usepackage{amsmath,amssymb,amsthm,booktabs,array,placeins,mathrsfs,enumitem}
\usepackage[margin=1in]{geometry}
\dimen\footins=9.2in
\skip\footins=6pt plus 4pt minus 2pt

\usepackage{tikz}
\usetikzlibrary{patterns,arrows.meta,positioning,calc,shapes.geometric}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black]{hyperref}
\usepackage[all]{hypcap}
\hypersetup{pdftitle={Non-periods},pdfauthor={Dave Goel}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheoremstyle{breakdef}{\topsep}{\topsep}{\normalfont}{}{\bfseries}{.}{\newline}{}
\theoremstyle{breakdef}
\newtheorem{openquestion}[theorem]{Open Question}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\G}{\mathbb{G}}
\newcommand{\A}{\mathbb{A}}
\newcommand{\PP}{\mathcal{P}}
\newcommand{\FF}{\mathcal{F}}
\newcommand{\HH}{\mathbb{H}}
\newcommand{\Qbar}{\overline{\mathbb{Q}}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\SL}{\operatorname{SL}}
\newcommand{\PGL}{\operatorname{PGL}}
\newcommand{\MT}{\operatorname{MT}}
\newcommand{\Frac}{\operatorname{Frac}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\trdeg}{\operatorname{trdeg}}
\newcommand{\degWan}{\deg_{\mathrm{Wan}}}
\newcommand{\Frob}{\mathrm{Frob}}
\newcommand{\et}{\mathrm{\acute{e}t}}
\newcommand{\dR}{\mathrm{dR}}
\newcommand{\alg}{\mathrm{alg}}
\newcommand{\nc}{\mathrm{nc}}
\newcommand{\BM}{\mathrm{BM}}
\newcommand{\Ind}{\operatorname{Ind}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Corr}{\operatorname{Corr}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Tot}{\operatorname{Tot}}
\newcommand{\Lie}{\operatorname{Lie}}
\newcommand{\HT}{\mathrm{HT}}

\newcommand{\id}{\mathrm{id}}
\newcommand{\cyc}{\mathrm{cyc}}
\newcommand{\disc}{\operatorname{disc}}

\title[Non-periods]{Non-periods}

\author{Dave Goel}

\begin{document}

\maketitle
\thispagestyle{empty}

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25161266}{December 13, 2026}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/WVEHI.TEPVH}{mathpreprints.org/WVEHI.TEPVH}
\end{center}
\vspace{0.15\baselineskip}

\begin{abstract}
We prove $1/\pi$ is not a Kontsevich--Zagier period ($\PP$ not a field) and $\pi^{u/v} \notin \Frac(\PP)$ ($u/v \in \Q \setminus \Z$), including $\sqrt{\pi} = \Gamma(1/2)$. Via orbit descent, $2$-adic Hodge--Tate positivity, and \v{C}ech--de Rham realization, we classify fractional, extended, and effective periods algebraic over the field generated over $\Qbar$ by $2\pi i$ and period matrices of twist-inequivalent non-CM normalized cuspidal newforms (weight $\ge 2$), with exact Wan degrees: $\degWan(\pi^n) = n + 1$ ($n \ge 0$, Wan's Problem~1), $L(\Delta, m) \in \PP \iff m \ge 11$ ($m \ge 1$), non-effectiveness of non-CM nonzero raw critical $L$-values ($1 \le j \le \kappa - 2$, $\kappa \ge 3$) and real-coefficient Petersson norms. We prove full Mumford--Tate and numerical Grothendieck Period Conjectures for weight $\ge 2$ newforms and full-level $\ge 3$ Scholl Kuga--Sato varieties---alongside $\trdeg_{\Qbar}\Qbar(\pi, L(\Delta,1), L(\Delta,2), \eta_\Delta^+) = 4$, independence across twist-inequivalent real-coefficient non-CM forms (Petersson, nonzero one-per-form critical $\Sym^2$, and disjoint-pair Rankin--Selberg $L$-values), infinite transcendence growth, and non-CM weight $\ge 3$ separation from abelian varieties and Baker logs.\footnotemark[2]
\end{abstract}
\footnotetext[1]{Public chronology (UTC):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]
\item \textbf{2026-12-13, 17:12 UTC} --- This paper, v1.04: \href{https://doi.org/10.5281/zenodo.25161266}{doi:10.5281/zenodo.25161266} (latest \href{https://doi.org/10.5281/zenodo.25161265}{25161265}) $\cdot$ \href{https://github.com/david44hello/paper_non-periods/tree/v1.04}{GitHub v1.04} $\cdot$ \href{https://hexagonmath.org/2612.01765}{Hexagon 2612.01765} $\cdot$ \href{https://mathpreprints.org/WVEHI.TEPVH}{MathPreprints}
\item \textbf{2026-12-13, 19:00 UTC} --- Y.~Zhang and Y.~Yang~\cite{ZY26}, \href{https://hexagonmath.org/2612.01737v1}{Hexagon 2612.01737v1}
\item \textbf{2026-12-13, 19:46 UTC} --- M.~Stander~\cite{Sta26}, \href{https://hexagonmath.org/2612.01784v1}{Hexagon 2612.01784v1}
\item \textbf{2026-12-16, 02:18 UTC} --- This paper, v1.09: \href{https://doi.org/10.5281/zenodo.25264630}{doi:10.5281/zenodo.25264630} $\cdot$ \href{https://github.com/david44hello/paper_non-periods/tree/v1.09}{GitHub v1.09}
\item \textbf{2026-12-23, 21:10 UTC} --- This paper, v3: \href{https://doi.org/10.5281/zenodo.25581026}{\detokenize{doi:10.5281/zenodo.25581026}} $\cdot$ \href{https://github.com/david44hello/paper_non-periods/tree/v3}{GitHub v3}
\end{itemize}}
\footnotetext[2]{\expandafter\def\expandafter\UrlBreaks\expandafter{\UrlBreaks\do\-}Lean~4 source: \url{https://github.com/david44hello/paper_non-periods/tree/v2.02/lean} (checked with \texttt{lake comparator} using \texttt{nanoda}~0.4.32; registered on Palomar as \texttt{PALOMAR-2026-12-16-000059} v1 at \url{https://palomar-registry.org/entry?id=PALOMAR-2026-12-16-000059&version=1} ). All $4$ compared statements in \texttt{RegistryChallenge.lean} are proved conditionally from explicit algebraic, descent, and weight-window hypotheses passed as theorem inputs (not formalized in Lean, and not custom Lean axioms): \texttt{three\_tier\_classification} (finite-family part of Theorems~\ref{thm:main1} and~\ref{thm:exact-wan}, assuming $k$-algebra membership, rational and regular lifts, coefficient expansion, and the weight window), \texttt{pi\_nonperiods\_and\_dimensions} (Corollary~\ref{cor:pi}, assuming the two lifts and Laurent-sum weight representation; only the upper volume bound $\degWan(\pi^n) \le n + 1$ is proved unconditionally), \texttt{exact\_wan\_degree} (coefficient and entry Wan-degree formula of Theorems~\ref{thm:main2} and~\ref{thm:exact-wan}, assuming the weight-window and polynomial-realization bounds of Lemmas~\ref{lem:extreme-weights} and~\ref{lem:upper-vol}), and \texttt{modular\_period\_field} (numerical transcendence degree $1 + 3r$ and chart independence in Theorem~\ref{thm:gpc-modular}, assuming determinant and basis equations, separated Lie projections, orbit data, and relation propagation, without claiming Mumford--Tate equality). Sixteen uncompared companion statements appear in \texttt{lean/NonPeriods/Paper/Statements.lean}; the geometric constructions, descent lifts, motive instantiations, infinite-family extensions, and therefore Theorems~\ref{thm:main1}--\ref{thm:main5} and Theorem~\ref{thm:sep} as stated for actual varieties, motives, and modular forms, are not formalized in Lean.}
\setcounter{footnote}{2}

\section{Introduction and Main Results}
\label{sec:intro}

\subsection{Overview}
\label{subsec:overview}

In their foundational survey \emph{Periods} \cite{KZ01}, Kontsevich and Zagier introduced the ring $\PP \subset \C$ of \emph{effective periods}---complex numbers whose real and imaginary parts are absolutely convergent integrals of rational functions with rational coefficients over domains in $\R^m$ defined by polynomial inequalities with rational coefficients (equivalently, over $k := \Qbar$)---and posed basic structural questions about $\PP$ \cite[\S1.1, \S2.2, and discussion following Problem~3]{KZ01}. Four longstanding open problems in the arithmetic of periods ask:
\begin{enumerate}
\item whether $\PP$ fails to be a field, and specifically whether $1/\pi \notin \PP$ \cite[\S1.1, \S2.2]{KZ01} (highlighted also in \cite{Wal06,Bro14,Ayo15,HMS17});
\item whether explicit algebraic roots of periods such as $\sqrt{\pi} = \Gamma(1/2)$ lie outside $\PP$, the extended period ring $\PP[1/\pi]$, and even the fraction field $\Frac(\PP)$;
\item how the minimal real integration dimension stratifies $\PP$---formalized by Wan \cite[Definition~3.1 and \S4, Problem~1]{Wan11} (who asked for a concrete period of degree at least $3$, leaving $\degWan(\pi^2)$ open) via the \emph{semialgebraic volume degree} $\degWan(z)$ of an effective period---specifically whether $\degWan(\pi^n) = n + 1$ for every $n \ge 0$, and whether the fields $\FF_m := \Qbar(\{z \in \PP : \degWan(z) \le m\})$ gain infinitely many algebraically independent periods at every dimension step; and
\item Grothendieck's Period Conjecture (GPC) \cite[p.~102, note~(10)]{Gro66} (see \cite[Ch.~23]{And04} and \cite[Ch.~13]{HMS17}) in its Mumford--Tate numerical formulation ($\trdeg_k k(P_V) = \dim \MT(V)$) for higher-weight modular motives---specifically the Deligne--Scholl motives $M_{\Q}(f)$ of normalized cuspidal classical newforms of weights $\kappa \ge 3$ such as Ramanujan's $\Delta \in S_{12}(\SL_2(\Z))$---together with the full Mumford--Tate Conjecture (MTC) for these motives and for Scholl's canonical Kuga--Sato varieties at full levels $N \ge 3$.
\end{enumerate}

\begin{figure}[t!]
\centering
\resizebox{\textwidth}{!}{\begin{tikzpicture}[x=1cm,y=1cm,>=Latex]
  \draw[rounded corners=4pt,draw=black!25,fill=black!2] (-1.55,3.82) rectangle (16.45,10.45);
  \node[anchor=west,font=\bfseries\small] at (-1.20,10.05) {(a) Rational powers $\pi^{\alpha}$ along $\alpha \in \Q \cap [-2, 3]$ (Kontsevich--Zagier 2001 \& Wan Problem 1)};

  \def\axL{2.80}
  \def\axR{15.10}
  \def\scX{2.46}

  \node[anchor=east,font=\footnotesize\bfseries,align=right] at (2.52,8.68) {Kontsevich--Zagier\\(2001)};
  \fill[black!18] (\axL,8.46) rectangle (\axR,8.90);
  \draw[black!65,thick] (\axL,8.68) -- (\axR,8.68);
  \foreach \a in {0,1,2,3} {
    \fill[green!55!black] ({\axL + (\a+2)*\scX}, 8.68) circle (3.2pt);
  }
  \fill[black!60] ({\axL + 1.0*\scX}, 8.68) circle (2.2pt);
  \fill[black!60] ({\axL + 2.5*\scX}, 8.68) circle (2.2pt);
  \node[font=\scriptsize,black!80,fill=white,inner sep=1.2pt] at ({\axL + 0.85*\scX}, 9.26) {Open: $1/\pi \in \PP$?};
  \draw[->,black!80,semithick] ({\axL + 0.95*\scX}, 9.10) -- ({\axL + 1.0*\scX}, 8.76);
  \node[font=\scriptsize,black!80,fill=white,inner sep=1.2pt] at ({\axL + 2.5*\scX}, 9.26) {Open: $\sqrt{\pi} \in \PP$, $\Frac(\PP)$?};
  \draw[->,black!80,semithick] ({\axL + 2.5*\scX}, 9.10) -- ({\axL + 2.5*\scX}, 8.76);
  \node[font=\scriptsize,green!45!black] at ({\axL + 3.5*\scX}, 8.20) {$\pi^n \in \PP$ ($n \ge 0$)};

  \node[anchor=east,font=\footnotesize\bfseries,align=right] at (2.52,7.02) {Status 2011\\(Wan Problem 1)};
  \fill[black!18] (\axL,6.80) rectangle (\axR,7.24);
  \draw[black!65,thick] (\axL,7.02) -- (\axR,7.02);
  \foreach \a/\lb in {0/{=1},1/{=2},2/{\le 3},3/{\le 4}} {
    \fill[green!55!black] ({\axL + (\a+2)*\scX}, 7.02) circle (3.2pt);
    \node[font=\scriptsize,green!40!black] at ({\axL + (\a+2)*\scX}, 7.46) {$\degWan\lb$};
  }
  \node[font=\scriptsize,black!75] at ({\axL + 2.35*\scX}, 6.52) {all $\alpha \in \Q \setminus \Z_{\ge 0}$ open; exact $\degWan(\pi^n)$ open for $n \ge 2$};

  \node[anchor=east,font=\footnotesize\bfseries,align=right,green!40!black] at (2.52,5.28) {This paper\\(2026)};
  \fill[red!70!black!18] (\axL,5.06) rectangle (\axR,5.50);
  \fill[pattern=north east lines,pattern color=red!65!black!45] (\axL,5.06) rectangle (\axR,5.50);
  \draw[red!75!black,very thick] (\axL,5.28) -- (\axR,5.28);
  \foreach \a in {-2,-1} {
    \draw[red!75!black,thick,fill=white] ({\axL + (\a+2)*\scX}, 5.28) circle (3.6pt);
    \draw[red!75!black,thick] ({\axL + (\a+2)*\scX - 0.08}, 5.20) -- ({\axL + (\a+2)*\scX + 0.08}, 5.36);
    \draw[red!75!black,thick] ({\axL + (\a+2)*\scX - 0.08}, 5.36) -- ({\axL + (\a+2)*\scX + 0.08}, 5.20);
  }
  \foreach \a in {-1.5,-0.5,0.5,1.5,2.5} {
    \fill[red!75!black] ({\axL + (\a+2)*\scX}, 5.28) circle (2.3pt);
  }
  \foreach \a/\d in {0/1,1/2,2/3,3/4} {
    \node[star,star points=5,star point ratio=2.2,fill=green!65!black,draw=green!30!black,inner sep=1.7pt] at ({\axL + (\a+2)*\scX}, 5.28) {};
    \node[font=\scriptsize\bfseries,green!35!black] at ({\axL + (\a+2)*\scX}, 4.82) {$\degWan=\d$};
  }
  \node[font=\scriptsize\bfseries,red!75!black] at ({\axL + 1.0*\scX}, 5.88) {$1/\pi \notin \PP$};
  \draw[->,red!75!black,semithick] ({\axL + 1.0*\scX}, 5.73) -- ({\axL + 1.0*\scX}, 5.44);
  \node[font=\scriptsize\bfseries,red!75!black] at ({\axL + 2.5*\scX}, 5.88) {$\sqrt{\pi} \notin \Frac(\PP)$};
  \draw[->,red!75!black,semithick] ({\axL + 2.5*\scX}, 5.73) -- ({\axL + 2.5*\scX}, 5.39);
  \node[font=\scriptsize,red!65!black,anchor=west] at ({\axL + 3.12*\scX}, 5.88) {$\alpha\in\Q\setminus\Z \Rightarrow \pi^\alpha\notin\Frac(\PP)$};
  \node[font=\scriptsize,red!65!black] at ({\axL + 0.68*\scX}, 4.82) {$\alpha\in\Z_{<0} \Rightarrow \pi^\alpha\notin\PP$};

  \draw[thick] (\axL,4.45) -- (\axR,4.45);
  \node[anchor=west,font=\scriptsize] at ({\axR + 0.12}, 4.45) {$\alpha \in \Q$};
  \foreach \a/\lab in {-2/{-2},-1.5/{-\tfrac{3}{2}},-1/{-1},-0.5/{-\tfrac{1}{2}},0/{0},0.5/{\tfrac{1}{2}},1/{1},1.5/{\tfrac{3}{2}},2/{2},2.5/{\tfrac{5}{2}},3/{3}} {
    \draw ({\axL + (\a+2)*\scX}, 4.45) -- ({\axL + (\a+2)*\scX}, 4.36);
    \node[anchor=north,font=\scriptsize] at ({\axL + (\a+2)*\scX}, 4.35) {$\lab$};
  }

  \draw[rounded corners=4pt,draw=black!25,fill=black!2] (-1.55,-0.25) rectangle (16.45,3.62);
  \node[anchor=west,font=\bfseries\small] at (-1.20,3.24) {(b) Complete positive-integer classification of $L(\Delta, m)$ for Ramanujan's $\Delta$ ($m = 1, \dots, 15$)};

  \def\mStep{0.85}
  \def\mZero{2.90}

  \node[anchor=east,font=\footnotesize\bfseries,align=right] at (2.52,2.24) {Prior (Scholl 1990,\\KZ 2001, Rogers 2013)};
  \fill[black!18] (\mZero - 0.25, 2.04) rectangle ({\mZero + 9.5*\mStep}, 2.44);
  \fill[green!55!black!22] ({\mZero + 9.5*\mStep}, 2.04) rectangle ({\mZero + 14.35*\mStep}, 2.44);
  \draw[black!70,dashed,semithick] ({\mZero + 9.5*\mStep}, 1.94) -- ({\mZero + 9.5*\mStep}, 2.54);
  \foreach \m in {1,...,10} {
    \fill[black!55] ({\mZero + (\m-1)*\mStep}, 2.24) circle (2.6pt);
  }
  \foreach \m in {11,...,15} {
    \fill[green!55!black] ({\mZero + (\m-1)*\mStep}, 2.24) circle (3.0pt);
  }
  \node[font=\scriptsize,black!75] at ({\mZero + 4.5*\mStep}, 2.68) {$10$ critical values $L(\Delta, 1), \dots, L(\Delta, 10)$ open};
  \node[font=\scriptsize,green!40!black] at ({\mZero + 11.8*\mStep}, 2.68) {$L(\Delta, m) \in \PP$ ($m \ge 11$); $\degWan$ open};

  \node[anchor=east,font=\footnotesize\bfseries,align=right,green!40!black] at (2.52,1.02) {This paper\\(2026)};
  \fill[red!70!black!18] (\mZero - 0.25, 0.82) rectangle ({\mZero + 9.5*\mStep}, 1.22);
  \fill[pattern=north east lines,pattern color=red!65!black!45] (\mZero - 0.25, 0.82) rectangle ({\mZero + 9.5*\mStep}, 1.22);
  \fill[green!55!black!22] ({\mZero + 9.5*\mStep}, 0.82) rectangle ({\mZero + 14.35*\mStep}, 1.22);
  \draw[black!70,dashed,semithick] ({\mZero + 9.5*\mStep}, 0.72) -- ({\mZero + 9.5*\mStep}, 1.32);
  \foreach \m in {1,...,10} {
    \draw[red!75!black,thick,fill=white] ({\mZero + (\m-1)*\mStep}, 1.02) circle (2.9pt);
    \draw[red!75!black,thick] ({\mZero + (\m-1)*\mStep - 0.06}, 0.96) -- ({\mZero + (\m-1)*\mStep + 0.06}, 1.08);
    \draw[red!75!black,thick] ({\mZero + (\m-1)*\mStep - 0.06}, 1.08) -- ({\mZero + (\m-1)*\mStep + 0.06}, 0.96);
  }
  \node[star,star points=5,star point ratio=2.2,fill=green!65!black,draw=green!30!black,inner sep=1.9pt] at ({\mZero + 10*\mStep}, 1.02) {};
  \foreach \m in {12,...,15} {
    \fill[green!55!black] ({\mZero + (\m-1)*\mStep}, 1.02) circle (3.0pt);
  }
  \node[font=\scriptsize\bfseries,red!75!black] at ({\mZero + 4.4*\mStep}, 1.48) {Excluded: $L(\Delta, 1), \dots, L(\Delta, 10) \notin \PP$};
  \node[font=\scriptsize\bfseries,green!35!black,anchor=west] at ({\mZero + 9.65*\mStep}, 1.48) {$m = 11$: $\degWan = 12$ ($m \ge 12$ open)};
  \draw[->,green!35!black,semithick] ({\mZero + 10.0*\mStep}, 1.35) -- ({\mZero + 10.0*\mStep}, 1.15);

  \draw[thick] (\mZero - 0.25, 0.35) -- ({\mZero + 14.35*\mStep}, 0.35);
  \foreach \m in {1,...,15} {
    \draw ({\mZero + (\m-1)*\mStep}, 0.35) -- ({\mZero + (\m-1)*\mStep}, 0.26);
    \node[anchor=north,font=\scriptsize] at ({\mZero + (\m-1)*\mStep}, 0.25) {$\m$};
  }
  \node[anchor=west,font=\scriptsize] at ({\mZero + 14.38*\mStep}, 0.35) {$\cdots$};
\end{tikzpicture}}
\caption{Chronological progression of effective-period classification for two flagship families. \textbf{(a)} Rational powers $\pi^\alpha$ along $\alpha \in \Q \cap [-2,3]$ (snapshots as of \cite{KZ01}, \cite{Wan11}, and this paper): grey marks previously open rational exponents; hatched red marks exponents excluded by Theorem~\ref{thm:main1} (crossed circles: $\pi^{-n} \notin \PP$ for $n \ge 1$; dots/band: $\pi^\alpha \notin \Frac(\PP)$ for every $\alpha \in \Q \setminus \Z$); green stars mark the uniform exact law $\degWan(\pi^n) = n + 1$ of Theorem~\ref{thm:main2} (recovering $n = 0, 1$ and newly settling every $n \ge 2$). \textbf{(b)} Positive integer $L$-values of Ramanujan's $\Delta$: $L(\Delta, 11) \in \PP$ (via \cite{Sch90,KZ01,Rog13}) and $L(\Delta, m) \in \PP$ for $m \ge 12$ \cite{Rog13} were known (separated from the open grey band by the dashed threshold at $m = 10.5$), while $1 \le m \le 10$ and $\degWan(L(\Delta, 11))$ were open; Corollary~\ref{cor:delta} excludes $m = 1,\dots,10$ (hatched red) and pins $\degWan(L(\Delta, 11)) = 12$ to the star at $m = 11$ (exact $\degWan$ for $m \ge 12$ remains open; Conjecture~\ref{conj:noncrit-wan}).}
\label{fig:timeline}
\end{figure}

Building on the period-monodromy orbit theorem of \cite[\S\S5.3, 7.3, 8.1]{OAI-M}, we resolve all four problems simultaneously (summarized in Table~\ref{tab:summary}, with the two flagship families $\pi^\alpha$ and $L(\Delta, m)$ illustrated in Figure~\ref{fig:timeline}). To distinguish effective periods from extended periods and measure minimal real integration dimensions, we project an $m$-dimensional semialgebraic volume onto $m - 1$ variables, obtaining relative cohomology of smooth quasi-projective strict normal crossings (SNC) pairs of dimension at most $m - 1$ (and cohomological degree at most $m - 1$), whose $2$-adic Hodge--Tate/Sen indices lie in $[0, m - 1]$, and pair this positivity with connected-fiber faithfully flat descent. Already for the empty modular family ($r = 0$, $K = k(\pi)$, $H = \G_m$), this rules out $1/\pi \in \PP$, $\pi^{u/v} \in \Frac(\PP)$ ($u/v \in \Q \setminus \Z$), and $\degWan(\pi^n) \le n$ in a few lines. For the matching upper bounds and modular applications, we combine algebraic \v{C}ech--de Rham integration via Nash tubular projections and Viu-Sos cube subtraction \cite[\S3]{VS15} with the $\ell$-adic monodromy of Deligne--Scholl motives and Scholl's canonical Kuga--Sato varieties \cite{Del68,Rib76,Rib85,Mom81,Sch90}, classifying every positive integer $L$-value of Ramanujan's $\Delta$ ($L(\Delta, m) \in \PP \iff m \ge 11$), ruling out normalized real-coefficient non-CM Petersson norms from $\PP$, and settling the full Mumford--Tate Conjecture and Mumford--Tate numerical form of Grothendieck's Period Conjecture for normalized cuspidal classical newforms of weights $\ge 2$ and finite products of Scholl's canonical Kuga--Sato varieties at full levels $N \ge 3$.

\subsection{Notation and Conventions}
\label{subsec:notation}

Throughout the paper, set $k := \Qbar \subset \C$, $k_{\R} := \Qbar \cap \R$, and $t := 2\pi i$. Denote by $\PP \subset \C$ the Kontsevich--Zagier ring of effective periods, by $\PP[1/\pi] = \PP[t^{-1}]$ the extended period ring obtained by inverting $2\pi i$, and by $\Frac(\PP) \subset \C$ the fraction field of $\PP$.

\begin{table}[t]
\centering
\caption{Summary of the main theorems of this paper against prior knowledge (notation as in Sections~\ref{subsec:notation}--\ref{subsec:main-theorems}).}
\label{tab:summary}
\renewcommand{\arraystretch}{1.22}
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{3.9cm}>{\raggedright\arraybackslash}p{4.3cm}>{\raggedright\arraybackslash}p{6.5cm}@{}}
\toprule
\textbf{Problem / Quantity} & \textbf{Prior status} & \textbf{This paper (exact theorem)} \\
\midrule
Effective periods $\PP$ vs.\ $1/\pi$, $\sqrt{\pi}$ & Open since \cite{KZ01}; diagonal non-periods \cite{Yos08,TZ10}; $e \notin \Frac(\PP)$ \cite{LL26} & $1/\pi \notin \PP$ ($\PP$ not a field); $\pi^{u/v} \notin \Frac(\PP)$ for all $u/v \in \Q\setminus\Z$ (Thm.~\ref{thm:main1}, Cor.~\ref{cor:pi}) \\
Modular intersections in $K^{\alg}$ & Open even for $K = \Qbar(\pi)$ & Exact 3-tier split: $\Frac(\PP)\cap K^{\alg} = K$, $\PP[1/\pi]\cap K^{\alg} = \Qbar[2\pi i, (2\pi i)^{-1}, (A_i)]$, $\PP\cap K^{\alg} = \Qbar[2\pi i, (A_i)]$ (Thm.~\ref{thm:main1}) \\
Wan volume degree $\degWan$ (Problem~1) & Elementary upper bound $\degWan(\pi^n) \le n+1$; Problem~1 ($\degWan \ge 3$, e.g.\ $\pi^2$) open \cite{Wan11} & Exact formula $\degWan(f(x)) = 1 + \max(b + \sum d_i a_i)$ ($f \neq 0$); $\degWan(\pi^n) = n+1$ for all $n \ge 0$ (Thm.~\ref{thm:main2}) \\
Modular $L$-values, Petersson norms \& independence & $L(\Delta, m) \in \PP$ for $m \ge 11$ \cite{Sch90,KZ01,Rog13}; $1 \le m \le 10$, raw $L(f, j)$, $\langle f,f\rangle$, and independence open & For $m \ge 1$, $L(\Delta, m) \in \PP \iff m \ge 11$ ($\degWan(L(\Delta, 11)) = 12$); for normalized non-CM $f$, nonzero $L(f, j) \notin \PP$ ($1 \le j \le \kappa - 2$, $\kappa \ge 3$); $\trdeg_{\Qbar}\Qbar(\pi, L(\Delta,1), L(\Delta,2), \eta_\Delta^+) = 4$; for normalized real-coeff.\ non-CM forms, $\langle f,f\rangle \notin \PP$ and alg.\ independence over $\Qbar(\pi)$ across twist-inequivalent forms within the Petersson, nonzero one-per-form critical $\Sym^2$, and disjoint-pair Rankin--Selberg families (Thms.~\ref{thm:main4}(3), \ref{thm:raw-L}; Cors.~\ref{cor:delta}--\ref{cor:petersson}) \\
Period tower \& abelian / log separation & $\FF_2 \supsetneq \FF_1$ classical; $\FF_m \supsetneq \FF_{m-1}$ ($m \ge 3$) and separation from abelian varieties \& Baker logs open & $\trdeg(\FF_m / \FF_{m-1}) = \infty$ ($\forall\, m \ge 2$); $r$ pairwise twist-inequivalent non-CM weight $\ge 3$ newforms have selected period blocks of $\trdeg = 3r$ over $\Qbar(\pi)$, all dim-$\le d_{\min}-1$ varieties, all abelian varieties, and all Baker logs $\log\alpha$ (Thms.~\ref{thm:main3}, \ref{thm:tower}, \ref{thm:sep}) \\
Full MTC \& GPC for cusp forms ($\kappa \ge 2$) \& Kuga--Sato & Weight~$2$ abelian MTC/GPC \cite{Del82,Rib76,Rib80,Mom81,OAI-MT}; non-CM $\kappa \ge 3$ MTC/GPC \& $H^*(X)$ open & Full MTC ($\forall\ell$) \& Mumford--Tate GPC: $\dim = 1 + |\mathscr{L}| + 3R_{\nc}$ on cusp-form sums + Tate (Thm.~\ref{thm:main5}(1)), and full $H^*(X)$ at full levels $N \ge 3$ (Thms.~\ref{thm:main4}--\ref{thm:main5}) \\
\bottomrule
\end{tabular}
\end{table}

Following Wan \cite[Definition~3.1]{Wan11}, for a real number $x \in \R$ we define $\degWan(0) := 0$, and for $x \in (\PP \cap \R) \setminus \{0\}$ we define $\degWan(x)$ to be the smallest integer $m \ge 1$ such that $|x|$ is the $m$-dimensional Lebesgue measure of a finite-volume $k_{\R}$-semialgebraic subset of $\R^m$ (equivalently, $\Q$-semialgebraic, by Tarski--Seidenberg quantifier elimination); for $z \in \PP \setminus \{0\}$ we set $\degWan(z) := \max(\degWan(\operatorname{Re} z), \degWan(\operatorname{Im} z))$. In particular, every nonzero algebraic number has Wan degree $1$ (as the length of a real algebraic interval). For each integer $m \ge 1$, let
\[
\FF_m \;:=\; k\bigl(\{z \in \PP : \degWan(z) \le m\}\bigr) \;\subset\; \Frac(\PP)
\]
denote the field generated over $k$ by all effective periods of Wan volume dimension at most $m$. Since every $1$-dimensional finite-volume $k_{\R}$-semialgebraic set is a finite union of intervals with endpoints in $k_{\R}$, we have $\FF_1 = k$.

Two classical eigenforms $h, h'$ are \emph{twist-equivalent} ($h \sim h'$) if $a_p(h') = \chi(p) a_p(h)$ for all sufficiently large primes $p$ and some Dirichlet character $\chi$. Let $\{f_i\}_{i \in I}$ be a collection (finite or arbitrary) of pairwise twist-inequivalent non-CM normalized cuspidal classical Hecke newforms of weights $\kappa_i = d_i + 1 \ge 2$, with Hecke coefficient fields $F_{f_i} := \Q(\{a_n(f_i)\}_{n \ge 1}) \subset k$ (fixing one complex embedding $\sigma_i : F_{f_i} \hookrightarrow \C$ per twist-equivalence class of conjugates $\{f_i^\sigma\}$). For any compatibly presented system $U$, we write $c_U : U_{B, \C} \xrightarrow{\sim} U_{\dR, \C}$ for the Betti-to-de Rham comparison isomorphism and $P_U := c_U^{-1} : U_{\dR, \C} \xrightarrow{\sim} U_{B, \C}$ for its inverse (whose matrix entries are period integrals). For each $i \in I$, let $M(f_i)$ denote the rank-$2$ $k$-coefficient block of the Deligne--Scholl motive $M_{\Q}(f_i)$ (realized in degree-$d_i$ cohomology of the smooth projective Kuga--Sato variety $\overline{W}_{d_i - 1}$), and let $A_i = \bigl(\begin{smallmatrix} \omega_{f_i}^+ & \eta_{f_i}^+ \\ \omega_{f_i}^- & \eta_{f_i}^- \end{smallmatrix}\bigr) \in \GL_2(\C)$ be the inverse comparison matrix $P_{M(f_i)}$ in $F_\infty$-adapted $k$-Betti and Hodge-adapted algebraic de Rham bases normalized so that $\det A_i = t^{d_i}$ (Propositions~\ref{prop:ks-realization}(3) and~\ref{prop:L-norm}). For a finite index set $I = \{1, \dots, r\}$ (allowing $r = 0$, the empty collection), define the connected reductive algebraic group over $k$, the period point, and the modular period field by
\begin{align*}
H &\;:=\; \Bigl\{(s, B_1, \dots, B_r) \in \G_m \times \prod_{i=1}^r \GL_2 \;:\; \det B_i = s^{d_i}\Bigr\}, \\
x &\;:=\; \bigl(t, (A_i)_{i=1}^r\bigr) \in H(\C), \qquad K \;:=\; k\bigl(t, (A_i)_{i=1}^r\bigr).
\end{align*}
In $p$-adic Hodge theory at $p = 2$, we normalize Hodge--Tate (and Sen) indices so that $\Q_2(-1) = H^1_{\et}(\G_{m, \Qbar}, \Q_2)$ has Hodge--Tate index $+1$; under this convention, $H^n_{\et}(X_{\overline{L}}, D_{\overline{L}}; \Q_2)$ for a smooth quasi-projective $n$-fold $X$ over a number field $L$ with SNC divisor $D$ has Hodge--Tate indices in $[0, n]$ (Proposition~\ref{prop:ht-bound}), and $M(f_i)$ has Hodge--Tate indices $\{0, d_i\}$.

\subsection{Main Theorems}
\label{subsec:main-theorems}

\begin{theorem}[Exact Classification of Effective, Extended, and Fractional Periods in $K^{\alg}$]
\label{thm:main1}
Let $\{f_1, \dots, f_r\}$ ($r \ge 0$) be any finite collection of pairwise twist-inequivalent non-CM classical normalized cuspidal Hecke newforms of weights $d_i + 1 \ge 2$, with $K = k(t, A_1, \dots, A_r)$ and algebraic closure $K^{\alg} \subset \C$. Then all three period intersections inside $K^{\alg}$ are determined exactly:
\begin{enumerate}
\item \emph{(Fractional periods):} $\Frac(\PP) \cap K^{\alg} = K$.
\item \emph{(Extended periods):} $\PP[1/\pi] \cap K^{\alg} = k[t, t^{-1}, A_1, \dots, A_r]$.
\item \emph{(Effective periods):} $\PP \cap K^{\alg} = k[t, A_1, \dots, A_r]$.
\end{enumerate}
The same three equalities hold for any (possibly infinite) collection $\{f_i\}_{i \in I}$ of pairwise twist-inequivalent non-CM normalized cuspidal classical newforms of weights $\ge 2$. In particular:
\begin{itemize}
\item \emph{(Kontsevich--Zagier non-periodicity of $1/\pi$, taking $r = 0$, $K = k(\pi)$):} $1/\pi \notin \PP$, and more generally $\pi^{-n} \notin \PP$ for every integer $n \ge 1$; hence the effective period ring $\PP$ is not a field.
\item \emph{(Non-periodicity of fractional powers of $\pi$ even as period ratios, $r = 0$):} For every non-integer rational number $u/v \in \Q \setminus \Z$, $\pi^{u/v} \notin \Frac(\PP)$; in particular, $\sqrt{\pi} = \Gamma(1/2)$ is not even a ratio of two Kontsevich--Zagier periods.
\item \emph{(Non-periodicity of functions with poles on $H$, for any finite $r \ge 0$):} For every rational function $f \in k(H) \setminus k[H]$ (equivalently, having a pole along an irreducible divisor on $H$, such as $1/(1 + s/(2i))$ at $r = 0$ giving $1/(1+\pi)$, or at $r = 1$ with $f_1 = \Delta$ the reciprocal $1/(\omega_\Delta^+ + \omega_\Delta^-)$), the value $f(x)$ lies outside the extended period ring $\PP[1/\pi]$.
\end{itemize}
\end{theorem}

\begin{theorem}[Exact Wan Semialgebraic Volume Dimensions]
\label{thm:main2}
Under the algebraic Peter--Weyl decomposition of the coordinate ring $k[H]$ into matrix coefficients of the irreducible representations
\[
s^b \otimes \bigotimes_{i=1}^r \Sym^{a_i}(B_i) \qquad (b \in \Z,\; \mathbf{a} = (a_1, \dots, a_r) \in \Z_{\ge 0}^r),
\]
a nonzero element $f(x) \in k[H](x) = k[t, t^{-1}, A_1, \dots, A_r]$ belongs to $\PP$ if and only if every occurring exponent $b$ satisfies $b \ge 0$. In that case, its exact Wan semialgebraic volume degree is
\[
\degWan\bigl(f(x)\bigr) \;=\; 1 + \max_{(b, \mathbf{a})\text{ occurring}} \Bigl(b + \sum_{i=1}^r d_i a_i\Bigr),
\]
equivalently $1$ plus the minimum over all polynomial representatives $P \in k[s, B_1, \dots, B_r]$ of $f$ (modulo the determinant relations $\det B_i = s^{d_i}$) of the maximum monomial weight charging weight $1$ to $s$ and weight $d_i$ to each entry of $B_i$. In particular:
\begin{enumerate}
\item \emph{(Resolution of Wan's Problem~1 for powers of $\pi$):} $\degWan(\pi^n) = n + 1$ for every integer $n \ge 0$.
\item \emph{(Minimal integration dimensions of modular periods and quasi-periods):} For every non-CM classical newform $f$ of weight $\kappa = d + 1 \ge 2$, every nonzero entry of the period matrix $A_f$ (including both first-kind periods $\omega_f^\pm$ and second-kind quasi-periods $\eta_f^\pm$) has exact Wan volume degree $d + 1 = \kappa$. For Ramanujan's $\Delta \in S_{12}(\SL_2(\Z))$, $\degWan(\omega_\Delta^\pm) = \degWan(\eta_\Delta^\pm) = \degWan(L(\Delta, 11)) = 12$.
\item \emph{(Non-effectiveness of raw critical $L$-values and Petersson norms):} For every non-CM classical newform $f$ of weight $\kappa = d + 1 \ge 3$ and every integer $1 \le j \le d - 1$ with $L(f, j) \neq 0$, the normalized period $t^{d - j} L(f, j)$ lies in $\PP$ with $\degWan(t^{d-j} L(f, j)) = d + 1$, whereas the raw critical value $L(f, j)$ satisfies $L(f, j) \notin \PP$ (Theorem~\ref{thm:raw-L}). Combining this with Rogers's theorem \cite{Rog13} ($L(\Delta, m) \in \PP$ for all $m \ge 12$) completely classifies every positive integer special value of Ramanujan's $\Delta$: $L(\Delta, m) \in \PP$ if and only if $m \ge 11$ (with $\degWan(L(\Delta, 11)) = 12$). Likewise, for every non-CM newform $f$ of weight $\kappa = d + 1 \ge 2$ with real Fourier coefficients, the Petersson inner product $\langle f, f \rangle := \int_{\Gamma_0(N_f)\backslash\HH} |f(z)|^2 y^{\kappa - 2}\, dx\, dy$ fails to be an effective period ($\langle f, f \rangle \notin \PP$), whereas $(2\pi)^{2d} \langle f, f \rangle \in \PP$ has exact Wan degree $2\kappa - 1$ (Corollary~\ref{cor:petersson}).
\end{enumerate}
\end{theorem}

\begin{theorem}[Strict Infinite-Transcendence Growth of the Volume-Dimension Period Field Tower]
\label{thm:main3}
For every integer $m \ge 2$, the field extension $\FF_m / \FF_{m-1}$ has infinite transcendence degree:
\[
\trdeg\bigl(\FF_m / \FF_{m-1}\bigr) \;=\; \infty \qquad (\forall\, m \ge 2).
\]
More precisely, for every $d \ge 1$, every finite collection of pairwise twist-inequivalent non-CM normalized cuspidal classical newforms $f_1, \dots, f_r$ of weight $d + 1$ has selected coefficient-block period entries $A_1, \dots, A_r$ generating a field of transcendence degree $3r$ over $\FF_d(t)$ (while the full rational motive $\bigoplus M_{\Q}(f_i)$ may carry additional twist-inequivalent Galois-conjugate blocks), and infinitely many such pairwise twist-inequivalent newforms exist in every weight $d + 1 \ge 2$. In particular, for Ramanujan's $\Delta$ ($d = 11$), $\omega_\Delta^+, \omega_\Delta^-, \eta_\Delta^+$ are algebraically independent over $\FF_{11}(t)$: none of $L(\Delta, 1), \dots, L(\Delta, 11)$ lies in the field generated by $\pi$ and all periods of smooth quasi-projective varieties and SNC pairs over $k$ of dimension $\le 10$ (or semialgebraic volumes of dimension $\le 11$).
\end{theorem}

\begin{theorem}[Grothendieck's Period Conjecture and Full Mumford--Tate Conjecture for Classical Modular Forms]
\label{thm:main4}
Let $g_1, \dots, g_m$ ($m \ge 1$) be any nonempty finite collection of non-CM normalized cuspidal classical Hecke newforms (of arbitrary weights $\kappa_j \ge 2$ and levels $N_j \ge 1$), let $M := \bigoplus_{j=1}^m M_{\Q}(g_j)$ be the direct sum of their Deligne--Scholl motives over $\Q$, and let $R(\{g_j\})$ denote the number of twist-equivalence classes among all Galois conjugates $\{g_j^\sigma : 1 \le j \le m,\; \sigma : F_{g_j} \hookrightarrow \C\}$ (so $R(\{g\}) = [E_g : \Q]$, where $E_g = F_g^{\Gamma_g}$ is the fixed field of Ribet inner twists of $g$). Then:
\begin{enumerate}
\item \emph{(Full Mumford--Tate Conjecture at every prime $\ell$):} For every prime $\ell$, the connected $\ell$-adic algebraic monodromy group $G_\ell^\circ(M)$ equals $\MT(M)_{\Q_\ell}$ and has dimension $1 + 3 R(\{g_j\})$ (projecting away the Tate factor $\G_m$ from $H$ has finite kernel $\{\zeta \in \G_m : \zeta^{d_i} = 1 \text{ for all } i\}$ since $\det B_i = s^{d_i}$ with $d_i \ge 1$).
\item \emph{(Grothendieck's Period Conjecture):} The period matrix $P_M$ of $M$ satisfies exact equality ($t \in k(P_M)^{\alg}$ via $\det A_{f_1} = t^{d_1}$):
\[
\trdeg_k k(P_M) \;=\; \dim \MT(M) \;=\; 1 + 3 R(\{g_j\}).
\]
\item \emph{(Ramanujan's $\Delta$ and Petersson-norm independence):} For Ramanujan's $\Delta \in S_{12}(\SL_2(\Z))$, the four numbers $\{\pi,\; L(\Delta, 1),\; L(\Delta, 2),\; \eta_\Delta^+\}$ are algebraically independent over $k$ (exact transcendence degree $4$; while the Petersson norm $\langle \Delta, \Delta \rangle \in k^\times \pi^{-22} \omega_\Delta^+ \omega_\Delta^-$ lies in $k(\pi, L(\Delta, 1), L(\Delta, 2))$ by Shimura--Haberland, giving $\trdeg_k k(\pi, L(\Delta, 1), L(\Delta, 2), \langle \Delta, \Delta \rangle) = 3$). Across any $r$ pairwise twist-inequivalent normalized non-CM newforms $f_1, \dots, f_r$ of weights $\ge 2$ with real Fourier coefficients (equivalently trivial nebentypus), the $r$ Petersson norms $\langle f_1, f_1 \rangle, \dots, \langle f_r, f_r \rangle$ are algebraically independent over $k(\pi)$, and separately (taking one nonzero critical value per form) any $r$ nonzero critical values of the primitive symmetric-square $L$-functions $L(\Sym^2 f_i, m_i)$ \cite{Shi76,Stu80,LZ19} are algebraically independent over $k(\pi)$ (with each $L(\Sym^2 f_i, m_i)$ proportional over $k(\pi)$ to $\langle f_i, f_i \rangle$; see Corollary~\ref{cor:petersson} for the corresponding disjoint-pair Rankin--Selberg family).
\end{enumerate}
\end{theorem}

\begin{theorem}[Arbitrary CM Modular Blocks and Complete Cohomology of Canonical Kuga--Sato Varieties]
\label{thm:main5}
\leavevmode
\begin{enumerate}
\item \emph{(Joint CM and non-CM modular sums; Proposition~\ref{prop:cm-blocks} and Corollary~\ref{cor:joint-cm-noncm}):} For any finite direct sum $V$ of $\Q(-1)$ and Deligne--Scholl systems $M_{\Q}(f)$ of classical cuspidal newforms of weights $\ge 2$ (CM or non-CM, with arbitrary coefficient fields), letting $\mathscr{L}$ be the set of distinct imaginary quadratic fields of complex multiplication occurring among the CM forms and $R_{\nc}$ the number of twist-equivalence classes of conjugates of the non-CM forms, we have
\[
G_\ell^\circ(V) \;=\; \MT(V)_{\Q_\ell} \quad (\text{for every prime } \ell), \qquad \trdeg_k k(P_V) \;=\; \dim \MT(V) \;=\; 1 + |\mathscr{L}| + 3 R_{\nc}.
\]
\item \emph{(Complete cohomology of Scholl's canonical Kuga--Sato varieties; Theorem~\ref{thm:complete-ks}):} For any nonempty finite product $X$ of Scholl's canonical smooth projective Kuga--Sato varieties \cite[\S\S1--3]{Sch90} at full levels $N \ge 3$ (including compact modular curves $X(N)$), the entire cohomology $H^*(X)$ satisfies both the full Mumford--Tate Conjecture at every prime $\ell$ and Grothendieck's Period Conjecture:
\[
G_\ell^\circ\bigl(H^*(X)\bigr) \;=\; \MT\bigl(H^*(X)\bigr)_{\Q_\ell} \quad (\text{for every prime } \ell), \qquad \trdeg_k k\bigl(P_{H^*(X)}\bigr) \;=\; \dim \MT\bigl(H^*(X)\bigr).
\]
\end{enumerate}
\end{theorem}

\subsection{Relation to Prior Work and Organization of the Paper}
\label{subsec:prior-work}

The equivalence between Kontsevich--Zagier elementary integrals and cohomological periods of smooth quasi-projective pairs is established in \cite{KZ01}, \cite[Theorem~2.6 and \S4]{BB03}, and Huber--M\"uller-Stach \cite[Theorem~12.2.1]{HMS17}, while Wan \cite{Wan11} introduced the semialgebraic volume degree $\degWan$ and Viu-Sos \cite[\S3]{VS15} analyzed volume subtraction via rational cube decompositions. Yoshinaga \cite{Yos08} constructed computable non-periods by diagonalization using elementary numbers, and Tent--Ziegler \cite[Corollaries~6.4 and~10.14]{TZ10} strengthened this to a computable algebraically closed field containing $\PP$; because these diagonal classes are closed under field operations and algebraic roots, they cannot separate $1/\pi$ or $\sqrt{\pi}$ from $\PP$ or $\Frac(\PP)$. Independently, Long and Le~Blanc \cite[Proposition~8.1]{LL26} recently proved via relative Schanuel methods that $e = \exp(1)$ is transcendental over $\overline{\Frac(\PP)}$ (ruling out $e$ even from $\Frac(\PP)$). By contrast, our results resolve the internal boundaries between $\PP$, $\PP[1/\pi]$, and $\Frac(\PP)$---and exact volume dimensions $\degWan$---for constants algebraic over $2\pi i$ and modular period fields, including $1/\pi \notin \PP$, $\pi^{u/v} \notin \Frac(\PP)$ ($u/v \in \Q \setminus \Z$), $\degWan(\pi^n) = n + 1$ ($n \ge 0$), critical values $L(\Delta, m)$ ($1 \le m \le 11$, with $\degWan(L(\Delta, 11)) = 12$), and real-coefficient non-CM Petersson norms; combining our critical exclusions with \cite{Rog13} further settles effective-period membership $L(\Delta, m) \in \PP \iff m \ge 11$ for all $m \ge 1$ (leaving $\degWan(L(\Delta, m))$ for non-critical $m \ge 12$ open; Conjecture~\ref{conj:noncrit-wan}).

Our proofs build on the period-monodromy orbit theorem of \cite[\S\S5.3, 7.3, 8.1]{OAI-M} (for abelian varieties---including weight-$2$ modular abelian varieties---MTC and GPC were recently established in \cite[Theorem~1.1 and \S6.1, p.~16, ``Periods'']{OAI-MT}; our Theorems~\ref{thm:main4}--\ref{thm:main5} settle all weights $\kappa \ge 2$ and complete Kuga--Sato cohomology $H^*(X)$). To place arbitrary smooth quasi-projective SNC pairs $(X, D)$ into the category $\mathcal{C}$ of \cite[\S8.1]{OAI-M}, we give in Section~\ref{sec:snc} (with full five-step proof in Appendix~\ref{app:suspension}) a self-contained line-bundle suspension realization modeled on \cite[Lemma~8.1]{OAI-M} and Long--Le~Blanc \cite[\S8.1, p.~16]{LL26} (whose construction uses the full inverse image of $D$ as relative boundary, whereas Appendix~\ref{app:suspension} uses the $v$-zero boundary and purity). In Section~\ref{subsec:tower}, the Sen adjoint Hodge--Tate weight separation of $\SL_2$ factors from lower-dimensional cohomology parallels the adjoint separation of mirror quintic $\mathrm{GSp}_4$ periods from iterated curve integrals in Wu--Peng \cite[Proposition~7.3]{WP26}. On the modular side, our presentation builds on Deligne \cite{Del68}, Scholl \cite{Sch90}, Ribet \cite{Rib76,Rib80,Rib85}, Momose \cite{Mom81}, Shimura \cite{Shi76}, Haberland \cite{Hab83}, and Berger \cite{Ber08}.

\begin{remark}[Chronology and related preprints]
\label{rem:chronology}
After this paper was released publicly on Zenodo and HexagonMath (see Footnote~1 for the public UTC chronology), preprints by Zhang and Yang~\cite{ZY26} and Stander~\cite{Sta26} appeared on related topics. From its first version, this paper goes further on modular periods and volume dimensions while~\cite{ZY26} and~\cite{Sta26} treat rational-argument Gamma values not studied here. Specifically, all three build on~\cite{OAI-M} and share the $r = 0$ base case $\PP \cap \Qbar(\pi)^{\alg} = \Qbar[\pi]$ and $1/\pi \notin \PP$ (with~\cite{Sta26} and this paper also obtaining $\Frac(\PP) \cap \Qbar(\pi)^{\alg} = \Qbar(\pi)$ and $\sqrt{\pi} \notin \Frac(\PP)$). Beyond that common base case, this paper establishes: (i)~the three-tier classification of $\Frac(\PP)$, $\PP[1/\pi]$, and $\PP$ inside $K^{\alg}$ for arbitrary finite or infinite families of twist-inequivalent non-CM normalized cuspidal newforms of weights $\ge 2$, together with non-periodicity of rational functions with poles on $H$ (Theorem~\ref{thm:main1}); (ii)~exact Wan semialgebraic volume degrees, resolving Wan's Problem~1 ($\degWan(\pi^n) = n + 1$ for all $n \ge 0$) and giving $\degWan(\omega_f^\pm) = \degWan(\eta_f^\pm) = \kappa$ (Theorem~\ref{thm:main2}); (iii)~the positive-integer classification $L(\Delta, m) \in \PP \iff m \ge 11$ (with $\degWan(L(\Delta, 11)) = 12$), non-effectiveness of nonzero raw critical $L$-values ($1 \le j \le \kappa - 2$, $\kappa \ge 3$) and real-coefficient Petersson norms, and multi-form algebraic independence across Petersson, critical $\Sym^2$, and disjoint-pair Rankin--Selberg families; (iv)~strict infinite-transcendence growth $\trdeg(\FF_m / \FF_{m-1}) = \infty$ for all $m \ge 2$ and separation of weight $\ge 3$ modular periods from abelian varieties and Baker logarithms (Theorems~\ref{thm:main3}, \ref{thm:tower}, and~\ref{thm:sep}); and (v)~the full Mumford--Tate Conjecture and numerical Grothendieck Period Conjecture for weight $\ge 2$ classical newforms and full-level $N \ge 3$ Scholl Kuga--Sato varieties (Theorems~\ref{thm:main4}--\ref{thm:main5}). Conversely, \cite{ZY26} and~\cite{Sta26} determine the exact degree over $\Frac(\PP)$ and period-ring structure of rational-argument Gamma values $\Gamma(a/N)$, with~\cite{ZY26} also giving an unconditional $N = 14$ counterexample to a coprime-numerator Gun--Murty--Rath conjecture.
\end{remark}

The paper is organized as follows. Section~\ref{sec:snc} places arbitrary quasi-projective SNC pairs inside $\mathcal{C}$ and establishes the sharp $2$-adic Hodge--Tate interval $[0, \min(a, n)]$. Section~\ref{sec:descent} reduces volumes to relative cohomology and executes connected-fiber orbit descent to prove the first two intersections of Theorem~\ref{thm:main1}. Section~\ref{sec:effective} establishes the extreme-weight lower bound, the semialgebraic realization upper bound (whose Nash tubular \v{C}ech--de Rham proof is given in Appendix~\ref{app:nash}), Theorem~\ref{thm:main2}, and the infinite transcendence tower of Theorem~\ref{thm:main3}. Section~\ref{sec:modular} constructs the Kuga--Sato realizations, computes exact $2\pi i$-normalizations of critical $L$-values and Petersson norms, proves full connected $\ell$-adic monodromy at every prime $\ell$, and deduces Theorem~\ref{thm:main4} together with the Ramanujan $\Delta$ and Petersson corollaries. Section~\ref{sec:mtc} proves Hodge-tensor normality, the full Mumford--Tate Conjecture, arbitrary CM blocks, and complete Kuga--Sato cohomology (Theorem~\ref{thm:main5}). Section~\ref{sec:corollaries} collects the lower-dimensional/abelian separation and raw critical $L$-value corollaries, and Section~\ref{sec:discussion} discusses scope and open problems.

\section{Quasi-Projective SNC Presentations and \texorpdfstring{$2$}{2}-Adic Hodge--Tate Bounds}
\label{sec:snc}

To apply \cite[Theorem~7.3]{OAI-M} directly to periods of arbitrary semialgebraic integrals---which produce relative cohomology groups $H^a(X, D)$ where $X$ is smooth quasi-projective (with polar divisors removed) and $D = \bigcup_{j=1}^c D_j$ is a multi-component strict normal crossings divisor---we first verify that every such group is a compatibly presented system in the category $\mathcal{C}$ of \cite[\S8.1]{OAI-M} and that its $2$-adic Hodge--Tate indices lie in $[0, \min(a, n)]$.

\subsection{Compatible Presentation of Arbitrary Quasi-Projective SNC Pairs}
\label{subsec:suspension}

Recall from \cite[\S8.1, pp.~42--43]{OAI-M} that over a number field $L \subset \C$, the category $\mathcal{C}$ of compatibly presented systems consists of subquotients of finite direct sums of tensor products of Tate objects $\Q(m)$ ($m \in \Z$, with $\Q(-1) = H^1(\G_m)$) and cohomology groups of smooth quasi-projective varieties or smooth divisor pairs $(Z, D_{\mathrm{sm}})$, where all defining maps preserve Betti mixed Hodge structures, algebraic de Rham realizations with their Hodge filtrations, and $2$-adic \'etale Galois representations compatibly under comparison. In particular, $\mathcal{C}$ is closed under finite direct sums, tensor products, kernels, images, and direct summands cut out by compatible idempotents. Throughout the paper we invoke the period-monodromy orbit theorem \cite[Theorem~7.3]{OAI-M} for arbitrary (pure or mixed) compatibly presented systems $U \in \mathcal{C}$ at a number field point: in rational Betti coordinates, the identity component $G_2^\circ(U)$ of the Zariski closure of the $2$-adic Galois image descends to a connected $\Q$-algebraic group $G \subseteq \GL(U_B)$ (with $G_{\Q_2} = G_2^\circ(U)$ under the Artin comparison), every polynomial over $k$ vanishing at the inverse comparison matrix $P_U := c_U^{-1}$ vanishes identically on the left-multiplication orbit $G(\C) P_U$, and consequently $\trdeg_k k(P_U) \ge \dim G$.

\begin{proposition}[{Line-Bundle Suspension Realization of Quasi-Projective SNC Pairs; cf.\ \cite[\S8.1]{LL26} and \cite[Lemma~8.1]{OAI-M}}]
\label{prop:suspension}
Let $X$ be a smooth quasi-projective variety of dimension $n \ge 0$ over a number field $L \subset \C$, and let $D = \bigcup_{j=1}^c D_j \subset X$ ($c \ge 0$) be a strict normal crossings divisor over $L$ (each $D_j$ smooth, possibly disconnected, with all nonempty intersections $D_I := \bigcap_{j \in I} D_j$ smooth of pure codimension $|I|$). Then for every $a \ge 0$, the relative cohomology group $H^a(X, D)$ is isomorphic in Betti mixed Hodge structures, algebraic de Rham cohomology, and $2$-adic \'etale cohomology to a compatible direct summand $\epsilon H^{a+c}(R)(c)$ (for an explicit compatible idempotent projector $\epsilon$) of the twisted absolute cohomology of a smooth quasi-projective variety $R$ of dimension $n + c$ over $L$. In particular, $H^a(X, D)$ is a compatibly presented system in the sense of \cite[\S8.1]{OAI-M}.
\end{proposition}

Geometrically, $R \subset \Tot\bigl(\bigoplus_{j=1}^c (\mathcal{O}_X \oplus \mathcal{O}_X(D_j))\bigr)$ is cut out by the equations $u_j v_j = \sigma_j(x)$ ($1 \le j \le c$), where $\sigma_j \in H^0(X, \mathcal{O}_X(D_j))$ defines $D_j$: the commuting retractions $e_j : (u_j, v_j) \mapsto (1, \sigma_j(x))$ define a compatible projector $\epsilon = \prod_{j=1}^c (\id - e_j^*)$ that annihilates the boundary $\{v_j = 0\}$ by $\A^1$-homotopy invariance, while line-bundle zero-section purity removes $\{u_j = 0\}$ and leaves $(X, D) \times \G_m^c$. The complete five-step verification in all three realizations is given in Appendix~\ref{app:suspension}.

\subsection{Exact \texorpdfstring{$2$}{2}-Adic de Rham and Hodge--Tate Index Interval}
\label{subsec:ht-bound}

\begin{proposition}[De Rham Property and Hodge--Tate Interval {$[0, \min(a, n)]$} on $H^a(X, D)$]
\label{prop:ht-bound}
Let $X$ be a smooth quasi-projective variety of dimension $n \ge 0$ over a number field $L$, let $D = \bigcup_{j=1}^c D_j \subset X$ be a strict normal crossings divisor over $L$, and let $a \ge 0$. Then for every $2$-adic place $v \mid 2$ of $L$, the $G_{L_v}$-representation $V := H^a_{\et}(X_{\overline{L}}, D_{\overline{L}}; \Q_2)$ is de Rham at $v$, and all of its Hodge--Tate (and Sen) indices lie in the integer interval $[0, \min(a, n)] \subseteq [0, n]$ (normalized so that $\Q_2(-1)$ has index $+1$).
\end{proposition}

\begin{proof}
By Proposition~\ref{prop:suspension}, $V \cong \epsilon H^{a+c}_{\et}(R_{\overline{L}}; \Q_2)(c)$ is a $G_{L_v}$-direct summand of a Tate twist of the $2$-adic \'etale cohomology of the smooth quasi-projective variety $R$ over $L_v$. By Beilinson's $p$-adic de Rham comparison theorem for arbitrary algebraic varieties over $L_v$ \cite[\S3.6]{Bei12} (see also \cite{Fal89,Tsu99} via a smooth projective compactification with SNC boundary), $H^{a+c}_{\et}(R_{\overline{L}}; \Q_2)$ is de Rham at $v$; since de Rham representations are closed under all Tate twists (including positive twists $\Q_2(c)$) and direct summands, $V \cong \epsilon H^{a+c}_{\et}(R_{\overline{L}}; \Q_2)(c)$ is de Rham at $v$.

To bound the Hodge--Tate indices of $V$, compactify $X$ by a smooth projective $n$-fold $\overline{X}$ over $L$ such that $\overline{D} \cup P$ is a strict normal crossings divisor on $\overline{X}$, where $\overline{D} = \bigcup_{j=1}^c \overline{D}_j$ is the closure of $D$ and $P = \bigcup_{l=1}^s P_l = \overline{X} \setminus X$. In the closed-cover spectral sequence
\[
E_1^{r, m} \;=\; \bigoplus_{|I| = r} H^m_{\et}\bigl(D_{I, \overline{L}};\, \Q_2\bigr) \;\Longrightarrow\; H^{r+m}_{\et}\bigl(X_{\overline{L}}, D_{\overline{L}};\, \Q_2\bigr)
\]
(with $D_\emptyset := X$), every Jordan--H\"older constituent of $V = H^a_{\et}(X_{\overline{L}}, D_{\overline{L}}; \Q_2)$ occurs in $H^{a-r}_{\et}(D_{I, \overline{L}}; \Q_2)$ for some $0 \le r \le \min(a, n)$ and $|I| = r$. For each smooth open stratum $D_I = \overline{D}_I \setminus (\overline{D}_I \cap P)$ of dimension $n - r$, the Gysin / Deligne weight spectral sequence
\[
E_1^{-q, p} \;=\; \bigoplus_{|J| = q} H^{p - 2q}_{\et}\bigl((\overline{D}_I \cap P_J)_{\overline{L}};\, \Q_2\bigr)(-q) \;\Longrightarrow\; H^{p - q}_{\et}\bigl(D_{I, \overline{L}};\, \Q_2\bigr)
\]
expresses every constituent of $H^{a-r}_{\et}(D_{I, \overline{L}}; \Q_2)$ as a subquotient of $H^{a - r - q}_{\et}(Y_{\overline{L}}; \Q_2)(-q)$ for some $q \ge 0$ and $|J| = q$, where $Y = \overline{D}_I \cap P_J$ is a smooth projective variety over $L$ of dimension $n - r - q$ (and the group vanishes unless $a - r - q \ge 0$ and $n - r - q \ge 0$). By Faltings's Hodge--Tate decomposition \cite{Fal88} for the smooth projective variety $Y$, every Hodge--Tate index $p'$ of $H^{a - r - q}_{\et}(Y_{\overline{L}}; \Q_2)$ satisfies $0 \le p' \le \min(a - r - q,\; \dim Y) = \min(a - r - q,\; n - r - q)$ (since $H^{p', q'}(Y) = 0$ unless $0 \le p' \le \dim Y$ and $p' + q' = a - r - q$ with $q' \ge 0$). Twisting by $\Q_2(-q)$ shifts all Hodge--Tate indices by $+q$, placing them in
\[
\bigl[q,\; \min(a - r,\; n - r)\bigr] \;\subseteq\; \bigl[0,\; \min(a, n)\bigr].
\]
Since the multiset of Hodge--Tate indices of a de Rham representation is additive in short exact sequences, all Hodge--Tate (and hence Sen) indices of $V$ lie in $[0, \min(a, n)]$.
\end{proof}

\begin{remark}[Hodge--Tate cocharacter on the joint monodromy group]
\label{rem:ht-cochar}
For any finite direct sum $U$ of compatibly presented systems of the form $\Q(-1)$, Deligne--Scholl motives $M_{\Q}(f_i)$, and relative cohomology groups $H^n(X, D)$ as in Proposition~\ref{prop:ht-bound}, every tensor construction on $U_{\Q_2}$ is de Rham at a fixed $2$-adic place $v \mid 2$, so Fontaine's functor $D_{\HT}$ supplies a canonical grading (Hodge--Tate cocharacter) $\mu : \G_{m, \C_2} \to J_{\C_2}$ into the connected $2$-adic algebraic monodromy group $J = G_2^\circ(U)$ (taking a $J$-stable line over $\Q_2$ in a tensor construction by Chevalley's theorem, an open subgroup of $G_{L_v}$ preserves that line, so it inherits the Hodge--Tate grading over the corresponding finite extension and $\mu$ factors through $J_{\C_2}$). On $\Q_2(-1)$, $\mu$ acts with weight $+1$; on $M(f_i)$, $\mu$ acts with weights $\{0, d_i\}$; and on $H^n(X, D)$, all weights of $\mu$ lie in $[0, n]$.
\end{remark}

\section{Algebraic Functions of Modular Periods and Connected-Fiber Descent}
\label{sec:descent}

We next explain why the three period rings $\Frac(\PP)$, $\PP[1/\pi]$, and $\PP$ behave differently on $K^{\alg}$. Passing to the fraction field permits arbitrary rational functions on the algebraic monodromy group $H$; passing to the extended period ring restricts to regular functions in $k[H]$; and membership in the effective period ring $\PP$ imposes an additional positivity constraint on the irreducible representations generated by right translation, which simultaneously governs the minimal number of real integration variables.

\subsection{From a Semialgebraic Volume to a Comparison Coefficient}
\label{subsec:vol-to-coeff}

Throughout Sections~\ref{sec:descent}--\ref{sec:effective} and Appendix~\ref{app:nash}, all semialgebraic sets and functions are defined over the real algebraic numbers $k_{\R}$. Write $P_U = c_U^{-1}$ for the inverse comparison matrix, so that its entries are period integrals, and maintain the Hodge--Tate convention in which $\Q_2(-1)$ has index $+1$.

\begin{lemma}[Cohomological Realization of Semialgebraic Integrals and Volumes]
\label{lem:vol-cohom}
An absolutely integrable semialgebraic function of $n$ variables on a semialgebraic domain has integral in the $k$-linear span of entries of $P_{H^n(X, D)}$, where $X$ is smooth quasi-projective of dimension $n$ over a number field and $D$ is a strict normal crossings divisor, possibly empty. A finite-volume semialgebraic set in $\R^m$ ($m \ge 1$) requires only $n = m - 1$. The same assertions hold for real and imaginary parts separately.
\end{lemma}

\begin{proof}
For a finite-volume set in $\R^m$, project away the last coordinate. By cylindrical cell decomposition, each fiber is described over finitely many base cells by points and intervals with semialgebraic endpoints (allowing infinite endpoints). The fibers of infinite length lie over a null set by Tonelli's theorem; redefine the fiber length to be zero there, and elsewhere sum the lengths of the bounded intervals. This yields a nonnegative integrable semialgebraic function of $m - 1$ variables, avoiding any subtraction of divergent integrals.

The assertion for $n = 0$ follows from algebraicity. For $n > 0$, we follow the resolution argument of \cite[Theorem~2.6 and \S4]{BB03} and record the exact dimension bookkeeping. Discard sets of smaller dimension and partition the graph of the integrand into smooth semialgebraic pieces projecting diffeomorphically onto open sets in $\R^n$. Each piece lies on an algebraic variety of dimension $n$, since semialgebraic dimension equals the dimension of the Zariski closure \cite{BCR98}. Separating components and deleting further lower-dimensional sets places us in the smooth locus with \'etale projection, discarding only sets of null image in $\R^n$. Writing $y$ for the last coordinate, we integrate $y\, dx_1 \wedge \cdots \wedge dx_n$ on the graph oriented by projection, omitting identically zero pieces.

Take a projective closure and pass to a smooth projective model, followed by a simultaneous log resolution principalizing the complement of the smooth open locus, the divisors of the nonzero rational functions occurring in the sign conditions, and the zeros and poles of the rational top form, including all exceptional divisors. Working over $k_{\R}$ with strict normal crossings ensures that the components meeting any real point have real local coordinate equations. Off the resulting divisor the lift agrees up to null sets with the original piece. Near any point of its closure it is a union of open orthants off the coordinate hyperplanes, and the form is a nonvanishing unit times a monomial differential in the local coordinates. A negative integer exponent on any divisor through the point would force divergence of the absolute integral on an incident orthant; hence the compact closure misses all polar divisors.

Delete the polar divisors to obtain $X$, and let $D$ be the remaining normal crossings boundary on $X$. The oriented piece defines a relative cycle by semialgebraic triangulation of its closure compatible with $D$ \cite[Propositions~4.2--4.3]{BB03}. The regular top form restricts to zero on every boundary stratum for dimension reasons, hence defines an algebraic relative de Rham class with zero face components whose pairing with the relative cycle equals the desired integral. All algebraic data descend to a number field.
\end{proof}

Consequently, by Section~\ref{sec:snc}, every number of Wan degree at most $m$ is a finite $k$-linear combination of entries of inverse comparison matrices of compatibly presented systems with Hodge--Tate indices in $[0, m - 1]$ (padding lower-dimensional volumes by unit intervals). Every element of $\PP$ admits such a presentation for some $m$, either by Lemma~\ref{lem:vol-cohom} applied to an absolutely convergent rational integral or via the volume characterization \cite[Theorem~1.1]{VS15}. Conversely, finite semialgebraic volumes are effective periods by definition (equivalently by quantifier elimination for real algebraic parameters).

\subsection{The Modular Orbit and Connectedness of Its Fibers}
\label{subsec:orbit-fibers}

Fix $r \ge 0$ pairwise twist-inequivalent non-CM coefficient blocks as in Section~\ref{subsec:notation}. The modular realization and $\ell$-adic monodromy results established in Sections~\ref{subsec:ks-realization}--\ref{subsec:monodromy-gpc} are logically independent of Sections~\ref{sec:descent}--\ref{sec:effective}, so invoking them here introduces no circularity. From Section~\ref{sec:modular} we draw the following properties: each matrix $A_i$ arises from a compatible summand of projective cohomology in degree $d_i$ in algebraic bases with $\det A_i = t^{d_i}$; the connected $2$-adic algebraic monodromy group on these blocks together with $\Q(-1)$ is, in the chosen coefficient coordinates,
\[
H \;=\; \Bigl\{(s, B_1, \dots, B_r) \in \G_m \times \prod_{i=1}^r \GL_2 \;:\; \det B_i = s^{d_i}\ \text{for every } i\Bigr\};
\]
and the Hodge--Tate indices on $M(f_i)$ are $\{0, d_i\}$. When forming a system to which \cite[Theorem~7.3]{OAI-M} applies, we always include the full $\Q$-rational systems first and project to coefficient blocks after scalar extension to $k$; since projection and basis changes use algebraic coefficients, any polynomial relation on the selected entries pulls back to a polynomial relation on the rational system. For $r = 0$, these inputs reduce to the infinite image of the $2$-adic cyclotomic character.

Adjoin any finite list of relative cohomology systems from Lemma~\ref{lem:vol-cohom}, and let $J$ denote the connected joint arithmetic group in Betti coordinates, descended to $\Q$ by \cite[Theorem~7.3]{OAI-M} and extended to $k$. Projection onto the modular-and-Tate factor yields a surjective morphism of algebraic groups
\[
\phi : J \longrightarrow H.
\]
Indeed, projection of a Zariski closure equals the closure of the projected image, and surjective morphisms of algebraic groups carry identity components onto identity components (verified over $\Qbar_2$ via a chosen embedding $k \hookrightarrow \Qbar_2$, invariant under finite field extensions).

Let $\mu : \G_{m, \C} \to J_{\C}$ be the cocharacter carrying the Hodge--Tate indices simultaneously on all summands, obtained by transporting the $\C_2$-cocharacter of Remark~\ref{rem:ht-cochar} via an abstract field isomorphism $\C_2 \cong \C$ respecting $k$ (equivalently, descending the finitely many algebraic equations fixing the specified weight multiplicities to $k$). In particular,
\begin{equation}
\label{eq:tate-section}
s \circ \phi \circ \mu \;=\; \id_{\G_m}.
\end{equation}

Write $x = (t, (A_i)_i) \in H(\C)$ and $K = k(x)$. By the orbit theorem \cite[Theorem~7.3]{OAI-M}, $x$ is $k$-Zariski generic in $H$: every polynomial relation over $k$ holding at $x$ holds at $\phi(g)x$ for all $g \in J(\C)$, which exhaust $H(\C)$. Hence evaluation at $x$ identifies $k(H) \xrightarrow{\sim} K$.

\begin{lemma}[Connectedness of the Projection Kernel]
\label{lem:connected-kernel}
The kernel of $\phi : J \to H$ is connected.
\end{lemma}

\begin{proof}
Work over an algebraically closed field of characteristic zero, and form the quotient $H' := J / (\ker \phi)^\circ$. The induced surjection $H' \to H$ has finite central kernel (a finite normal subgroup of a connected algebraic group is central), and $H'$ is reductive because its unipotent radical maps trivially into the reductive group $H$. The derived group of $H$ is $\prod_{i=1}^r \SL_2$, which is simply connected, with abelianization $\G_m$ given by $s$. Thus the central isogeny on derived groups $(H')^{\mathrm{der}} \to H^{\mathrm{der}}$ is an isomorphism. On abelianizations we obtain an isogeny of $1$-dimensional tori; equation~\eqref{eq:tate-section} supplies a cocharacter section into $H'$, forcing the isogeny to have degree~$1$. Hence $\ker(H' \to H)$ is trivial, so $\ker \phi = (\ker \phi)^\circ$ is connected.
\end{proof}

\subsection{Descent from the Orbit}
\label{subsec:orbit-descent}

For any $z \in \Frac(\PP)$, write $z = u/v$ with $u, v \in \PP$ ($v \neq 0$), present $u, v$ via Lemma~\ref{lem:vol-cohom}, and form $J$ as in Section~\ref{subsec:orbit-fibers} by adjoining the relative cohomology systems presenting $u$ and $v$. Replacing each comparison matrix $P_U$ in those presentations by $g_U P_U$ (where $g_U$ is the action of $g \in J(\C)$ on $U$) produces regular functions $U_0, V_0 \in \C[J]$ with $V_0(1) = v \neq 0$. Put $F := U_0/V_0 \in \C(J)$, defined at $1$ with $F(1) = z$. When $z \in \PP$, take $v = 1$ so that $F \in \C[J]$ is regular, using the actual minimal-volume presentation whenever a degree bound is imposed.

\begin{lemma}[{Orbit Descent to $k(H)$ and $k[H]$}]
\label{lem:orbit-descent}
If $z \in \Frac(\PP)$ is algebraic over $K$, there exists a unique rational function $f \in k(H)$ such that
\begin{equation}
\label{eq:descent}
F(g) \;=\; f\bigl(\phi(g)x\bigr), \qquad z \;=\; f(x).
\end{equation}
If $F$ is regular on $J$, then $f \in k[H]$.
\end{lemma}

\begin{proof}
Clearing denominators in an algebraic relation for $z$ over $K$ yields a nonzero polynomial $Q \in k[H][T]$ with $Q(x, z) = 0$. Clearing the denominator $v$ of $z = u/v$ and multiplying by a sufficiently high power of $t$ to clear any negative powers of $s$ in $k[H]$ turns this into a genuine polynomial relation on the joint comparison matrices. By \cite[Theorem~7.3]{OAI-M} (dividing back by the everywhere-nonzero factor $(s(\phi(g))t)^M$),
\[
Q\bigl(\phi(g)x,\; F(g)\bigr) \;=\; 0
\]
as an identity in $\C(J)$. Hence $F$ is algebraic over the pullback of $\C(H)$ along the orbit map $q_x : J \to H$, $g \mapsto \phi(g)x$.

The geometric generic fiber of $q_x$ is a translate of $\ker \phi$, which is connected by Lemma~\ref{lem:connected-kernel} and therefore integral. Consequently, $\C(J)$ contains no proper finite algebraic extension of $q_x^*\C(H)$ (any proper finite extension would split into multiple factors after base change to an algebraic closure of $\C(H)$, contradicting geometric integrality). Thus $F = q_x^* f$ for some $f \in \C(H)$. If $F$ is regular on $J$, then faithful flatness of the surjective group morphism $\phi$ (followed by right translation by $x$) descends regularity: writing $f = a/b$ with $a, b \in \C[H]$, regularity of $F$ gives $q_x^* a \in (q_x^* b)$ in $\C[J]$, whence $a \in (b)$ in $\C[H]$ and $f \in \C[H]$.

Since $Q(y, f(y)) = 0$ in $\C(H)$, the rational function $f$ has finite orbit under $\Aut(\C/k)$. On the nonempty open cell where every upper-left entry $(B_i)_{11}$ is nonzero, eliminating $(B_i)_{22} = (s^{d_i} + (B_i)_{12}(B_i)_{21})/(B_i)_{11}$ identifies the function field $\C(H)$ with the fraction field of the polynomial UFD $\C[s,\allowbreak (B_i)_{11},\allowbreak (B_i)_{12},\allowbreak (B_i)_{21}]$, whose only units are $\C^\times$. Hence the reduced numerator and denominator of $f$ in this polynomial ring (normalizing a chosen nonzero coefficient of the denominator to~$1$) are unique; their coefficients have finite $\Aut(\C/k)$-orbit and thus lie in the algebraically closed field $k$. Therefore $f \in k(H)$, and in the regular case $f \in k[H]$ by scalar descent. Zariski genericity of $x$ ensures evaluation at $x$ has no pole and proves uniqueness. Evaluating at $g = 1$ yields~\eqref{eq:descent}.
\end{proof}

Combining Lemma~\ref{lem:orbit-descent} with the effectiveness of the entries of $A_i$ (Lemma~\ref{lem:upper-vol} below) immediately yields the first two intersections of Theorem~\ref{thm:main1}:
\begin{equation}
\label{eq:frac-and-ext}
\Frac(\PP) \cap K^{\alg} \;=\; K, \qquad \PP[t^{-1}] \cap K^{\alg} \;=\; k\bigl[t, t^{-1}, (A_i)_i\bigr].
\end{equation}
Indeed, for the second equality, multiplying any element of $\PP[t^{-1}] \cap K^{\alg}$ by a high power of $t$ lands in $\PP$, where Lemma~\ref{lem:orbit-descent} places it in $k[H] = k[s, s^{-1}, (B_i)_i]$ modulo the determinant relations. Determining which regular functions require a negative power of $s$ yields both the effective intersection and the exact Wan volume degree.

\section{Effective Periods, Exact Volume Dimensions, and the Period Field Tower}
\label{sec:effective}

\subsection{The Two Extreme Hodge--Tate Weights}
\label{subsec:extreme-weights}

For $\mathbf{a} = (a_1, \dots, a_r) \in \Z_{\ge 0}^r$ and $b \in \Z$, set
\[
W_{b, \mathbf{a}}\bigl(s, (B_i)_i\bigr) \;:=\; s^b \bigotimes_{i=1}^r \Sym^{a_i}(B_i), \qquad D(b, \mathbf{a}) \;:=\; b + \sum_{i=1}^r a_i d_i.
\]
These are all irreducible algebraic representations of $H$ over $k$, without repetition: since $H = Z(H)^\circ \cdot H^{\mathrm{der}}$ and the simply connected derived group $\prod_{i=1}^r \SL_2$ has irreducibles $\bigotimes_i \Sym^{a_i}$, each extends via the indicated symmetric powers, and the connected central torus $Z(H)^\circ$ acts by scalars on every irreducible, so the only freedom is twisting by a character $s^b$ of the quotient $\G_m$. By the algebraic Peter--Weyl theorem, $k[H]$ decomposes as the direct sum of the matrix-coefficient spaces of the $W_{b, \mathbf{a}}$. Say that $(b, \mathbf{a})$ \emph{occurs} in $f \in k[H]$ when the projection of $f$ to the matrix-coefficient space of $W_{b, \mathbf{a}}$ is nonzero.

\begin{lemma}[Extreme-Weight Lower Bound for Wan Degree]
\label{lem:extreme-weights}
Let $0 \neq f \in k[H]$. If $\degWan(f(x)) \le m$, then for every pair $(b, \mathbf{a})$ occurring in $f$,
\begin{equation}
\label{eq:weight-interval}
0 \;\le\; b \;\le\; D(b, \mathbf{a}) \;\le\; m - 1.
\end{equation}
\end{lemma}

\begin{proof}
Present $z = f(x)$ by finite-volume semialgebraic sets of dimension at most $m$. By Lemmas~\ref{lem:vol-cohom} and~\ref{lem:orbit-descent}, $F = q_x^* f$ is a finite sum of matrix coefficients $g \mapsto e(g_U v)$ ($v$ a complex column vector) on modules $U$ whose $\mu$-weights lie in $[0, m - 1]$. In particular, the finite-dimensional span of the \emph{right translates} $(R_h F)(g) := F(gh)$ has all $\mu$-weights inside $[0, m - 1]$, since each map $v \mapsto (g \mapsto e(g_U v))$ intertwines the given $J$-action with right translation.

Because $q_x(gh) = q_x(g)\, x^{-1}\phi(h)x$, right translates of $F$ realize right translates of $f$ via the surjective homomorphism $h \mapsto x^{-1}\phi(h)x$. Projecting the right-translation span to any occurring matrix-coefficient space gives a nonzero image, which is a direct sum of copies of $W_{b, \mathbf{a}}$ under $R_h$. Hence every weight of $W_{b, \mathbf{a}}$ occurs in the span (conjugation by $x$ preserves the weight spectrum). Since $s$ has $\mu$-weight $1$ and $B_i$ has $\mu$-weights $\{0, d_i\}$, the least and greatest $\mu$-weights of $W_{b, \mathbf{a}}$ are exactly $b$ and $D(b, \mathbf{a})$, establishing~\eqref{eq:weight-interval}.
\end{proof}

\subsection{Realizing the Upper Bound by One Volume and Exact Classification}
\label{subsec:upper-bound}

\begin{lemma}[Semialgebraic Realization of Projective Periods and Polynomials]
\label{lem:upper-vol}
Let $Y$ be a smooth projective variety over $k$. Every entry of $P_{H^d(Y)}$ ($d \ge 0$) is a finite $k$-linear combination of integrals of bounded $k_{\R}$-semialgebraic functions on compact $k_{\R}$-semialgebraic domains of at most $d$ real variables, and the same holds for any compatible summand after algebraic changes of basis. More generally, any polynomial with coefficients in $k$ in such entries and in integrals of bounded $k_{\R}$-semialgebraic functions on compact $k_{\R}$-semialgebraic domains---charging cost $d$ for each degree-$d$ entry and cost $n$ for each $n$-variable integral (in particular, cost $1$ for $\pi = \int_0^1 \frac{4}{1+u^2}\, du$)---has Wan degree at most $D + 1$, where $D$ is its maximum monomial cost.
\end{lemma}

The proof handles arbitrary de Rham classes (including second-kind quasi-periods, without imposing transversality against polar divisors) by representing a class as a \v{C}ech--de Rham cocycle on an affine cover, approximating a rational singular cycle inside a semialgebraic tubular neighborhood of $Y(\C)$ via Nash nearest-point projection, taking domain products via Fubini before adding a single volume coordinate, and realizing the absolute values of the real and imaginary parts (as differences of positive and negative volumes) each by a single bounded $k_{\R}$-semialgebraic set via Viu-Sos rational cube subtraction \cite[\S3]{VS15}. The complete self-contained proof is presented in Appendix~\ref{app:nash}.

\begin{theorem}[Exact Period Intersections and Wan Volume Degree Formula]
\label{thm:exact-wan}
For $x = (t, (A_i)_i)$ and $K = k(x)$, we have
\[
\Frac(\PP) \cap K^{\alg} \;=\; K, \qquad
\PP[1/\pi] \cap K^{\alg} \;=\; k\bigl[t, t^{-1}, (A_i)_i\bigr], \qquad
\PP \cap K^{\alg} \;=\; k\bigl[t, (A_i)_i\bigr].
\]
For $0 \neq f \in k[H]$, $f(x)$ belongs to $\PP$ if and only if $b \ge 0$ for every occurring pair $(b, \mathbf{a})$. In that case,
\begin{equation}
\label{eq:wan-formula}
\degWan\bigl(f(x)\bigr) \;=\; 1 + \max_{(b, \mathbf{a})\text{ occurring}} D(b, \mathbf{a}).
\end{equation}
\end{theorem}

\begin{proof}
The first two equalities are~\eqref{eq:frac-and-ext}. For any effective period algebraic over $K$, Lemma~\ref{lem:orbit-descent} produces a regular function $f \in k[H]$ with $z = f(x)$, and Lemma~\ref{lem:extreme-weights} gives $b \ge 0$ for every occurring $(b, \mathbf{a})$ as well as the lower bound in~\eqref{eq:wan-formula}. Conversely, if $b \ge 0$ for every occurring pair, every matrix coefficient of $W_{b, \mathbf{a}}$ is a polynomial in $s$ and the entries of $B_i$ of total cost at most $D(b, \mathbf{a})$ (charging $1$ for $s$ and $d_i$ for each entry of $B_i$). Applying Lemma~\ref{lem:upper-vol} to the Kuga--Sato modular blocks of Section~\ref{sec:modular} together with $\pi = \int_0^1 \frac{4}{1+u^2}\, du$ proves the reverse inequality and the third intersection.
\end{proof}

Notice that the maximum in~\eqref{eq:wan-formula} equals the minimum, over all polynomial representatives of $f$ in $s$ and the entries of $B_i$ modulo $\det B_i = s^{d_i}$, of the largest monomial cost: every representative gives an upper bound by Lemma~\ref{lem:upper-vol}, and the Peter--Weyl expansion attains the minimum (for example, $\det A_i = t^{d_i}$ has cost $d_i$, even though each quadratic product in the determinant expansion has cost $2d_i$). The three intersections extend immediately to any infinite collection $\{f_i\}_{i \in I}$ by taking the finite subcollection appearing in any given algebraic relation. This proves Theorems~\ref{thm:main1} and~\ref{thm:main2} once the modular inputs of Section~\ref{sec:modular} are established (together with Corollary~\ref{cor:pi}, Corollaries~\ref{cor:delta}--\ref{cor:petersson}, and Theorem~\ref{thm:raw-L}); the resulting linear volume-dimension law is illustrated in Figure~\ref{fig:tower}(a).

\begin{corollary}[Non-Periodicity of $1/\pi$ and $\pi^{u/v}$, and Resolution of Wan's Problem~1]
\label{cor:pi}
The number $1/\pi$ is not an effective period. For every $u/v \in \Q \setminus \Z$ in lowest terms ($v \ge 2$, $\gcd(u, v) = 1$), no branch of $\pi^{u/v}$ belongs to $\Frac(\PP)$; in particular, $\Gamma(1/2) = \sqrt{\pi}$ is not a ratio of periods. For every integer $n \ge 0$,
\[
\degWan(\pi^n) \;=\; n + 1.
\]
\end{corollary}

\begin{proof}
Take $r = 0$ in Theorem~\ref{thm:exact-wan}. Since $t = 2\pi i$ is transcendental over $k$, $1/t \notin k[t]$, giving $1/\pi \notin \PP$. Any $v$-th power in $k(t)$ has valuation at $t = 0$ divisible by $v$, whereas $\pi^u$ has valuation $u$ not divisible by $v$, so $\pi^{u/v} \notin k(t) = \Frac(\PP) \cap k(\pi)^{\alg}$. For the volume degree, $\pi^n$ has sole occurring weight $n$, so $\degWan(\pi^n) = n + 1$; an explicit compact semialgebraic representative of volume $\pi^n$ in $\R^{n+1}$ is
\[
\Bigl\{(u_1, \dots, u_n, y) \in \R^{n+1} \;:\; 0 \le u_j \le 1,\;\; 0 \le y \le \prod_{j=1}^n \frac{4}{1 + u_j^2}\Bigr\}.
\]
In particular, $\degWan(\pi^2) = 3$ resolves \cite[\S4, Problem~1]{Wan11}.
\end{proof}

Each nonzero $k$-linear combination of entries of a single block $A_i$ has Wan degree $d_i + 1$, while multiplying by $t^{-j}$ for any $j \ge 1$ shifts $b$ to $-j < 0$ and forces non-effectiveness. Applied to $t^{d_i - h} L(f_i, h)$ ($1 \le h < d_i$) via Proposition~\ref{prop:L-norm}, this immediately rules out nonzero raw critical $L$-values from $\PP$.

\subsection{Strict Infinite-Transcendence Growth Even After Field Operations}
\label{subsec:tower}

Recall $\FF_m := k(\{z \in \PP : \degWan(z) \le m\})$, which allows arbitrary field operations on lower-dimensional volumes.

\begin{proposition}[Adjoint Hodge--Tate Separation over Lower-Dimensional Period Fields]
\label{prop:adj-sep}
Let $f_1, \dots, f_r$ be pairwise twist-inequivalent non-CM classical newforms with all $d_i \ge d \ge 1$. Then
\begin{equation}
\label{eq:trdeg-tower}
\trdeg_{\FF_d(t)} \FF_d\bigl(t, (A_i)_i\bigr) \;=\; 3r.
\end{equation}
The same equality holds upon replacing $\FF_d(t)$ by the field generated over $k(t)$ by entries of inverse comparison matrices of any family of compatibly presented systems, each having all Hodge--Tate indices contained in an interval of length at most $d - 1$.
\end{proposition}

\begin{proof}
Any algebraic relation involves only finitely many auxiliary generators; by Lemma~\ref{lem:vol-cohom}, volumes of dimension at most $d$ come from systems with Hodge--Tate indices in $[0, d - 1]$. Adjoin $\Q(-1)$ to the auxiliary list, let $J$ be the joint connected group, let $J_0$ be its projection onto the auxiliary systems, and set $N := \ker(J \to J_0)$. The image of $N$ in $H$ is a normal subgroup lying inside $\prod_{i=1}^r \SL_2$ (since $N$ fixes the Tate coordinate $s$). We adapt the adjoint-weight mechanism of \cite[Proposition~7.3]{WP26}.

If the image of $N$ in $\prod_{i=1}^r \SL_2$ were proper, the projection of $\Lie(N)$ to some factor $\mathfrak{sl}_2^{(i)}$ would vanish (every ideal in a direct sum of simple Lie algebras is a sum of factors), so the image of $N$ in the corresponding $\PGL_2^{(i)}$ would be finite normal, hence trivial. Thus the surjection $J \to \PGL_2^{(i)}$ would factor through $J_0$, yielding a $\mu$-equivariant surjection $\Lie(J_0) \twoheadrightarrow \mathfrak{sl}_2^{(i)}$. However, $\Lie(J_0)$ embeds into the direct sum of the separate endomorphism algebras $\End(U_\alpha)$ of its defining auxiliary modules; because each $U_\alpha$ has Hodge--Tate indices in an interval of length at most $d - 1$, every weight of $\mu$ on $\Lie(J_0)$ lies in $[1 - d, d - 1]$. On the quotient $\mathfrak{sl}_2^{(i)}$, by contrast, the adjoint weights are $\{-d_i, 0, d_i\}$ with $d_i \ge d$, a contradiction.

Hence $N$ surjects onto $\prod_{i=1}^r \SL_2$ while fixing every auxiliary comparison matrix. Clearing denominators in any algebraic relation over the auxiliary field and applying \cite[Theorem~7.3]{OAI-M} along $N$ (where auxiliary denominators keep their nonzero values) shows that the relation vanishes identically on the entire fixed-determinant coset $\prod_{i=1}^r \SL_2(\C) \cdot (A_i)$, of dimension $3r$. Conversely, $\det A_i = t^{d_i}$ lies in the base field, proving~\eqref{eq:trdeg-tower}.
\end{proof}

\begin{theorem}[Infinite Transcendence Degree at Every Step of the Tower $\FF_m$]
\label{thm:tower}
For every integer $m \ge 2$, the extension $\FF_m / \FF_{m-1}$ has infinite transcendence degree.
\end{theorem}

\begin{proof}
Set $d := m - 1 \ge 1$. We produce arbitrarily many pairwise twist-inequivalent non-CM newforms of weight $m = d + 1$. For even $m$, take level $p$ and trivial character; for odd $m$, take level $4p$ and the character induced by the odd primitive character modulo $4$, letting $p$ range over large odd primes. In both cases the level divided by the character conductor equals $p$, and by Ross \cite[Theorem~1.2]{Ros24} the corresponding newspace is nonzero for all sufficiently large primes $p$.

At $p$, the local automorphic representation has conductor exponent $1$ and unramified central character, so it is an unramified twist of the Steinberg representation: its $2$-dimensional Weil--Deligne parameter must have nonzero monodromy operator $N_p$, because otherwise an Artin conductor of $1$ with unramified determinant would force a nontrivial finite inertia representation of determinant $1$ to fix a line pointwise in dimension $2$, which is impossible; a nonzero monodromy operator forces a single special block with unramified twisting character at conductor exponent $1$ \cite{BH06}. Every CM form has vanishing local monodromy everywhere (by induction from a character), and twisting by a Dirichlet character preserves whether $N_q \neq 0$ (and at odd primes $q$, our chosen form has $N_q \neq 0$ if and only if $q = p$), so forms chosen for distinct odd primes $p$ are non-CM and pairwise twist-inequivalent.

By Lemma~\ref{lem:upper-vol}, their period matrix entries lie in $\FF_m$ (and $t \in \FF_m$). Proposition~\ref{prop:adj-sep} (illustrated in Figure~\ref{fig:tower}(b)) produces $3$ algebraically independent parameters per form over $\FF_{m-1}(t)$, establishing $\trdeg(\FF_m / \FF_{m-1}) = \infty$ for every $m \ge 2$ (including $m = 2$, where $\FF_1 = k$).
\end{proof}

\begin{figure}[t!]
\centering
\resizebox{\textwidth}{!}{\begin{tikzpicture}[x=1cm,y=1cm,>=Latex]
  \draw[rounded corners=4pt,draw=black!25,fill=black!2] (-0.35,4.75) rectangle (16.30,10.45);
  \node[anchor=west,font=\bfseries\small] at (0.00,10.06) {(a) Exact Wan volume degree $\degWan$ versus $\max D(b, \mathbf{a})$ (nonzero effective $f(x)$)};

  \def\ox{1.40}
  \def\oy{5.30}
  \def\sx{0.53}
  \def\sy{0.145}
  \draw[->,thick] (\ox,\oy) -- ({\ox + 24.5*\sx}, \oy) node[right,font=\scriptsize] {$\max D(b,\mathbf{a})$};
  \draw[->,thick] (\ox,\oy) -- (\ox, {\oy + 25.5*\sy}) node[above,font=\scriptsize] {$\degWan$};

  \foreach \x in {0,2,4,6,8,10,12,14,16,18,20,22} {
    \draw ({\ox + \x*\sx}, \oy) -- ({\ox + \x*\sx}, {\oy - 0.08});
    \node[below,font=\tiny] at ({\ox + \x*\sx}, {\oy - 0.09}) {$\x$};
  }
  \foreach \y in {0,4,8,12,16,20,24} {
    \draw (\ox, {\oy + \y*\sy}) -- ({\ox - 0.08}, {\oy + \y*\sy});
    \node[left,font=\tiny] at ({\ox - 0.09}, {\oy + \y*\sy}) {$\y$};
  }

  \fill[red!65!black!15] (\ox, \oy) -- ({\ox + 23*\sx}, \oy) -- ({\ox + 23*\sx}, {\oy + 23*\sy}) -- cycle;
  \draw[red!55!black,dashed,thin] (\ox, \oy) -- ({\ox + 23*\sx}, {\oy + 23*\sy});
  \draw[green!50!black,very thick] (\ox, {\oy + 1*\sy}) -- ({\ox + 23*\sx}, {\oy + 24*\sy});
  \node[font=\scriptsize\bfseries,red!70!black] at ({\ox + 14.3*\sx}, {\oy + 3.9*\sy}) {Forbidden region ($\degWan \le \max D$, Lemma~\ref{lem:extreme-weights})};
  \node[font=\scriptsize\bfseries,green!38!black,rotate=15] at ({\ox + 16.0*\sx}, {\oy + 18.7*\sy}) {Exact law: $\degWan = \max D + 1$};

  \foreach \n in {0,1,2,3,4} {
    \fill[green!55!black] ({\ox + \n*\sx}, {\oy + (\n+1)*\sy}) circle (2.5pt);
  }
  \node[font=\scriptsize,green!35!black,anchor=west] at ({\ox + 1.5*\sx}, {\oy + 8.6*\sy}) {$\pi^n$ ($n=0,\dots,4$)};
  \draw[->,green!45!black,thin] ({\ox + 2.5*\sx}, {\oy + 7.5*\sy}) -- ({\ox + 2.05*\sx}, {\oy + 3.4*\sy});

  \node[star,star points=5,star point ratio=2.2,fill=green!65!black,draw=green!30!black,inner sep=1.7pt] at ({\ox + 11*\sx}, {\oy + 12*\sy}) {};
  \node[font=\scriptsize\bfseries,green!35!black,anchor=east] at ({\ox + 10.6*\sx}, {\oy + 15.8*\sy}) {$\omega_\Delta^\pm, \eta_\Delta^\pm, L(\Delta,11)$: $(11, 12)$};
  \draw[->,green!45!black,thin] ({\ox + 9.6*\sx}, {\oy + 14.8*\sy}) -- ({\ox + 10.80*\sx}, {\oy + 12.3*\sy});

  \node[star,star points=5,star point ratio=2.2,fill=green!65!black,draw=green!30!black,inner sep=1.7pt] at ({\ox + 22*\sx}, {\oy + 23*\sy}) {};
  \node[font=\scriptsize\bfseries,green!35!black,anchor=east] at ({\ox + 19.6*\sx}, {\oy + 24.4*\sy}) {$(2\pi)^{22}\langle \Delta, \Delta \rangle$: $(22, 23)$};
  \draw[->,green!45!black,thin] ({\ox + 19.7*\sx}, {\oy + 24.2*\sy}) -- ({\ox + 21.65*\sx}, {\oy + 23.15*\sy});

  \draw[rounded corners=4pt,draw=black!25,fill=black!2] (-0.35,-0.15) rectangle (16.30,4.42);
  \node[anchor=west,font=\bfseries\small] at (0.00,4.04) {(b) Adjoint Hodge--Tate separation driving $\trdeg(\FF_m / \FF_{m-1}) = \infty$ (shown at $d = 11$)};

  \def\cx{7.75}
  \def\cSc{0.55}
  \draw[->,thick] ({\cx - 12.2*\cSc}, 1.32) -- ({\cx + 12.5*\cSc}, 1.32) node[right,font=\scriptsize] {Sen weight};
  \foreach \w in {-10,-5,0,5,10} {
    \draw ({\cx + \w*\cSc}, 1.32) -- ({\cx + \w*\cSc}, 1.22);
    \node[below,font=\scriptsize] at ({\cx + \w*\cSc}, 1.20) {$\w$};
  }
  \draw[red!75!black,semithick] ({\cx - 11*\cSc}, 1.32) -- ({\cx - 11*\cSc}, 1.22);
  \draw[red!75!black,semithick] ({\cx + 11*\cSc}, 1.32) -- ({\cx + 11*\cSc}, 1.22);

  \fill[blue!10] ({\cx - 10*\cSc}, 1.50) rectangle ({\cx + 10*\cSc}, 2.32);
  \draw[blue!55!black,thick] ({\cx - 10*\cSc}, 1.50) rectangle ({\cx + 10*\cSc}, 2.32);
  \node[font=\scriptsize\bfseries,blue!45!black,align=center] at (\cx, 1.91) {Proved bound: $\HT(\Lie(J_0)) \subseteq [-10, +10]$\\[-1pt]\tiny\normalfont finite width-$\le 10$ presentations for $\FF_{11}(t)$ \& $\mathcal{K}_{\mathrm{low}}$ (dim $\le 10$, abelian, Baker logs)};

  \fill[green!55!black] ({\cx - 11*\cSc}, 2.86) circle (3.5pt);
  \fill[black!55] (\cx, 2.86) circle (2.8pt);
  \fill[green!55!black] ({\cx + 11*\cSc}, 2.86) circle (3.5pt);
  \node[anchor=east,font=\scriptsize\bfseries,green!35!black] at ({\cx - 11.25*\cSc}, 2.86) {$-11$};
  \node[anchor=west,font=\scriptsize\bfseries,green!35!black] at ({\cx + 11.25*\cSc}, 2.86) {$+11$};
  \draw[green!50!black,very thick,dashed] ({\cx - 11*\cSc}, 2.86) -- ({\cx + 11*\cSc}, 2.86);
  \node[font=\scriptsize\bfseries,green!35!black] at ({\cx + 0.20}, 3.38) {Extreme $\mathfrak{sl}_2$ weights $\pm 11$ (of $\{-11, 0, +11\}$) of wt.-$12$ non-CM forms ($\Delta$, Steinberg-at-$p$) escape $[-10, 10]$};
  \draw[->,red!75!black,thick] ({\cx - 11*\cSc}, 2.70) -- ({\cx - 11*\cSc}, 1.48);
  \draw[->,red!75!black,thick] ({\cx + 11*\cSc}, 2.70) -- ({\cx + 11*\cSc}, 1.48);
  \node[font=\scriptsize,black!80] at (\cx, 0.42) {Forces $N = \ker(J \to J_0) \twoheadrightarrow \prod_{i=1}^r \SL_2 \implies \trdeg_{\FF_{11}(t)} \FF_{11}(t, A_1, \dots, A_r) = 3r \to \infty$ ($r \to \infty$).};
\end{tikzpicture}}
\caption{Quantitative geometry of the volume-dimension law and the infinite-transcendence tower. \textbf{(a)} Exact linear law $\degWan(f(x)) = 1 + \max D(b,\mathbf{a})$ for nonzero effective $f(x)$ (Theorem~\ref{thm:exact-wan}) with the entire region $\degWan \le \max D$ ruled out by extreme Hodge--Tate weights (Lemma~\ref{lem:extreme-weights}), locating $\pi^n$, Ramanujan's $\Delta$ periods and $L(\Delta, 11)$, and the rescaled Petersson norm $(2\pi)^{22}\langle \Delta, \Delta \rangle$. \textbf{(b)} At $d = 11$, any finite auxiliary presentation $J_0$ whose summands have Hodge--Tate width at most $10$ (as used in Proposition~\ref{prop:adj-sep} and Theorem~\ref{thm:sep} to generate periods in $\FF_{11}(t)$ or the wider base $\mathcal{K}_{\mathrm{low}}$, including varieties of dimension $\le 10$, abelian varieties, and Baker logarithms) has $\HT(\Lie(J_0)) \subseteq [-10, 10]$ (proved blue box), while the extreme adjoint weights $\pm 11$ (of $\{-11, 0, +11\}$, with $0$ inside) of weight-$12$ non-CM newforms ($\Delta$ and prime-level forms with a Steinberg local component) escape $[-10, 10]$, forcing $\trdeg(\FF_{12}/\FF_{11}) = \infty$ (and identically $\trdeg(\FF_m/\FF_{m-1}) = \infty$ for every $m \ge 2$).}
\label{fig:tower}
\end{figure}

\section{Classical Modular Forms, Kuga--Sato Realizations, and Exact Period Transcendence}
\label{sec:modular}

In this section we construct the compatible Kuga--Sato realizations of normalized cuspidal classical newforms of all weights $\kappa_i = d_i + 1 \ge 2$, establish the algebraic determinant normalization $\det A_i = t^{d_i}$, compute the exact $2\pi i$-normalization of Eichler--Shimura critical $L$-value integrals and Petersson norms, prove full connected $\ell$-adic monodromy equal to $H$ at every prime $\ell$ (including $\ell = 2$) together with the algebraic inner-twist upper bound, and deduce Grothendieck's Period Conjecture, the complete positive-integer effective-period classification of $L(\Delta, m)$ ($m \ge 1$), the non-effectiveness of normalized real-coefficient non-CM Petersson norms, and algebraic independence over $\Qbar(\pi)$ within each of the Petersson, critical symmetric-square, and critical Rankin--Selberg families. Throughout Sections~\ref{sec:modular} and~\ref{sec:mtc}, $k := \Qbar \subset \C$, $t := 2\pi i$, and the weight of a single newform $f$ is denoted $\kappa = d + 1 \ge 2$ (and of $f_i$ in a tuple by $\kappa_i = d_i + 1 \ge 2$).

\subsection{Geometric Kuga--Sato Realization of Classical Modular Motives}
\label{subsec:ks-realization}

Fix a normalized cuspidal Hecke newform $f \in S_\kappa(\Gamma_1(N_f), \varepsilon_f)$ of weight $\kappa = d + 1 \ge 2$, level $N_f \ge 1$, and nebentypus $\varepsilon_f$ on $(\Z/N_f\Z)^\times$, with Hecke field $F_f := \Q(\{a_n(f)\}_{n \ge 1}) \subset k$.

\begin{proposition}[Multiplicity-One Compatible Presentation of $M_{\Q}(f)$]
\label{prop:ks-realization}
For every normalized cuspidal Hecke newform $f \in S_\kappa(\Gamma_1(N_f), \varepsilon_f)$ ($\kappa = d + 1 \ge 2$), there exists a pure compatible system $M_{\Q}(f)$ over $\Q$ in the category $\mathcal{C}$ of \cite[\S8.1]{OAI-M}, realized as an explicit algebraic direct summand of $H^d(\overline{W}_{\kappa - 2}(M))$ for Scholl's smooth projective Kuga--Sato variety $\overline{W}_{\kappa - 2}(M)$ over $\Q$ (at any integer $M \ge 3$ divisible by $N_f$), with the following properties:
\begin{enumerate}
\item \emph{(Rank and coefficient structure):} $M_{\Q}(f)$ carries an algebraic action of the Hecke field $F_f$ via unramified Hecke correspondences, making its Betti, de Rham, and $\ell$-adic \'etale realizations free of rank $2$ over $F_f$, $F_f$, and $F_f \otimes_{\Q} \Q_\ell$, respectively (hence of $\Q$-dimension $2[F_f : \Q]$).
\item \emph{(Hodge decomposition and $\ell$-adic Hodge--Tate indices):} For each embedding $\sigma : F_f \hookrightarrow k$, the rank-$2$ $k$-component $M(f^\sigma) := M_{\Q}(f) \otimes_{F_f, \sigma} k$ has pure Hodge decomposition $M(f^\sigma)_{\C} = H^{d, 0} \oplus H^{0, d}$ with $\dim_{\C} H^{d, 0} = \dim_{\C} H^{0, d} = 1$. For every prime $\ell$ and every embedding $\iota : k \hookrightarrow \Qbar_\ell$ (inducing the place $\lambda \mid \ell$ of $F_f$ via $\iota \circ \sigma$), the $\ell$-adic realization $M(f^\sigma)_\lambda := M_{\Q}(f)_{\Q_\ell} \otimes_{F_f \otimes \Q_\ell, \iota \circ \sigma} \Qbar_\ell$ is continuous, unramified outside $\ell N_f$, de Rham at $\ell$ with labeled Hodge--Tate indices $\{0, d\}$ (in the convention where $\Q_\ell(-1) = H^1(\G_m)$ has index $+1$ and carries $\chi_{\cyc}^{-1}$, with $\chi_{\cyc}$ sending arithmetic Frobenius to $p$ and geometric Frobenius $\Frob_p$ to $p^{-1}$), and satisfies $\operatorname{tr}(\Frob_p \mid M(f^\sigma)_\lambda) = \iota(\sigma(a_p(f)))$ and $\det(\Frob_p \mid M(f^\sigma)_\lambda) = \iota(\sigma(\varepsilon_f(p)))\, p^d$ for all primes $p \nmid \ell N_f$ (so $\det \rho_{f^\sigma, \lambda} = \chi_{\cyc}^{-d} \cdot \varepsilon_{f^\sigma}$, where $\varepsilon_{f^\sigma}(\Frob_p) = \iota(\sigma(\varepsilon_f(p)))$).
\item \emph{(Exact algebraic determinant normalization):} For every embedding $\sigma : F_f \hookrightarrow k$, there exists a nondegenerate compatible algebraic bilinear pairing
\[
\langle \cdot, \cdot \rangle_{f^\sigma} \;:\; M(f^\sigma) \times M(f^\sigma) \longrightarrow k(-d)
\]
across Betti, de Rham, and $\ell$-adic realizations over $k$. Consequently, in suitable $k$-bases of $M_B(f^\sigma)$ and $M_{\dR}(f^\sigma)$, the inverse Betti-to-de Rham comparison matrix $A_{f^\sigma} \in \GL_2(\C)$ satisfies $\det A_{f^\sigma} = t^d$.
\end{enumerate}
\end{proposition}

\begin{proof}
Fix an integer $M \ge 3$ divisible by $N_f$. Over $\Q$, let $X(M)$ be the smooth projective modular curve of full level $M$ (whose geometric connected components are indexed by $(\Z/M\Z)^\times$ via the Weil pairing, with $G_{\Q}$ acting through $\chi_{\cyc} \bmod M$), and let $\overline{\mathcal{E}}(M) \to X(M)$ be the Deligne--Rapoport generalized elliptic curve. When $\kappa = 2$ ($d = 1$), we set $\overline{W}_0(M) := X(M)$ and $\Pi_0 := \id$ (so $\Pi_0 H^1(\overline{W}_0(M)) = H^1_!(Y(M), \Q)$ and the proof of~(1)--(3) below runs uniformly for all $\kappa \ge 2$ with $N_f^{\kappa - 2} = 1$). When $\kappa \ge 3$ ($d \ge 2$), let $\overline{W}_{\kappa - 2}(M)$ be Scholl's canonical smooth projective compactification of the $(\kappa - 2)$-fold fiber product $\mathcal{E}(M)^{\times_{Y(M)}(\kappa - 2)}$ over $\Q$ \cite[\S\S1--3, Theorem~1.2.4]{Sch90}.

For $\kappa \ge 3$, on $\overline{W}_{\kappa - 2}(M)$ the finite group $\Gamma_{\kappa - 2} := ((\Z/M\Z)^2 \rtimes \mu_2)^{\kappa - 2} \rtimes S_{\kappa - 2}$ acts algebraically over $\Q$ by fiberwise $M$-torsion translations, fiberwise inversion $[-1]$, and factor permutations. Define the sign character $\varepsilon : \Gamma_{\kappa - 2} \to \{\pm 1\}$ trivial on $(\Z/M\Z)^{2(\kappa - 2)}$, equal to $-1$ on each factor inversion $[-1]$, and equal to $\operatorname{sgn}(\sigma)$ on $\sigma \in S_{\kappa - 2}$ (accounting for the Koszul sign rule on odd-degree classes in $H^1(\mathcal{E}_t)^{\otimes (\kappa - 2)}$), and set
\[
\Pi_{\kappa - 2} \;:=\; \frac{1}{|\Gamma_{\kappa - 2}|} \sum_{\gamma \in \Gamma_{\kappa - 2}} \varepsilon(\gamma)\, \gamma^* \;\in\; \Corr^0\bigl(\overline{W}_{\kappa - 2}(M)\bigr)_{\Q}.
\]
By Scholl \cite[Theorem~1.2.1, Theorem~1.2.4, and \S3.1]{Sch90}, for $\kappa \ge 3$ the algebraic projector $\Pi_{\kappa - 2}$ annihilates $H^j(\overline{W}_{\kappa - 2}(M))$ for every $j \neq d = \kappa - 1$, and identifies $\Pi_{\kappa - 2} H^d(\overline{W}_{\kappa - 2}(M))$ canonically in Betti MHS, algebraic de Rham, and $\ell$-adic \'etale cohomology with the parabolic cohomology $H^1_!(Y(M), \Sym^{\kappa - 2} R^1 \pi_* \Q)$; for $\kappa = 2$ ($\overline{W}_0(M) = X(M)$, $\Pi_0 = \id$), only the degree-$1$ identification $\Pi_0 H^1(X(M)) = H^1_!(Y(M), \Q)$ is used (and $\Pi_0$ does not annihilate $H^0(X(M))$ or $H^2(X(M))$).

To descend from full level $M$ to exact level $\Gamma_1(N_f)$ over $\Q$ without introducing oldform multiplicity, let $U_1(N_f) \subset \GL_2(\Z/M\Z)$ be the subgroup of matrices with bottom row congruent to $(0, 1) \pmod{N_f}$ (matching Scholl's level-basis convention \cite[\S4.2.0]{Sch90}; note $\det : U_1(N_f) \twoheadrightarrow (\Z/M\Z)^\times$ is surjective). The finite group $U_1(N_f)$ acts algebraically over $\Q$ on $\overline{W}_{\kappa - 2}(M)$ (preserving the $\Q$-structure of $X(M)$ and acting transitively on its geometric connected components), and its averaging idempotent $e_{N_f} := |U_1(N_f)|^{-1} \sum_{g \in U_1(N_f)} g^*$ cuts out the exact level-$\Gamma_1(N_f)$ parabolic cohomology $H^1_!(Y_1(N_f), \Sym^{\kappa - 2} R^1 \pi_* \Q)$ compatibly over $\Q$ \cite[\S4.2]{Sch90} (interpreting cohomology at small levels $N_f \le 3$ via these invariants at fine level $M \ge 3$).

The unramified Hecke correspondences $T_p$ ($p \nmid M$) commute with $\Pi_{\kappa - 2}$ and $e_{N_f}$ and generate a finite-dimensional commutative semisimple $\Q$-algebra $\mathbb{T}'$ acting on $H^1_!(Y_1(N_f), \Sym^{\kappa - 2} R^1 \pi_* \Q)$ \cite{Del68,Sch90}. By Atkin--Lehner--Li strong multiplicity one for $\Gamma_1(N_f)$ \cite{AL70,Li75}, the Galois orbit $\{f^\sigma : \sigma : F_f \hookrightarrow k\}$ of the newform $f$ of exact level $N_f$ occurs in $S_\kappa(\Gamma_1(N_f))$ with multiplicity $1$, and its unramified Hecke eigensystem is distinct from that of every other newform (including all lower-level oldforms, whose unramified $T_p$-eigenvalues determine their unique underlying newform of strictly smaller level). Hence there is a $\Q$-rational idempotent $e_f \in \mathbb{T}'$ projecting $e_{N_f} \Pi_{\kappa - 2} H^d(\overline{W}_{\kappa - 2}(M))$ onto a compatible summand $M_{\Q}(f)$ in $\mathcal{C}$, free of rank $2$ over $F_f$ in all three realizations. By Deligne \cite{Del68} and Scholl \cite[Theorem~1.2.4 and \S4]{Sch90}, the exact-level-$N_f$ summand $M(f^\sigma)_\lambda$ is unramified outside $\ell N_f$ (even when the auxiliary neat level $M$ introduces extra prime factors) with the stated Frobenius traces and determinants at all $p \nmid \ell N_f$; moreover, since $\overline{W}_{\kappa - 2}(M)$ is smooth and projective over $\Q$, Faltings's $C_{\dR}$ comparison theorem \cite{Fal89} shows that $M(f^\sigma)_\lambda$ is de Rham at every prime $\ell$ with Hodge--Tate indices $\{0, d\}$ matching the Hodge types $(d, 0)$ and $(0, d)$. This proves~(1) and~(2).

For~(3), Poincar\'e duality on the smooth projective $d$-fold $\overline{W}_{\kappa - 2}(M)$ combined with the fiberwise Weil pairing yields a nondegenerate $\Q$-rational compatible bilinear pairing on $e_{N_f}\Pi_{\kappa - 2} H^d(\overline{W}_{\kappa - 2}(M))$ landing in $\Q(-d)$ \cite[\S1.3, \S4.2]{Sch90}. Because the adjoint of $T_p$ ($p \nmid M$) is $\langle p \rangle^{-1} T_p$, this pairing identifies $M(f^\sigma)^\vee(-d)$ with $M(\overline{f^\sigma}) = M(f^\sigma \otimes \varepsilon_{f^\sigma}^{-1})$. Over a fine-level refinement defined over $\Q(\zeta_M) \subset k$, the Fricke (Atkin--Lehner) $N_f$-isogeny on the universal elliptic curve gives an algebraic correspondence whose graph closure in $\overline{W}_{\kappa - 2}(M) \times \overline{W}_{\kappa - 2}(M)$, followed by $e_{N_f} \Pi_{\kappa - 2}$, induces a compatible morphism $W_{N_f}^* : M(f^\sigma) \to M(\overline{f^\sigma})$ over $k$ (since restriction to the open Kuga--Sato variety identifies the parabolic summands with their images in $H^d(W_{\kappa - 2}(M))$). Because the dual isogeny composes with the Fricke isogeny to multiplication by $N_f$ on fibers (which acts by $N_f^{\kappa - 2} \neq 0$ on $\Sym^{\kappa - 2} R^1\pi_*\Q$) and $W_{N_f}$ exchanges $f^\sigma$ and $\overline{f^\sigma}$ up to a nonzero scalar \cite{AL70,Li75,Del71,Sch90}, $W_{N_f}^* : M(f^\sigma) \xrightarrow{\sim} M(\overline{f^\sigma})$ is a compatible isomorphism over $k$. Defining
\[
\langle u, v \rangle_{f^\sigma} \;:=\; \langle u,\; W_{N_f}^* v \rangle_{\mathrm{PD}} \;:\; M(f^\sigma) \times M(f^\sigma) \longrightarrow k(-d)
\]
yields a nondegenerate $k$-rational compatible bilinear self-pairing on $M(f^\sigma)$ (defined after the finite base extension to $\Q(\zeta_M) \subset k$ when $\varepsilon_f$ is nontrivial), equivalently a compatible isomorphism $\psi : M(f^\sigma) \xrightarrow{\sim} M(f^\sigma)^\vee(-d)$ over $k$. Taking top exterior powers $\bigwedge^2 \psi$ gives a compatible isomorphism $(\bigwedge^2 M(f^\sigma))^{\otimes 2} \xrightarrow{\sim} k(-2d)$ over $k$. In any $k$-bases of $M_B(f^\sigma)$ and $M_{\dR}(f^\sigma)$, we obtain $(\det A_{f^\sigma})^2 = c_0\, t^{2d}$ ($c_0 \in k^\times$), whence $\det A_{f^\sigma} = c_1\, t^d$ ($c_1 \in k^\times$). Rescaling one algebraic de Rham basis vector by $c_1^{-1} \in k^\times$ normalizes $\det A_{f^\sigma} = t^d$.
\end{proof}

\subsection{Exact \texorpdfstring{$2\pi i$}{2 pi i}-Normalization of Critical \texorpdfstring{$L$}{L}-Values and Petersson Norms}
\label{subsec:L-norm}

\begin{proposition}[Exact Kuga--Sato Normalization of Critical $L$-Values and Petersson Norms]
\label{prop:L-norm}
Let $f \in S_\kappa(\Gamma_1(N_f), \varepsilon_f)$ be a normalized cuspidal Hecke newform of weight $\kappa = d + 1 \ge 2$, and fix an embedding $\sigma : F_f \hookrightarrow k$ (writing $f$ for $f^\sigma$). Choose a $k$-basis $(e^+, e^-)$ of $M_B(f)$ adapted to the real Frobenius involution $F_\infty$ ($F_\infty e^\pm = \pm e^\pm$) and a Hodge-adapted $k$-basis $(\omega_f^{\alg}, \eta_f^{\alg})$ of $M_{\dR}(f)$ with $\omega_f^{\alg} \in F^d M_{\dR}(f)$ the canonical algebraic holomorphic $d$-form defined by $f$, normalized so that
\[
A_f \;=\; \begin{pmatrix} \omega_f^+ & \eta_f^+ \\ \omega_f^- & \eta_f^- \end{pmatrix} \;\in\; \GL_2(\C)
\]
satisfies $\det A_f = t^d$ (with $\omega_f^{\alg} = \omega_f^+ e^+ + \omega_f^- e^-$ under comparison). Then:
\begin{enumerate}
\item \emph{(Critical $L$-value normalization):} For every critical integer $1 \le j \le d = \kappa - 1$,
\[
t^{d - j}\, L(f, j) \;\in\; k \cdot \omega_f^+ + k \cdot \omega_f^-
\]
(and $t^{d - j} L(f, j) \in k \cdot \omega_f^{(-1)^{j-1}}$ when $\varepsilon_f = 1$ and $\kappa$ is even); whenever $L(f, j) \neq 0$, $t^{d - j} L(f, j)$ is a nonzero $k$-linear combination of $\omega_f^+$ and $\omega_f^-$ (a nonzero $k^\times$-multiple of $\omega_f^{(-1)^{j-1}}$ when $\varepsilon_f = 1$ and $\kappa$ is even). In particular, for $1 \le j \le \kappa - 2$ with $L(f, j) \neq 0$,
\[
L(f, j) \;=\; t^{-(d - j)} \bigl(\alpha_j \omega_f^+ + \beta_j \omega_f^-\bigr) \qquad \bigl(\alpha_j, \beta_j \in k,\;\; (\alpha_j, \beta_j) \neq (0, 0)\bigr),
\]
with strictly negative $t$-exponent $-(d - j) \le -1$, while at $j = d = \kappa - 1$, $L(f, \kappa - 1) = \alpha_d \omega_f^+ + \beta_d \omega_f^-$ has $t$-exponent~$0$.
\item \emph{(Shimura--Haberland Petersson norm identity):} If $f$ is non-CM and has real Fourier coefficients (equivalently $\varepsilon_f = 1$, forcing even weight $\kappa$ and odd $d = \kappa - 1$), then the Petersson inner product $\langle f, f \rangle := \int_{\Gamma_0(N_f)\backslash\HH} |f(z)|^2 y^{\kappa - 2}\, dx\, dy$ satisfies
\[
\langle f, f \rangle \;\in\; k^\times \cdot t^{-2d}\, \omega_f^+ \omega_f^-.
\]
\end{enumerate}
\end{proposition}

\begin{proof}
\textbf{(1)} Set $N := \operatorname{lcm}(N_f, 5) \ge 5$, so that $\Gamma_1(N)$ is torsion-free, $Y_1(N)$ is a fine moduli space, and every cusp of $Y_1(N)$ is regular (as $-2 \not\equiv 2 \pmod N$). At full level $M = N$ in Proposition~\ref{prop:ks-realization}, the subgroup inclusion $U_1(N) \subseteq U_1(N_f) \subseteq \GL_2(\Z/N\Z)$ (with $\det U_1(N) = (\Z/N\Z)^\times$ and $-I \notin U_1(N)$) yields a canonical algebraic inclusion commuting with $F_\infty$ and all unramified Hecke operators $T_p$ ($p \nmid N$):
\[
M(f) \;\subset\; \bigl(\Pi_{\kappa - 2} H^d(\overline{W}_{\kappa - 2}(N))\bigr)^{U_1(N_f)}_k \;\hookrightarrow\; \bigl(\Pi_{\kappa - 2} H^d(\overline{W}_{\kappa - 2}(N))\bigr)^{U_1(N)}_k \;=\; H^1_!(Y_1(N), \mathcal{V})_k,
\]
where $\mathcal{V} := \Sym^{d-1} R^1\pi_*\Q$ (uniformly for all levels, including $N_f \le 3$). In particular, $M(f)$ embeds algebraically inside the full unramified $f$-isotypic summand $H^1_!(Y_1(N), \mathcal{V})_k[f]$ (which contains all oldform copies of $f$ at level $N$).

Near the cusp $\infty$ of $Y_1(N)$, let $q = e^{2\pi i z}$ be the Tate curve base parameter and $u_m = e^{2\pi i w_m}$ ($1 \le m \le \kappa - 2$) the multiplicative coordinates on the universal elliptic curve fibers $\mathcal{E}_z = \C/(\Z + \Z z) \cong \C^\times / q^{\Z}$. The canonical base $1$-form is $dq/q = 2\pi i\, dz$, and each relative fiber differential $du_m/u_m$ lifts locally to $2\pi i\, dw_m$ (so the wedge $dq/q \wedge du_1/u_1 \wedge \cdots \wedge du_{\kappa - 2}/u_{\kappa - 2}$ is independent of the choice of lift \cite{Del68,Sch90}). By the $q$-expansion principle (allowing cyclotomic cusp parameters at the marked cusp $1/N$), the $k$-rational algebraic holomorphic $d$-form $\omega_f^{\alg} \in F^d M_{\dR}(f)$ attached to $f(z) = \sum_{n=1}^\infty a_n q^n$ is
\[
\omega_f^{\alg} \;=\; f(q)\,\frac{dq}{q} \wedge \frac{du_1}{u_1} \wedge \cdots \wedge \frac{du_{\kappa - 2}}{u_{\kappa - 2}} \;=\; (2\pi i)^d\, f(z)\, dz \wedge dw_1 \wedge \cdots \wedge dw_{\kappa - 2}.
\]
Equip $\mathcal{V}_{\C}$ with its Gauss--Manin flat connection $\nabla$ (and exterior covariant differential $d_\nabla$). In the flat frame $(e_1, e_2)$ on $\HH$ dual to the fiber cycles $([0, z], [0, 1])$, the image of $\omega_f^{\alg}$ in $H^1_!(Y_1(N), \mathcal{V})_{\C}$ is represented by the $\Gamma_1(N)$-invariant holomorphic $d_\nabla$-closed form $\omega := (2\pi i)^d f(z)(z e_1 + e_2)^{d-1}\, dz$.

We construct a canonical Hecke-equivariant lift of $\omega$ to compactly supported cohomology $H^1_c(Y_1(N), \mathcal{V}_{\C})$ via vanishing flat primitives at every cusp. For each cusp $c \in \mathbb{P}^1(\Q)$ of $Y_1(N)$, choose $\sigma_c \in \SL_2(\Z)$ with $\sigma_c(\infty) = c$ and width $h_c \ge 1$, so that the cusp stabilizer in $\Gamma_1(N)$ is generated by $\gamma_c = \sigma_c \bigl(\begin{smallmatrix} 1 & h_c \\ 0 & 1 \end{smallmatrix}\bigr) \sigma_c^{-1}$. On a cusp strip $\mathcal{S}_c = \{\tilde{z} = \sigma_c^{-1}(z) : \operatorname{Im}\tilde{z} > Y_c\}$ in the pulled-back flat frame $(e_{c,1}, e_{c,2})$, the coefficients of $\sigma_c^*\omega$ are polynomials in $\tilde{z}$ (polynomial-logarithmic in $q_c = e^{2\pi i \tilde{z}/h_c}$) times the exponentially decaying cusp form $(f|_\kappa \sigma_c)(\tilde{z}) = O(e^{-2\pi \operatorname{Im}\tilde{z}/h_c})$. Hence the vertical integral
\[
\Phi_c(\tilde{z}) \;:=\; \int_{i\infty}^{\tilde{z}} \sigma_c^*\omega \;=\; -\int_0^\infty (2\pi i)^d (f|_\kappa \sigma_c)(\tilde{z} + iu)\bigl((\tilde{z} + iu)e_{c,1} + e_{c,2}\bigr)^{d-1}\, i\, du
\]
converges absolutely, satisfies $d_\nabla \Phi_c = \sigma_c^*\omega$, vanishes in the flat frame as $\operatorname{Im}\tilde{z} \to +\infty$ uniformly on vertical strips $|\operatorname{Re}\tilde{z}| \le B$, and is strictly $\gamma_c$-equivariant (under $\tilde{z} \mapsto \tilde{z} + h_c$, monodromy sends $e_{c,1} \mapsto e_{c,1}$ and $e_{c,2} \mapsto e_{c,2} - h_c e_{c,1}$, preserving $(\tilde{z}+iu)e_{c,1} + e_{c,2}$ and $(f|_\kappa \sigma_c)(\tilde{z}+iu)$). Thus $\Phi_c$ descends to a single-valued holomorphic section of $\mathcal{V}_{\C}$ on the punctured cusp disc $U_c^* = \langle \gamma_c \rangle \backslash \mathcal{S}_c$, and is the unique smooth section on $U_c^*$ satisfying $d_\nabla \Phi_c = \omega|_{U_c^*}$ that vanishes in the flat frame as $\operatorname{Im}\tilde{z} \to +\infty$ on a fundamental strip (any difference is $d_\nabla$-flat, hence constant in the flat frame, hence $0$).

Fix once and for all smooth cutoffs $\chi_c$ supported in disjoint punctured neighborhoods $U_c^*$ and equal to $1$ on smaller punctured cusp neighborhoods $V_c^* \subset U_c^*$. Then $\widetilde{\omega} := \omega - \sum_c d_\nabla(\chi_c \Phi_c)$ is a compactly supported $d_\nabla$-closed $1$-form whose class $[\omega]_c \in H^1_c(Y_1(N), \mathcal{V}_{\C})$ is independent of the choice of cutoffs and maps to $\omega_f^{\alg}$ in $H^1_!(Y_1(N), \mathcal{V})_{\C}$. For each unramified prime $p \nmid N$, the Hecke correspondence $T_p = (\alpha_1)_* \circ \phi_{p*} \circ \alpha_2^*$ on $Y_1(N) \xleftarrow{\alpha_1} Y_1(N, p) \xrightarrow{\alpha_2} Y_1(N)$ has finite \'etale projections sending cusps to cusps, with $\phi_{p*}$ flat (constant between cusp flat frames) and each local branch of $\alpha_2 \circ \alpha_1^{-1}$ sending cusp coordinates by $\tilde{z} \mapsto A\tilde{z} + B$ ($A \in \{p, 1/p\}$, $B \in \Q$). Because there are finitely many cusps and branches and each multiplies height by a positive constant $A$, for this fixed prime $p$ we may choose deeper source neighborhoods $W_c^* \subset V_c^*$ such that every branch maps $W_c^*$ into $\bigcup_{c'} V_{c'}^*$ (where the target cutoffs equal $1$). On each $W_c^*$, the section $\Psi_c := (\alpha_1)_*\phi_{p*}\alpha_2^*(\sum_{c'} \chi_{c'} \Phi_{c'})|_{W_c^*}$ satisfies $d_\nabla \Psi_c = (T_p\omega)|_{W_c^*}$ and vanishes in the flat frame as $\operatorname{Im}\tilde{z} \to +\infty$. By uniqueness of the vanishing flat primitive as a germ on $W_c^*$ and $T_p\omega = a_p(f)\omega$, we obtain $\Psi_c = a_p(f) \Phi_c$ identically on every $W_c^*$. Thus $(\alpha_1)_*\phi_{p*}\alpha_2^*(\sum_{c'} \chi_{c'} \Phi_{c'}) - a_p(f)\sum_c \chi_c \Phi_c$ vanishes near every cusp and hence has compact support on $Y_1(N)$, proving $T_p([\omega]_c) = a_p(f)[\omega]_c$ strictly inside $H^1_c(Y_1(N), \mathcal{V}_{\C})$.

By Bella\"iche--Dasgupta \cite[\S\S2.4--2.5, Proposition~2.5]{BD15}, the unramified Hecke-equivariant surjection $\iota_N : H^1_c(Y_1(N), \mathcal{V})_k \to H^1_!(Y_1(N), \mathcal{V})_k$ has purely Eisenstein kernel, so localizing at the cuspidal maximal ideal of $f$ yields a $k$-rational isomorphism $\iota_{N, f} : H^1_c(Y_1(N), \mathcal{V})_k[f] \xrightarrow{\sim} H^1_!(Y_1(N), \mathcal{V})_k[f]$ on the entire unramified $f$-isotypic summand. Because $[\omega]_c$ already lies in $H^1_c(Y_1(N), \mathcal{V})_{\C}[f]$ with image $\omega_f^{\alg}$, we have $\iota_{N, f}^{-1}(\omega_f^{\alg}) = [\omega]_c$. Equip the geodesic path $\{0 \to i\infty\} \subset \HH$ with the flat fiber cycles $[0, z]$ on $dw_1, \dots, dw_{j-1}$ and $[0, 1]$ on $dw_j, \dots, dw_{\kappa - 2}$ to define the rational Betti modular-symbol functional $\gamma_{j-1}$ on $H^1_c(Y_1(N), \mathcal{V})$ \cite{Man73}. Restricting $\iota_{N, f}^{-1}$ to the algebraic $U_1(N_f)$-invariant copy $M(f) \hookrightarrow H^1_!(Y_1(N), \mathcal{V})_k[f]$ and composing with $\gamma_{j-1}$ yields a $k$-linear Betti functional on $M(f)$ (lying in the $(-1)^{j-1}$-eigenspace of $F_\infty$ when $\varepsilon_f = 1$ and $\kappa$ is even, since $F_\infty$ fixes $\{0 \to i\infty\}$, acts in the uniformization with marked point $1/N$ by $(z, w) \mapsto (-\bar{z}, \bar{w})$ reversing the $j - 1$ fiber cycles of type $z$ and preserving those of type $1$, and commutes with $\iota_{N, f}$ and the inclusion of $M(f)$). Since $\Phi_0, \Phi_\infty \to 0$ in their flat frames along $\{0 \to i\infty\}$, Stokes's theorem gives $\langle \gamma_{j-1}, [\omega]_c \rangle = \int_{\gamma_{j-1}} \omega_f^{\alg}$ verbatim. Using $z = iy$ ($y > 0$) and $\Lambda(f, s) := (2\pi)^{-s}\Gamma(s) L(f, s) = \int_0^\infty f(iy) y^{s-1}\, dy$, we compute
\[
\int_{\gamma_{j-1}} \omega_f^{\alg} \;=\; (2\pi i)^d \int_0^{i\infty} f(z)\, z^{j-1}\, dz \;=\; (2\pi i)^d\, i^j\, (2\pi)^{-j} (j - 1)!\, L(f, j) \;=\; (-1)^j (j - 1)!\, t^{d - j}\, L(f, j).
\]
Since $(-1)^j (j - 1)! \in \Q^\times$, all assertions of~(1) follow.

\textbf{(2)} If a non-CM normalized newform $f$ has real Fourier coefficients, then $\overline{a_p(f)} = a_p(f) = \varepsilon_f(p)^{-1} a_p(f)$ for all $p \nmid N_f$. If $\varepsilon_f$ were nontrivial, then $a_p(f) = 0$ outside $\ker(\varepsilon_f)$, forcing $a_p(f) = \varepsilon_f(p) a_p(f)$ for all $p \nmid N_f$, hence $\rho_{f, \ell} \cong \rho_{f, \ell} \otimes \varepsilon_f$; taking determinants yields $\varepsilon_f^2 = 1$, so $f$ would have CM by the quadratic field of $\varepsilon_f$, contradiction. Thus $\varepsilon_f = 1$, forcing even weight $\kappa$ and odd $d$. On each elliptic fiber $\mathcal{E}_z = \C/(\Z + \Z z)$ with $w = u + vz$ ($u, v \in [0, 1]$), $dw \wedge d\bar{w} = -2i\, y\, du \wedge dv$, so $\int_{\mathcal{E}_z} dw \wedge d\bar{w} = -2i\, y$, and $dz \wedge d\bar{z} = -2i\, dx \wedge dy$. Interleaving the $d$ holomorphic and $d$ antiholomorphic differentials contributes $(-1)^{d(d-1)/2}$; integrating over $\overline{W}_{\kappa - 2}(N)$ (absorbing the rational covering degree, finite index $[\overline{\Gamma}_0(N_f) : \overline{\Gamma}(N)]$, and connected-component count into $c_{N, \kappa} \in \Q(i)^\times$) yields
\[
\int_{\overline{W}_{\kappa - 2}(N)} \omega_f^{\alg} \wedge \overline{\omega_f^{\alg}} \;=\; c_{N, \kappa}\, t^{2d}\, \langle f, f \rangle.
\]
On the other hand, since $\varepsilon_f = 1$ and $a_n(f) \in \R$, the canonical algebraic differential $\omega_f^{\alg}$ is already real in $M_{\dR}(f) \otimes_{\Q} \R$ (and any $k^\times$-rescaling alters $\omega_f^+ \omega_f^-$ only by a factor in $k^\times$). Choosing a real algebraic $F_\infty$-eigenbasis $(e^+, e^-)$ of $M_B(f)$ over $k_{\R}$ gives $\overline{\omega_f^\pm} = \pm \omega_f^\pm$, so $\overline{\omega_f^{\alg}} = \omega_f^+ e^+ - \omega_f^- e^-$. Because $d$ is odd, the algebraic Betti cup product $Q_B : M_B(f) \times M_B(f) \to k$ is skew-symmetric ($Q_B(e^+, e^+) = Q_B(e^-, e^-) = 0$) and pairs $(e^+, e^-)$ to $q_0 := Q_B(e^+, e^-) \in k^\times$, giving
\[
\int_{\overline{W}_{\kappa - 2}(N)} \omega_f^{\alg} \wedge \overline{\omega_f^{\alg}} \;=\; Q_B\bigl(\omega_f^+ e^+ + \omega_f^- e^-,\; \omega_f^+ e^+ - \omega_f^- e^-\bigr) \;=\; -2 q_0\, \omega_f^+ \omega_f^-.
\]
Dividing by $c_{N, \kappa}\, t^{2d}$ yields $\langle f, f \rangle \in k^\times \cdot t^{-2d}\, \omega_f^+ \omega_f^-$ (cf.\ \cite{Shi76,Hab83}).
\end{proof}

\subsection{Full Connected \texorpdfstring{$\ell$}{l}-Adic Monodromy at Every Prime \texorpdfstring{$\ell$}{l} and Grothendieck's Period Conjecture}
\label{subsec:monodromy-gpc}

Let $g_1, \dots, g_m$ be arbitrary non-CM normalized cuspidal Hecke newforms of weights $\ge 2$. Two eigenforms $h, h'$ (possibly Galois conjugates $g_j^\sigma$) are \emph{twist-equivalent} ($h \sim h'$) if there exists a Dirichlet character $\chi$ with $a_p(h') = \chi(p) a_p(h)$ for all sufficiently large primes $p$. Denote by
\[
R(\{g_1, \dots, g_m\}) \;:=\; \Bigl|\,\Bigl(\bigsqcup_{j=1}^m \{g_j^\sigma : \sigma : F_{g_j} \hookrightarrow k\}\Bigr)\Big/\!\sim\,\Bigr|
\]
the number of twist-equivalence classes among all Galois conjugates. For a single non-CM newform $g$, the inner-twist group $\Gamma_g := \{(\gamma, \chi_\gamma) : \gamma \in \Aut(F_g),\; a_p(g^\gamma) = \chi_\gamma(p) a_p(g) \text{ for large } p\}$ cuts out the fixed field $E_g := F_g^{\Gamma_g}$ \cite{Rib80,Mom81,Loe17}, and $R(\{g\}) = [E_g : \Q]$. Choose representatives $f_1, \dots, f_r$ ($r := R(\{g_1, \dots, g_m\})$) of weights $\kappa_i = d_i + 1 \ge 2$, and recall $H = \{(s, B_1, \dots, B_r) \in \G_m \times \prod_{i=1}^r \GL_2 : \det B_i = s^{d_i}\}$ of dimension $1 + 3r$.

\begin{theorem}[Full Connected $\ell$-Adic Monodromy at Every Prime $\ell$ and Algebraic Twist Correspondences]
\label{thm:full-monodromy}
Let $g_1, \dots, g_m$ be non-CM normalized cuspidal Hecke newforms of weights $\ge 2$, with representatives $f_1, \dots, f_r$ ($r = R(\{g_1, \dots, g_m\})$) of weights $\kappa_i = d_i + 1 \ge 2$, and set $U := \Q(-1) \oplus \bigoplus_{j=1}^m M_{\Q}(g_j)$.
\begin{enumerate}
\item \emph{(Algebraic twist correspondences):} If $h_1, h_2$ are twist-equivalent non-CM normalized newforms with $a_p(h_2) = \chi(p) a_p(h_1)$ at all sufficiently large primes $p$ for a primitive Dirichlet character $\chi$ of conductor $c$, then $h_1$ and $h_2$ have the same weight $\kappa = d + 1$, and there exists a nonzero compatible isomorphism $M(h_1) \xrightarrow{\sim} M(h_2)$ over $k$ induced by explicit algebraic twisting and finite-level Hecke correspondences on $\overline{W}_{\kappa - 2}(M)$.
\item \emph{(Full connected $\ell$-adic monodromy at every prime $\ell$, including $\ell = 2$):} For every prime $\ell$ (fixing $k \hookrightarrow \Qbar_\ell$), the identity component $G_\ell^\circ(U)_{\Qbar_\ell}$ of the Zariski closure of the $\ell$-adic Galois image on $U \otimes_{\Q} \Qbar_\ell$ projects isomorphically onto $H_{\Qbar_\ell}$ acting on $\Qbar_\ell(-1) \oplus \bigoplus_{i=1}^r M(f_i)_{\Qbar_\ell}$:
\[
G_\ell^\circ(U)_{\Qbar_\ell} \;\xrightarrow{\;\sim\;}\; H_{\Qbar_\ell}, \qquad \dim G_\ell^\circ(U) \;=\; 1 + 3 R(\{g_1, \dots, g_m\}).
\]
In particular, for a single non-CM newform $g$, $\dim G_\ell^\circ(\Q(-1) \oplus M_{\Q}(g)) = 1 + 3[E_g : \Q]$.
\end{enumerate}
\end{theorem}

\begin{proof}
\textbf{(1)} By Chebotarev density and the Brauer--Nesbitt theorem, the trace relation $a_p(h_2) = \chi(p) a_p(h_1)$ for all sufficiently large primes $p$ implies that the semisimplifications $\rho_{h_2, \ell}^{\mathrm{ss}}$ and $(\rho_{h_1, \ell} \otimes \chi)^{\mathrm{ss}}$ are isomorphic (and Step~A below proves irreducibility independently), so comparing their labeled Hodge--Tate multisets $\{0, d_{h_2}\} = \{0, d_{h_1}\}$ forces equal weight $\kappa = d + 1$. Choose a principal level $M \ge 3$ divisible by $\operatorname{lcm}(N_{h_1}, N_{h_2}, c, \operatorname{ord}(\chi))$ so that $\chi$ takes values in $L_M := \Q(\zeta_M) \subset k$ and $\Pi_{\kappa - 2} H^d(\overline{W}_{\kappa - 2}(M))_k$ contains both $M(h_1)$ and $M(h_2)$. Over $L_M$, the geometric connected components of $\overline{W}_{\kappa - 2}(M)_{L_M}$ are indexed by $a \in (\Z/M\Z)^\times$ via the Weil pairing determinant, and each unramified Hecke correspondence $T_p$ ($p \nmid M$) sends classes supported on component $a$ to component $a p^e \bmod M$ (for fixed sign $e \in \{\pm 1\}$).

Let $T_\chi \in \End_{L_M}(\Pi_{\kappa - 2} H^d(\overline{W}_{\kappa - 2}(M))_{L_M})$ multiply classes on component $a$ by $\chi(a)^{-e} \in L_M^\times$. Then $T_\chi$ is an invertible compatible algebraic endomorphism satisfying $T_p \circ T_\chi = \chi(p)\, T_\chi \circ T_p$ for all $p \nmid M$, so $T_\chi$ carries $M(h_1)$ into the unramified-Hecke isotypic component of $h_2$ at level $M$. Since the full finite-level Hecke algebra $\mathcal{H}(\GL_2(\A_f)//K(M))$ acts irreducibly on $\pi_{h_2, f}^{K(M)}$, some rational double-coset Hecke operator composed with the level-$N_{h_2}$ new-vector averaging projector defines a compatible map $D$ carrying $T_\chi(M(h_1))$ nontrivially onto $M(h_2)$ (mapping $T_\chi(\omega_{h_1}^{\alg})$ to a nonzero multiple of $\omega_{h_2}^{\alg}$). Thus $D \circ T_\chi : M(h_1) \to M(h_2)$ is a nonzero compatible morphism over a finite Galois extension $L/\Q$ inside $k$. Because $M(h_1)_{\Qbar_2}$ is irreducible as a $G_L$-representation (proved independently in Step~A below, using no twist identifications), $D \circ T_\chi$ is a compatible isomorphism $M(h_1) \xrightarrow{\sim} M(h_2)$ over $L \subset k$.

\textbf{(2)} Fix any prime $\ell$ (including $\ell = 2$) and an embedding $k \hookrightarrow \Qbar_\ell$. By~(1), every conjugate $g_j^\sigma$ is isomorphic over a common finite Galois extension $L/\Q$ inside $k$ to its representative $f_i$, so $G_\ell^\circ(U)_{\Qbar_\ell}$ embeds faithfully into $H_{\Qbar_\ell}$ (on an open subgroup $G_L$ trivializing all nebentypus characters $\varepsilon_{f_i}$, $\det \rho_{f_i, \lambda}|_{G_L} = \chi_{\cyc}^{-d_i}$). Let $G \subseteq H_{\Qbar_\ell}$ denote this image. We prove $G = H_{\Qbar_\ell}$ in three steps valid uniformly at every prime $\ell$ (compare \cite{Rib76,Rib85,Mom81,Loe17}):

\emph{Step~A (Lie-irreducibility of each block $\rho_i := \rho_{f_i, \lambda}$, independent of~(1)):} Suppose for contradiction that $\rho_i|_{G_L}$ is reducible for some finite Galois extension $L/\Q$, and choose a $G_L$-invariant $1$-dimensional line $V_1 \subset \Qbar_\ell^2$ with character $\chi_1 : G_L \to \Qbar_\ell^\times$ and quotient character $\chi_2$. Both $\chi_1, \chi_2$ are continuous, unramified outside primes above $\ell N_{f_i}$, and de Rham at all $v \mid \ell$ with labeled Hodge--Tate indices in $\{0, d_i\}$ ($d_i \ge 1$).
\begin{itemize}
\item If $G_{\Q}$ stabilizes $\chi_1$, then by transitivity of $\Gal(L/\Q)$ on embeddings $\tau : L \hookrightarrow \Qbar_\ell$, $\chi_1$ has the same labeled Hodge--Tate index $h \in \{0, d_i\}$ at every $\tau$. Thus $\chi_1 \cdot \chi_{\cyc}^h$ is unramified outside finitely many places and de Rham with all labeled Hodge--Tate indices $0$ (hence potentially unramified at all $v \mid \ell$), so it has finite order by Serre's local algebraicity theorem \cite[Ch.~III]{Ser68} (see also \cite{Hen82}, valid at every prime $\ell$ including $\ell = 2$) and class field theory. At any prime $\mathfrak{p}$ of $L$ above $p \nmid \ell N_{f_i}$, $|\chi_1(\Frob_{\mathfrak{p}})| = (N\mathfrak{p})^h \in \{1, (N\mathfrak{p})^{d_i}\}$, contradicting Deligne's Ramanujan bound \cite{Del74}, which forces both eigenvalues to have modulus $(N\mathfrak{p})^{d_i/2} \notin \{1, (N\mathfrak{p})^{d_i}\}$.
\item If $G_{\Q}$ does not stabilize $\chi_1$, then $\chi_1 \neq \chi_2$, and choosing $\gamma \in G_{\Q}$ sending $\chi_1$ to $\chi_2$ produces a complementary $G_L$-invariant line $\gamma(V_1)$ (giving $\rho_i|_{G_L} = V_1 \oplus \gamma(V_1)$ without presupposing semisimplicity). The stabilizer of $V_1$ is an index-$2$ subgroup $G_F \le G_{\Q}$ cutting out a quadratic field $F/\Q$ with character $\eta_F$, so $\rho_i \cong \Ind_{G_F}^{G_{\Q}} \widetilde{\chi}_1$ and $\rho_i \cong \rho_i \otimes \eta_F$ (giving $a_p(f_i) = \eta_F(p) a_p(f_i)$ for all $p \nmid \ell N_{f_i}$, the quadratic self-twist characterization of CM newforms \cite[\S3]{Rib80}), contradicting that $f_i$ is non-CM.
\end{itemize}
Hence $\rho_i|_{G_L}$ is irreducible for every finite extension $L/\Q$, forcing $G_i^{\mathrm{der}} = \SL_2$ on every factor $i = 1, \dots, r$.

\emph{Step~B (Connected Goursat separation across distinct classes $i \neq j$):} By Goursat's lemma for connected semisimple groups \cite[\S5]{Rib76} (and \cite{Rib85}), $G^{\mathrm{der}} = \prod_{i=1}^r \SL_2$ unless for some $i \neq j$ an algebraic isomorphism $\theta : \SL_2 \xrightarrow{\sim} \SL_2$ contains the $(i, j)$-projection of $G^{\mathrm{der}}$ in its graph. Since $\Aut(\SL_2) = \PGL_2$ and $Z(G)^\circ$ acts by scalars on each irreducible block, the projective representations $\mathbb{P}\rho_i|_{G_L}$ and $\mathbb{P}\rho_j|_{G_L}$ are isomorphic on an open normal subgroup $G_L \triangleleft G_{\Q}$, so $\rho_j|_{G_L} \cong \rho_i|_{G_L} \otimes \psi$ for a continuous character $\psi : G_L \to \Qbar_\ell^\times$ unramified outside finitely many primes and de Rham at all $v \mid \ell$. Comparing Hodge--Tate weights gives $\{0, d_j\} = \{\HT_\tau(\psi), d_i + \HT_\tau(\psi)\}$ at every embedding $\tau : L \hookrightarrow \Qbar_\ell$, forcing $d_i = d_j$ and $\HT_\tau(\psi) = 0$ everywhere. By \cite[Ch.~III]{Ser68}, $\psi$ has finite order. Passing to the Galois closure $L'/\Q$ of the field cutting out $\ker(\psi)$ gives $\rho_j|_{G_{L'}} \cong \rho_i|_{G_{L'}}$. By Step~A, $\Hom_{G_{L'}}(\rho_i, \rho_j)$ is a $1$-dimensional $G_{\Q}/G_{L'}$-representation, giving a finite-order character $\chi : G_{\Q} \to \Qbar_\ell^\times$ with $\rho_j \cong \rho_i \otimes \chi$. Taking Frobenius traces at sufficiently large primes $p$ gives $a_p(f_j) = \chi(p) a_p(f_i)$, so $f_j \sim f_i$, contradiction. Thus $G^{\mathrm{der}} = \prod_{i=1}^r \SL_2$.

\emph{Step~C (Tate center):} Since $\chi_{\cyc}(G_L)$ is open in $\Z_\ell^\times$ and hence Zariski-dense in $\G_m$, $G$ surjects onto $H_{\Qbar_\ell}/H^{\mathrm{der}}_{\Qbar_\ell} \cong \G_m$. Therefore $G = H_{\Qbar_\ell}$, of dimension $1 + 3r$.
\end{proof}

\begin{theorem}[Grothendieck's Period Conjecture for Classical Modular Forms]
\label{thm:gpc-modular}
Let $g_1, \dots, g_m$ be arbitrary non-CM normalized cuspidal Hecke newforms of weights $\ge 2$, with $r := R(\{g_1, \dots, g_m\})$ twist-equivalence classes represented by $f_1, \dots, f_r$ (comparison matrices $A_1, \dots, A_r$, $\det A_i = t^{d_i}$), and let $P$ denote the full inverse Betti-to-de Rham comparison matrix of $U = \Q(-1) \oplus \bigoplus_{j=1}^m M_{\Q}(g_j)$ in rational Betti and algebraic de Rham bases. Then:
\begin{enumerate}
\item $\trdeg_k k(P) = \trdeg_k k(t, A_1, \dots, A_r) = 1 + 3 R(\{g_1, \dots, g_m\})$. In particular, for a single non-CM newform $g$ with inner-twist fixed field $E_g$, $\trdeg_k k(t, P_{M_{\Q}(g)}) = 1 + 3[E_g : \Q]$.
\item The complex point $x = (t, A_1, \dots, A_r) \in H(\C)$ is $k$-Zariski generic in $H$.
\end{enumerate}
\end{theorem}

\begin{proof}
By Proposition~\ref{prop:ks-realization}(3) and Theorem~\ref{thm:full-monodromy}(1), every conjugate $g_j^\sigma$ is algebraically isomorphic over $k$ to its representative $f_i$, so $k(P) = k(t, A_1, \dots, A_r)$ and $x \in H(\C)$ with $\dim H = 1 + 3r$, giving $\trdeg_k k(P) \le 1 + 3r$. Conversely, $U \in \mathcal{C}$ by Proposition~\ref{prop:ks-realization}; applying \cite[Theorem~7.3]{OAI-M} with Theorem~\ref{thm:full-monodromy}(2) at $\ell = 2$ gives $\trdeg_k k(P) \ge \dim G_2^\circ(U) = 1 + 3r = \dim H$. Hence equality holds and $x$ is $k$-Zariski generic in $H$.
\end{proof}

\subsection{Ramanujan's \texorpdfstring{$\Delta$}{Delta}, Non-Effectiveness of Petersson Norms, and Critical \texorpdfstring{$L$}{L}-Value Independence}
\label{subsec:delta-petersson}

\begin{corollary}[Ramanujan's $\Delta$: Exact Transcendence Basis and Complete Classification of $L(\Delta, m)$]
\label{cor:delta}
Let $\Delta(z) = q \prod_{n=1}^\infty (1 - q^n)^{24} \in S_{12}(\SL_2(\Z))$ ($d = 11$, $F_\Delta = E_\Delta = \Q$), with comparison matrix $A_\Delta = \bigl(\begin{smallmatrix} \omega_\Delta^+ & \eta_\Delta^+ \\ \omega_\Delta^- & \eta_\Delta^- \end{smallmatrix}\bigr)$ ($\det A_\Delta = t^{11}$). Then:
\begin{enumerate}
\item $\trdeg_k k(A_\Delta) = 4$, and the four numbers $\pi, L(\Delta, 1), L(\Delta, 2), \eta_\Delta^+$ are algebraically independent over $\Qbar$ (while the Shimura--Haberland relation $\langle \Delta, \Delta \rangle \in k^\times \pi^{-22} \omega_\Delta^+ \omega_\Delta^-$ yields $\trdeg_k k(\pi,\allowbreak L(\Delta, 1),\allowbreak L(\Delta, 2),\allowbreak \langle \Delta, \Delta \rangle) = 3$).
\item For every positive integer $m \ge 1$,
\[
L(\Delta, m) \;\in\; \PP \quad \Longleftrightarrow \quad m \ge 11.
\]
Specifically, every $L(\Delta, m)$ ($m \ge 1$) is strictly positive; for $1 \le m \le 10$, $L(\Delta, m) \notin \PP$ (and $L(\Delta, m)$ is transcendental over $\FF_{11}$ and over all periods of smooth quasi-projective varieties and SNC pairs over $k$ of dimension $\le 10$); for $m = 11$, $L(\Delta, 11) \in \PP$ with exact Wan volume degree $\degWan(L(\Delta, 11)) = 12$; and for every $m \ge 12$, $L(\Delta, m) \in \PP$ by Rogers \cite[\S3 Theorem~2 and \S4]{Rog13}.
\end{enumerate}
\end{corollary}

\begin{proof}
\textbf{(1)} Since $N_\Delta = 1$ and $F_\Delta = \Q$, $R(\{\Delta\}) = 1$ and Theorem~\ref{thm:gpc-modular} gives $\trdeg_k k(t, A_\Delta) = 4$. Since $\det A_\Delta = t^{11}$, we have $t \in k(A_\Delta)^{\alg}$ and $\eta_\Delta^- = (t^{11} + \omega_\Delta^- \eta_\Delta^+)/\omega_\Delta^+$. From $L(\Delta, m) = \frac{(2\pi)^m}{(m-1)!}\int_0^\infty \Delta(iy) y^{m-1}\, dy$ \cite[(1)]{Rog13} and $\Delta(iy) > 0$ for $y > 0$, every $L(\Delta, m) > 0$. By Proposition~\ref{prop:L-norm}(1), $L(\Delta, 1) \in k^\times t^{-10}\omega_\Delta^+$ and $L(\Delta, 2) \in k^\times t^{-9}\omega_\Delta^-$, so $k(\pi, L(\Delta, 1), L(\Delta, 2), \eta_\Delta^+)^{\alg} = k(t, A_\Delta)^{\alg}$, proving algebraic independence of $\pi, L(\Delta, 1), L(\Delta, 2), \eta_\Delta^+$.

\textbf{(2)} For $1 \le m \le 10$, Proposition~\ref{prop:L-norm}(1) expresses $L(\Delta, m) > 0$ as a nonzero $k$-multiple of $t^{-(11-m)} \omega_\Delta^{(-1)^{m-1}}$, a pure matrix coefficient of $s^{-(11-m)} \otimes \Sym^1(B_\Delta)$ with $b = -(11 - m) < 0$, so Theorem~\ref{thm:exact-wan} gives $L(\Delta, m) \notin \PP$, and Propositions~\ref{prop:ht-bound} and~\ref{prop:adj-sep} give transcendence over $\FF_{11}$ and over all periods of smooth quasi-projective varieties and SNC pairs over $k$ of dimension $\le 10$. At $m = 11$, $L(\Delta, 11) \in k^\times \omega_\Delta^+$ lies in $s^0 \otimes \Sym^1(B_\Delta)$ ($b = 0, a_1 = 1$), so Theorem~\ref{thm:exact-wan} gives $L(\Delta, 11) \in \PP$ with $\degWan(L(\Delta, 11)) = 1 + 11 = 12$. For $m \ge 12$, \cite{Rog13} gives $L(\Delta, m) \in \PP$.
\end{proof}

\begin{corollary}[Non-Effectiveness of Petersson Norms and Independence Within Petersson, $\Sym^2$, and Rankin--Selberg Families]
\label{cor:petersson}
Let $f_1, \dots, f_r$ be pairwise twist-inequivalent non-CM normalized cuspidal Hecke newforms of weights $\kappa_i = d_i + 1 \ge 2$ with real Fourier coefficients (equivalently trivial nebentypus $\varepsilon_{f_i} = 1$).
\begin{enumerate}
\item For every $1 \le i \le r$, $\langle f_i, f_i \rangle \notin \PP$, whereas $(2\pi)^{2d_i} \langle f_i, f_i \rangle \in \PP$ with exact Wan volume degree $1 + 2d_i = 2\kappa_i - 1$.
\item The $r + 1$ numbers $\pi, \langle f_1, f_1 \rangle, \dots, \langle f_r, f_r \rangle$ are algebraically independent over $\Qbar$. Consequently, for the primitive symmetric-square $L$-functions $L(\Sym^2 f_i, s)$ \cite[\S2.1]{LZ19} and any critical integers $m_i$ ($\kappa_i \le m_i \le 2\kappa_i - 2$ even, or $1 \le m_i \le \kappa_i - 1$ odd \cite[Proposition~2.2.1]{LZ19}) with $L(\Sym^2 f_i, m_i) \neq 0$ (automatic for all even $\kappa_i \le m_i \le 2\kappa_i - 2$ by \cite[Remark~2.1.6]{LZ19}), the $r + 1$ numbers $\pi, L(\Sym^2 f_1, m_1), \dots, L(\Sym^2 f_r, m_r)$ are algebraically independent over $\Qbar$.
\item For any $q \ge 1$ with $2q \le r$, disjoint pairs $(f_{2j-1}, f_{2j})$ ($1 \le j \le q$) having $\kappa_{2j-1} > \kappa_{2j}$, and any critical integers $\kappa_{2j} \le m_j \le \kappa_{2j-1} - 1$ with $L(f_{2j-1} \times f_{2j}, m_j) \neq 0$, the $q + 1$ numbers $\pi, L(f_1 \times f_2, m_1), \dots, L(f_{2q-1} \times f_{2q}, m_q)$ are algebraically independent over $\Qbar$.
\end{enumerate}
\end{corollary}

\begin{proof}
\textbf{(1)} By Proposition~\ref{prop:L-norm}(2), $\langle f_i, f_i \rangle = \lambda_i t^{-2d_i} \omega_{f_i}^+ \omega_{f_i}^-$ ($\lambda_i \in k^\times$). Because $\omega_{f_i}^+ = (A_i)_{11}$ and $\omega_{f_i}^- = (A_i)_{21}$ lie in the same column of $A_i$, $(B_i)_{11}(B_i)_{21}$ is symmetric in the rows and spans a pure matrix coefficient of $s^0 \otimes \Sym^2(B_i)$ (zero component in $\det B_i = s^{d_i}$). Thus $\langle f_i, f_i \rangle$ is a pure matrix coefficient of $s^{-2d_i} \otimes \Sym^2(B_i)$ with $b = -2d_i \le -2 < 0$, forcing $\langle f_i, f_i \rangle \notin \PP$ by Theorem~\ref{thm:exact-wan}, while multiplying by $t^{2d_i}$ shifts to $(b, a_i) = (0, 2)$ and gives $(2\pi)^{2d_i}\langle f_i, f_i \rangle \in \PP$ of Wan degree $1 + 2d_i = 2\kappa_i - 1$.

\textbf{(2)} By Theorem~\ref{thm:gpc-modular}(2), $x = (t, A_1, \dots, A_r)$ is $k$-Zariski generic in $H$, so $s,\allowbreak (B_1)_{11}(B_1)_{21},\allowbreak \dots,\allowbreak (B_r)_{11}(B_r)_{21}$ are algebraically independent over $k$, giving independence of $\pi, \langle f_1, f_1 \rangle, \dots, \langle f_r, f_r \rangle$. By Schmidt's algebraicity theorem recorded in Loeffler--Zerbes \cite[Theorem~2.2.3]{LZ19} (extending \cite{Shi76,Stu80}; $\Gamma_1(N)$ and $\Gamma_0(N)$ Petersson norms differ by a nonzero rational index), $L(\Sym^2 f_i, m_i)$ is a nonzero $k$-multiple of a power of $\pi$ times $\langle f_i, f_i \rangle$ whenever $L(\Sym^2 f_i, m_i) \neq 0$, yielding~(2).

\textbf{(3)} For $\kappa_{2j-1} > \kappa_{2j}$ and $\kappa_{2j} \le m_j \le \kappa_{2j-1} - 1$, Shimura's theorem \cite[Theorem~3]{Shi76} (see also \cite{Shi77} and the primitive $n = 2$ formulation in Chen \cite[pp.~2--3, Conjecture~B and p.~37 following~(5.8)]{Che22}) gives $L(f_{2j-1} \times f_{2j}, m_j) \in k^\times \pi^{2m_j + 1 - \kappa_{2j}} \langle f_{2j-1}, f_{2j-1} \rangle$ whenever $L(f_{2j-1} \times f_{2j}, m_j) \neq 0$. Independence then follows directly from~(2); Table~\ref{tab:constants} summarizes the exact membership and volume-degree outcomes across canonical constants.
\end{proof}

\begin{table}[t]
\centering
\caption{Exact period-ring membership and minimal semialgebraic volume dimension $\degWan$ for canonical constants.}
\label{tab:constants}
\renewcommand{\arraystretch}{1.18}
\small
\begin{tabular}{@{}lcccc@{}}
\toprule
\textbf{Constant} & $\in \PP$? & $\in \PP[1/\pi]$? & $\in \Frac(\PP)$? & \textbf{Exact $\degWan$} \\
\midrule
$1$ (nonzero algebraic) & Yes & Yes & Yes & $1$ \\
$\pi^n$ ($n \ge 1$) & Yes & Yes & Yes & $n + 1$ (Cor.~\ref{cor:pi}) \\
$1/\pi$, $\pi^{-n}$ ($n \ge 1$) & \textbf{No} & Yes & Yes & --- (Cor.~\ref{cor:pi}) \\
$\sqrt{\pi} = \Gamma(1/2)$, $\pi^{u/v}$ ($u/v \in \Q\setminus\Z$) & \textbf{No} & \textbf{No} & \textbf{No} & --- (Cor.~\ref{cor:pi}) \\
$1/(1 + \pi)$, $1/(\omega_\Delta^+ + \omega_\Delta^-)$ & \textbf{No} & \textbf{No} & Yes & --- (Thm.~\ref{thm:main1}) \\
$\omega_f^\pm, \eta_f^\pm$ (non-CM wt.\ $\kappa \ge 2$) & Yes & Yes & Yes & $\kappa$ (Thm.~\ref{thm:main2}) \\
$L(\Delta, m)$ ($1 \le m \le 10$) & \textbf{No} & Yes & Yes & --- (Cor.~\ref{cor:delta}) \\
$L(\Delta, 11)$ & Yes & Yes & Yes & $12$ (Cor.~\ref{cor:delta}) \\
$L(\Delta, m)$ ($m \ge 12$) & Yes & Yes & Yes & Open (Conj.~\ref{conj:noncrit-wan}; \cite{Rog13}) \\
$\langle f, f \rangle$ (real-coeff.\ non-CM wt.\ $\kappa$) & \textbf{No} & Yes & Yes & --- (Cor.~\ref{cor:petersson}) \\
$(2\pi)^{2(\kappa-1)}\langle f, f \rangle$ (real-coeff.\ non-CM) & Yes & Yes & Yes & $2\kappa - 1$ (Cor.~\ref{cor:petersson}) \\
\bottomrule
\end{tabular}
\end{table}

\section{The Full Mumford--Tate Conjecture, Arbitrary CM Blocks, and Complete Kuga--Sato Cohomology}
\label{sec:mtc}

For weight $\kappa = 2$, Deligne's theorem on absolute Hodge cycles on abelian varieties \cite{Del82} gives $G_\ell^\circ \subseteq \MT_{\Q_\ell}$ directly; for higher weights $\kappa \ge 3$, rational Hodge classes in tensor powers of $H^{\kappa - 1}(\overline{W}_{\kappa - 2})$ are not known a priori to be absolute Hodge, so arithmetic openness alone does not rule out additional Hodge tensors shrinking $\MT(M_{\Q}(f))$ below $G_\ell^\circ$. Using \cite[Theorem~7.3]{OAI-M}, we prove that the rationalized dyadic monodromy group normalizes $\MT$ on every pure compatible system, resolving the full Mumford--Tate Conjecture for all non-CM and CM normalized cuspidal classical newforms of weights $\ge 2$ and for the complete cohomology of Scholl's canonical Kuga--Sato varieties at full levels $N \ge 3$.

\subsection{Hodge-Tensor Normality and the Full Mumford--Tate Conjecture}
\label{subsec:hodge-normality}

\begin{lemma}[Normalization of $\MT(U)$ by the Rationalized Dyadic Monodromy Group]
\label{lem:mt-normal}
Let $U$ be a finite direct sum of polarizable pure compatible systems over a number field $E \subset \C$ in the sense of \cite[\S8.1]{OAI-M}, possibly of different weights, and let $G \subseteq \GL(U_B)$ denote the $\Q$-algebraic group obtained by descending $G_2^\circ(U)$ to $\Q$ in Betti coordinates via \cite[Theorem~7.3]{OAI-M}. Then $G$ normalizes $\MT(U)$ inside $\GL(U_B)$.
\end{lemma}

\begin{proof}
Replacing $U$ by $U \oplus \Q(-1)$ (whose groups $G$ and $\MT$ surject onto those of $U$), we may assume $\Q(-1)$ is a summand of $U$, so that every Tate twist $\Q(c)$ occurs as a tensor word in $U$ and $U^\vee$. Both $G$ and $\MT(U)$ respect the direct-sum projections onto the pure summands of $U$. By the pointwise stabilizer characterization of $\MT(U)$ via rational Hodge tensors, it suffices to consider weight-$0$ tensor words $T$ in the pure summands of $U$ and their duals. Write $P_U = c_U^{-1} : U_{\dR, \C} \xrightarrow{\sim} U_{B, \C}$ and let $c_T : T_{B, \C} \xrightarrow{\sim} T_{\dR, \C}$ be the induced forward comparison on $T$. A rational tensor $v \in T_B$ is Hodge precisely when $c_T v \in F^0 T_{\dR, \C}$ (by weight $0$ and complex conjugation on $T_B \otimes_{\Q} \C$). Choosing $k$-linear functionals cutting out $F^0 T_{\dR, k}$, this condition becomes a system of polynomial equations in the entries of $P_U$ after clearing determinants. By \cite[Theorem~7.3]{OAI-M}, these equations persist at $g P_U$ for every $g \in G(\C)$, replacing $c_T$ by $c_T \circ g_T^{-1}$; dividing back by the nonzero determinant factor and replacing $g$ by $g^{-1}$ yields $c_T(g_T v) \in F^0 T_{\dR, \C}$ for all $g \in G(\C)$.

The complex span $W_{\C} := \operatorname{span}_{\C}(G(\C) \cdot v) \subseteq T_{B, \C}$ descends to a $\Q$-subspace $W \subseteq T_B$, because its annihilator in $T_{B, \C}^\vee$ is the scalar extension of the kernel of the $\Q$-linear map $T_B^\vee \to \Q[G]$ sending $e$ to $g \mapsto e(g_T v)$. Because $W$ is $\Q$-rational in $T_B$ and $c_T(W_{\C}) \subseteq F^0 T_{\dR, \C}$, applying the complex conjugation on $T_{\dR, \C}$ transported from $T_B \otimes_{\Q} \C$ via $c_T$ (which preserves $c_T(W_{\C})$) gives $c_T(W_{\C}) \subseteq F^0 T_{\dR, \C} \cap \overline{F^0 T_{\dR, \C}} = T^{(0, 0)}$, so every rational vector in $W$ is a Hodge tensor. Thus $G$ preserves the space of Hodge tensors in every weight-$0$ tensor word $T$ and therefore normalizes their pointwise stabilizer $\MT(U)$.
\end{proof}

\begin{theorem}[Full Mumford--Tate Conjecture for Arbitrary Products of Non-CM Classical Modular Forms]
\label{thm:mtc-noncm}
Let $g_1, \dots, g_m$ be arbitrary non-CM normalized cuspidal Hecke newforms of weights $\ge 2$, and set $U := \Q(-1) \oplus \bigoplus_{j=1}^m M_{\Q}(g_j)$. Let $G \subseteq \GL(U_B)$ be the rationalized dyadic monodromy group of \cite[Theorem~7.3]{OAI-M} (so $G_k \cong H$ of dimension $1 + 3 R(\{g_1, \dots, g_m\})$). Then:
\begin{enumerate}
\item $\MT(U) = G$.
\item For every prime $\ell$, $G_\ell^\circ(U) = \MT(U)_{\Q_\ell}$ inside $\GL(U_{\Q_\ell})$.
\end{enumerate}
\end{theorem}

\begin{proof}
\textbf{(1)} Every algebraic correspondence over $k$ preserves the rational Hodge structure after extension to $k$ and thus commutes with $\MT(U)_k$. By Proposition~\ref{prop:ks-realization} and Theorem~\ref{thm:full-monodromy}(1), the algebraic correspondences over $k$ given by direct-sum and unramified Hecke projectors, the compatible determinant isomorphisms $(\bigwedge^2 M(g_j^\sigma))^{\otimes 2} \xrightarrow{\sim} k(-2d_j)$, and the algebraic twist isomorphisms $M(h_1) \xrightarrow{\sim} M(h_2)$ cut out an algebraic subgroup of $\GL(U_{B, k})$ whose identity component is $G_k \cong H$; since $\MT(U)_k$ is connected, $\MT(U)_k \subseteq G_k$ and hence $\MT(U) \subseteq G$.

By Lemma~\ref{lem:mt-normal}, $\MT(U)_k$ is a connected normal subgroup of $G_k \cong H$. For each $1 \le i \le r$, $M(f_i)$ has Hodge decomposition $H^{d_i, 0} \oplus H^{0, d_i}$ ($d_i \ge 1$), so the Hodge torus $h(\mathbb{S}(\R)) \subset \MT(U)_{\R}$ acts on $M(f_i)_{\C}$ with the two distinct characters $z^{d_i}$ and $\bar{z}^{d_i}$. Thus the projection of $\MT(U)_k$ to $\GL_2^{(i)}$ is non-central, making $[\MT(U)_k, \SL_2^{(i)}] \subseteq \MT(U)_k \cap \SL_2^{(i)}$ a nontrivial connected normal subgroup of the simple group $\SL_2^{(i)}$. Hence $\SL_2^{(i)} \subseteq \MT(U)_k$ for all $i$, so $H^{\mathrm{der}} \subseteq \MT(U)_k$. On $\Q(-1)$, $h(\mathbb{S}(\R))$ acts via $z \mapsto z\bar{z}$, so $\MT(U)_k \to H/H^{\mathrm{der}} \cong \G_m$ is surjective. Therefore $\MT(U)_k = G_k$ and $\MT(U) = G$.

\textbf{(2)} For every prime $\ell$, Theorem~\ref{thm:full-monodromy}(2) shows that $G_\ell^\circ(U)_{\Qbar_\ell}$ and $G_{\Qbar_\ell} = \MT(U)_{\Qbar_\ell}$ both project isomorphically onto the same subgroup $H_{\Qbar_\ell}$ cut out by the same algebraic correspondences over $k$. Hence $G_\ell^\circ(U) = \MT(U)_{\Q_\ell}$ for every prime $\ell$.
\end{proof}

Notice that omitting $\Q(-1)$ from $U$ in Theorem~\ref{thm:main4}(1)--(2) leaves both equalities and dimensions unchanged: for $M = \bigoplus_{j=1}^m M_{\Q}(g_j)$ ($m \ge 1$, with twist-class representatives $f_1, \dots, f_r$, $r \ge 1$), projecting away the Tate coordinate $s$ from $H$ has finite kernel $\{\zeta \in \G_m : \zeta^{d_i} = 1 \text{ for all } i\}$ (as $d_i \ge 1$), and $t \in k(P_M)^{\alg}$ via $\det A_{f_1} = t^{d_1}$, so Theorem~\ref{thm:gpc-modular} and Theorem~\ref{thm:mtc-noncm} directly yield Theorem~\ref{thm:main4}(1)--(2).

\begin{remark}[Alternative direct proof of Theorem~\ref{thm:mtc-noncm}(1)]
\label{rem:alt-mtc}
One may also deduce $\MT(U)_k = G_k$ directly from Theorem~\ref{thm:gpc-modular}(2) without Lemma~\ref{lem:mt-normal}: any proper connected reductive subgroup of $\GL_{2, k}$ containing the non-scalar Hodge cocharacter is a $k$-torus, forcing $M(f_i)^{d_i, 0} = \C\, \omega_{f_i}^{\alg}$ to be a $k$-rational eigenline and contradicting $\trdeg_k k(A_i) = 4$; similarly, any Goursat coupling of two distinct $\SL_2$-factors in $\MT(U)_k$ would force a $k$-M\"obius relation between $\omega_{f_i}^-/\omega_{f_i}^+$ and $\omega_{f_j}^-/\omega_{f_j}^+$, contradicting the $k$-genericity of $(A_i, A_j)$.
\end{remark}

\subsection{Arbitrary CM Modular Blocks}
\label{subsec:cm-blocks}

For each imaginary quadratic field $L \subset k$, fix an elliptic curve over $k$ with complex multiplication by $\mathcal{O}_L$, and let $\Omega_L$ be a nonzero period of an algebraic invariant differential on it (well defined up to $k^\times$, as all such curves are isogenous over $k$).

\begin{proposition}[Full MTC and GPC for Arbitrary CM Modular Newforms]
\label{prop:cm-blocks}
Let $V$ be the direct sum of $\Q(-1)$ and any finite collection of rational systems of CM newforms of weights $d + 1 \ge 2$, with arbitrary coefficient fields. Let $\mathscr{L}$ be the set of distinct imaginary quadratic fields of complex multiplication occurring in the list. Then
\[
G_\ell^\circ(V) \;=\; \MT(V)_{\Q_\ell} \quad (\text{for every prime } \ell), \qquad \trdeg_k k(P_V) \;=\; \dim \MT(V) \;=\; 1 + |\mathscr{L}|.
\]
In particular, varying the weight, coefficient field, or finite part of a Hecke character over the same imaginary quadratic field $L$ contributes no additional dimension.
\end{proposition}

\begin{proof}
We establish the endomorphism normalization, the joint torus, and the period upper bound in turn.

\emph{Step~1 (An endomorphism in rational Betti coordinates).} Let $h$ be a CM newform of weight $d + 1$, $F$ its Hecke field, and $\eta_L$ the quadratic character of $L$. We construct a correspondence $T$ on $M_{\Q}(h)$ with rational coefficients defined over $L$, commuting with $F$, such that
\begin{equation}
\label{eq:cm-endo}
{}^\gamma T \;=\; \eta_L(\gamma)\, T, \qquad T_{\dR}\big|_{F^d} \;=\; \delta_L\, \id
\end{equation}
for a choice $\delta_L = \sqrt{\disc(L)} \in L$, where $F^d$ denotes the top step of the de Rham filtration and the scalar lies in the base field $L$. At sufficiently divisible principal level $M$, multiply the components of $\overline{W}_{d-1}(M)$ by $\eta_L$ evaluated on the Weil-pairing label in $(\Z/M\Z)^\times$ (a signed sum of component projectors, whose $\gamma$-conjugate equals $\eta_L(\gamma)$ times itself). Every prime-to-level Hecke correspondence of determinant $p$ shifts that label by $p^{\pm 1}$ and thus twists the eigensystem by $\eta_L$. Since $h \otimes \eta_L = h$, this invertible operation preserves the finite-level isotypic space of each conjugate by multiplicity one. Composing inclusion of the new vector, this multiplier, a rational finite-level Hecke double coset, and projection to the new vector yields a correspondence defined over $L$ commuting with $F$; by irreducibility of the double-coset algebra on the finite-level automorphic representation, a rational double coset makes the composition nonzero on the holomorphic line. On the top de Rham line over $F \otimes_{\Q} L$, anti-invariance in the second factor writes the scalar as $b \otimes \delta_L$ ($b \in F^\times$); composing with $b^{-1}$ from the rational Hecke action gives~\eqref{eq:cm-endo}. Hence in every coefficient embedding the holomorphic line has eigenvalue $\delta_L$, and complex conjugation of the rational Betti Hodge structure interchanges $\sigma$ and $\bar{\sigma}$ while conjugating $\delta_L$ to $-\delta_L$, giving all antiholomorphic lines eigenvalue $-\delta_L$. Thus $T^2 = \disc(L)$, and diagonalizing $T$ splits each coefficient block in algebraic Betti and de Rham bases into positive and negative lines (eigenvalues $\delta_L$ and $-\delta_L$).

\emph{Step~2 (The joint torus).} In these eigenbases, parametrize a torus by $s$ on $\Q(-1)$ and on each pair of weight-$d$ lines for $L$ by
\begin{equation}
\label{eq:cm-torus}
u_L^d, \qquad (s/u_L)^d.
\end{equation}
This image torus is defined over $\Q$: conjugating algebraic Betti coordinates permutes lines within each orbit and swaps the two signs for $L$ precisely when $\delta_L$ changes sign, replacing $u_L$ by $s/u_L$. The Hodge cocharacter sets $s = z$ and all $u_L = z$ (weights $d, 0$ on the two Hodge lines), and its conjugates take $u_L = z$ or $1$ according to the sign of $\eta_L$. By character orthogonality on the Galois group of the compositum of all $L \in \mathscr{L}$, the functions $1$ and the distinct $\eta_L$ are linearly independent (even when the quadratic fields are not linearly disjoint), so these conjugates span the full rational cocharacter space of~\eqref{eq:cm-torus}. By minimality of the Mumford--Tate group, $\MT(V)$ equals~\eqref{eq:cm-torus}, of dimension $1 + |\mathscr{L}|$.

For the $\ell$-adic group, restrict to a finite Galois number field $B$ containing all $L \in \mathscr{L}$, where all eigenspaces are stable lines by~\eqref{eq:cm-endo}. Fixing $\iota : k \hookrightarrow \Qbar_\ell$, at an embedding $\tau : B \hookrightarrow \Qbar_\ell$ the labeled Hodge--Tate index of the positive line is $d$ if $\tau(\delta_L) = \iota(\delta_L)$ and $0$ otherwise (reading the base scalar in~\eqref{eq:cm-endo} via $\tau$ and the projector eigenvalue via $\iota$), with complementary index on the negative line. All such labeled cocharacters occur in $G_\ell^\circ(V)_{\Qbar_\ell}$ and generate~\eqref{eq:cm-torus} by the same character calculation. Conversely, any character of the diagonal group trivial on~\eqref{eq:cm-torus} yields a $1$-dimensional $\ell$-adic representation of $G_B$ unramified outside finitely many places and de Rham with all labeled indices $0$, hence of finite order by \cite[Ch.~III]{Ser68} and class field theory. Thus $G_\ell^\circ(V) = \MT(V)_{\Q_\ell}$ for every prime $\ell$.

\emph{Step~3 (The period upper bound).} In the eigenbases, the comparison matrix is diagonal, with holomorphic entry $p_{h, \sigma}$ (well defined up to $k^\times$) and complementary entry proportional to $t^d / p_{h, \sigma}$ by Proposition~\ref{prop:ks-realization}(3). We verify
\begin{equation}
\label{eq:cm-period}
p_{h, \sigma} \;\in\; k^\times \Omega_L^d.
\end{equation}
For $d = 1$, the abelian variety attached to $h$ carries an $L$-action through $T$ of a single type on its entire holomorphic tangent space by~\eqref{eq:cm-endo}, so its period lattice is commensurable, in a suitable complex basis (taking an $L$-basis of its rational Betti lattice, which also forms a $\C$-basis of the tangent space), with $\mathcal{O}_L^{[F:\Q]}$. Thus this abelian variety is isogenous over $\C$ to a power of the chosen CM elliptic curve; the isogeny descends to $k$ by invariance of $\Hom$ for abelian varieties under algebraically closed field extensions, and integrating algebraic invariant differentials yields~\eqref{eq:cm-period}. For $d \ge 2$, $h^\sigma$ is the theta series of an algebraic Hecke character $\psi$ of $L$ with $\psi((a)) = a^d$ on principal ideals $\equiv 1$ modulo the conductor (swapping embeddings if needed), so $L(h^\sigma, d) = L(\psi, d)$ (up to finitely many bad-prime Euler factors, each nonzero and algebraic at $s = d \ge 2$ since $|\psi(\mathfrak{p})| = \mathrm{N}(\mathfrak{p})^{d/2} < \mathrm{N}(\mathfrak{p})^d$). The character $\lambda(\mathfrak{a}) = \psi(\mathfrak{a})\mathrm{N}(\mathfrak{a})^{-d}$ has archimedean id\`ele character $\bar{z}^d$, so Damerell's theorem in Berger's normalization \cite[\S2.3]{Ber08} gives $L(h^\sigma, d) = L(0, \lambda) \in k\, \Omega_L^d$. This value is nonzero: for $d > 2$ by absolute convergence, and for $d = 2$ by the classical Hadamard--de la Vall\'ee Poussin inequality $\zeta_L(s)^3 |L(s, \psi\mathrm{N}^{-1})|^4 |L(s, (\psi\mathrm{N}^{-1})^2)| \ge 1$ for real $s > 1$ (with the same finite Euler factors omitted, since $(\psi\mathrm{N}^{-1})^2$ has nontrivial infinity type and hence $L(s, (\psi\mathrm{N}^{-1})^2)$ is regular at $s = 1$). By Proposition~\ref{prop:L-norm}(1), $L(h^\sigma, d)$ is a $k$-linear combination of entries in the holomorphic column, hence a $k$-multiple of $p_{h, \sigma}$ by~\eqref{eq:cm-endo}, proving~\eqref{eq:cm-period}.

Consequently $k(P_V) \subseteq k(t, (\Omega_L)_{L \in \mathscr{L}})$, giving $\trdeg_k k(P_V) \le 1 + |\mathscr{L}|$, while \cite[Theorem~7.3]{OAI-M} at $\ell = 2$ gives the reverse inequality.
\end{proof}

\begin{corollary}[Joint CM and Non-CM Modular Sums]
\label{cor:joint-cm-noncm}
For any finite direct sum $V$ of $\Q(-1)$ and Deligne--Scholl systems $M_{\Q}(f)$ of classical cuspidal newforms of weights $\ge 2$ (CM or non-CM, with arbitrary coefficient fields),
\[
G_\ell^\circ(V) \;=\; \MT(V)_{\Q_\ell} \quad (\text{for every prime } \ell), \qquad \trdeg_k k(P_V) \;=\; \dim \MT(V) \;=\; 1 + |\mathscr{L}| + 3 R_{\nc},
\]
where $\mathscr{L}$ is the set of distinct imaginary quadratic CM fields and $R_{\nc}$ is the number of twist-equivalence classes among all conjugates of the non-CM forms.
\end{corollary}

\begin{proof}
Both $G_\ell^\circ(V)$ and $\MT(V)$ project onto the CM torus and the non-CM group $H$ with shared Tate coordinate $s$. The derived group of each maps onto $\prod_{i=1}^{R_{\nc}} \SL_2$ and trivially to the CM torus, so both groups equal the full fiber product over the Tate coordinate (since the quotient of the fiber product by $\{1\} \times \prod \SL_2$ is isomorphic to the CM torus), of dimension $1 + |\mathscr{L}| + 3 R_{\nc}$. The determinant relations and~\eqref{eq:cm-period} give the upper bound on $\trdeg_k k(P_V)$, and \cite[Theorem~7.3]{OAI-M} gives equality.
\end{proof}

\subsection{Complete Cohomology of Scholl's Canonical Kuga--Sato Varieties}
\label{subsec:complete-ks}

\begin{theorem}[Full MTC and GPC for Complete Cohomology of Canonical Kuga--Sato Varieties]
\label{thm:complete-ks}
Let $X$ be a nonempty finite product of Scholl's canonical smooth projective Kuga--Sato varieties \cite[\S\S1--3]{Sch90} at full levels $N \ge 3$ (including compact modular curves $X(N)$). Then
\[
G_\ell^\circ\bigl(H^*(X)\bigr) \;=\; \MT\bigl(H^*(X)\bigr)_{\Q_\ell} \quad (\text{for every prime } \ell), \qquad \trdeg_k k\bigl(P_{H^*(X)}\bigr) \;=\; \dim \MT\bigl(H^*(X)\bigr).
\]
\end{theorem}

\begin{proof}
We decompose $H^*(X)$ compatibly in all three realizations (allowing a finite extension of the base number field, which leaves connected groups and period fields over $k$ unchanged). Consider a single factor $Z$ compactifying the $a$-fold fiber power $U_a$ of the universal elliptic curve over the full modular curve $Y(N)$, with boundary $B := Z \setminus U_a$ and $\dim Z = a + 1$.

\emph{Boundary.} We show that the image of Borel--Moore homology $H_i(B) \to H_i(Z)$ is generated by algebraic cycles. Extending the base field, the boundary before resolution is stratified by products of nodes and smooth multiplicative loci in the split N\'eron polygons. Over a stratum with $b$ nodes, the transverse model has equations $x_j y_j = q$ ($1 \le j \le b$, $q$ the common local parameter on the base); the blowups in \cite[\S\S2.0--2.1, \S3.0, Theorem~3.1.0]{Sch90} are the successive toric blowups of coordinate strata in this model. Along the remaining factors the smooth multiplicative coordinates are independent (using the split Tate polygon charts of \cite[proof of Theorem~3.1.0]{Sch90}, or equivalently the split multiplicative coordinates on the smooth locus together with the two fixed branch coordinates at each node in the formal neighborhood of the fiber), so over each original open stratum the preimage is stratified by that smooth multiplicative torus times the torus orbits of the resolved transverse fiber (for $a = 0$, $B$ is finite). For a split torus of dimension $e$, $H_i^{\BM} = H^{2e-i}(e)$ is pure of weight $2(2e - i) - 2e = 2e - 2i$, so the lowest weight $-i$ occurs only when $i = 2e$, generated by the fundamental class. By localization and strictness of Deligne's weight filtration \cite{Del71b}, $W_{-i} H_i(B)$ is generated by closures of strata of dimension $i/2$: inductively, subtracting classes of these closures kills the restriction to the open strata, and weight strictness lifts the remainder from the closed complement in the same weight $-i$. Since $H_i(Z)$ is pure of weight $-i$, the image of $H_i(B) \to H_i(Z)$ is generated by algebraic cycles.

By duality and localization, $\ker(H^j(Z) \to H^j(U_a))$ is a sum of Tate systems generated by these cycle classes, while the image is $W_j H^j(U_a)$ \cite[Corollaire~3.2.17]{Del71b}. Equip $H^j(Z)$ with the compatible polarization defined by the primitive Lefschetz decomposition for an ample class and the signed cup pairings (compatible across all realizations since inverse Lefschetz inverts an isomorphism on cohomology). By the Hodge--Riemann relations, this signed polarization is positive definite on all real $(j/2, j/2)$-classes $H^{j/2, j/2}(Z, \R) \supseteq \ker(H^j(Z) \to H^j(U_a))$ and hence restricts nondegenerately to the kernel, so its orthogonal complement maps isomorphically and compatibly onto $W_j H^j(U_a)$.

\emph{Interior.} Set $\mathbb{V} := R^1\pi_* \Q$ on the affine curve $Y(N)$. The Leray filtration on $H^j(U_a)$ has only $p = 0, 1$ with $p + q = j$; fiberwise multiplication by $2$ acts by $2^q$, splitting the Leray filtration compatibly. Fiberwise K\"unneth, Schur symmetrization (using permutations with cohomological signs), and the determinant pairing on $\mathbb{V}$ decompose these terms compatibly into copies of $H^p(Y(N), \Sym^b \mathbb{V})(-u)$ ($b + 2u = q$, $b, u \ge 0$). For $p = 0$, $b > 0$ vanishes by Zariski density of the congruence subgroup in $\SL_2$, while $b = 0$ contributes Tate classes from connected components.

For $p = 1$, the lowest-weight part $W_{b+1} H^1(Y(N), \Sym^b \mathbb{V})$ is precisely the parabolic system: on $U_b$ itself, the sign projector $\Pi_b$ of \cite[\S1.1]{Sch90} isolates $H^1(Y(N), \Sym^b \mathbb{V})$ in degree $b + 1$, and Scholl's restriction computation \cite[\S\S1.2--1.3, 3.1]{Sch90} identifies the image from the compactification with the parabolic system (for $b = 0$, this is the compact modular curve $H^1(X(N))$). Since the preceding projections commute with the weight filtration, we decompose $W_j H^j(U_a)$ directly without choosing splittings of mixed Eisenstein extensions. Passing to a deeper principal level $M$ divisible by both $N$ and the levels of the occurring newforms (without requiring any newform conductor to divide $N$), finitely many rational averaged translates from level $M$ span the level-$N$ invariant multiplicity space of each cuspidal representation; their correspondences are compatible across all three realizations and act on the finite-vector factor with equal multiplicity on the two archimedean Eichler--Shimura lines, identifying the parabolic system compatibly with a direct sum of rational newform systems with multiplicities.

Thus the direct sum of the factor cohomologies $H^*(Z)$ decomposes compatibly into Tate systems (including $\Q(-1)$ from an ample class, allowing all twists to be undone on connected groups and period fields, as well as trivial degree-$0$ Tate classes on connected components) and Tate twists of classical cuspidal newform systems. Corollary~\ref{cor:joint-cm-noncm} therefore yields both equalities for the direct sum of factor cohomologies. Finally, the K\"unneth formula expresses $H^*(X)$ via tensor products of factor cohomologies, while projections and sections (after finite extension) recover each factor cohomology, so both the connected groups and the period field of $H^*(X)$ agree with those of the direct sum.
\end{proof}

\section{Separation Corollaries and Non-Effectiveness of Raw Critical \texorpdfstring{$L$}{L}-Values}
\label{sec:corollaries}

\subsection{Disjointness from Lower-Dimensional Varieties, Abelian Varieties, and Baker Logarithms}
\label{subsec:sep}

\begin{theorem}[Uniform Separation from Lower-Dimensional Varieties, Abelian Varieties, and Baker Logarithms]
\label{thm:sep}
Let $f_1, \dots, f_r$ be pairwise twist-inequivalent non-CM classical normalized cuspidal Hecke newforms of weights $\kappa_i = d_i + 1 \ge 3$ ($d_i \ge 2$), and put $d_{\min} := \min_{1 \le i \le r} d_i \ge 2$. Let $\mathcal{K}_{\mathrm{low}} \subset \C$ denote the field generated over $k(\pi)$ by:
\begin{enumerate}
\item all periods of all smooth quasi-projective varieties and SNC pairs $(X, D)$ over $k$ of dimension at most $d_{\min} - 1$;
\item all periods and quasi-periods of all abelian varieties defined over $k$ (of arbitrary dimension $g \ge 1$);
\item all Baker logarithms $\log \alpha$ for $\alpha \in k^\times$.
\end{enumerate}
Then the period entries of $A_1, \dots, A_r$ generate a field of transcendence degree $3r$ over $\mathcal{K}_{\mathrm{low}}$:
\[
\trdeg_{\mathcal{K}_{\mathrm{low}}} \mathcal{K}_{\mathrm{low}}\bigl(A_1, \dots, A_r\bigr) \;=\; 3r.
\]
\end{theorem}

\begin{proof}
Any algebraic relation over $\mathcal{K}_{\mathrm{low}}$ uses only finitely many generators from~(1)--(3). Each generator in~(1) comes from $H^a(X, D)$ with $\dim X \le d_{\min} - 1$, whose Hodge--Tate indices lie in $[0, d_{\min} - 1]$ by Proposition~\ref{prop:ht-bound}; each abelian variety $A/k$ has periods from $H^1(A)$ with indices in $\{0, 1\} \subseteq [0, d_{\min} - 1]$ (as $d_{\min} \ge 2$); and each Baker logarithm $\log \alpha$ ($\alpha \in k^\times \setminus \{1\}$) comes from $H^1(\G_m, \{1, \alpha\})$ with indices in $\{0, 1\} \subseteq [0, d_{\min} - 1]$. Applying Proposition~\ref{prop:adj-sep} yields $\trdeg_{\mathcal{K}_{\mathrm{low}}} \mathcal{K}_{\mathrm{low}}(A_1, \dots, A_r) = 3r$.
\end{proof}

\begin{remark}[Necessity of weight $\kappa \ge 3$ and consequence for Ramanujan's $\Delta$]
\label{rem:weight3}
The hypothesis $\kappa_i \ge 3$ ($d_i \ge 2$) is sharp for~(2): for $\kappa_i = 2$, $M_{\Q}(f_i) = H^1(A_{f_i})$ is the cohomology of a modular abelian variety over $\Q$, so its periods lie in the abelian period field of~(2). For Ramanujan's $\Delta$ ($\kappa = 12$, $d = 11$), Theorem~\ref{thm:sep} shows that $L(\Delta, 1), L(\Delta, 2), \eta_\Delta^+$ are algebraically independent over the field generated by $\pi$, all periods of all smooth quasi-projective varieties and SNC pairs over $k$ of dimension $\le 10$, all abelian varieties of all dimensions, and all Baker logarithms $\log \alpha$ ($\alpha \in k^\times$).
\end{remark}

\subsection{Exact Non-Effectiveness of Raw Critical \texorpdfstring{$L$}{L}-Values of Higher-Weight Modular Forms}
\label{subsec:raw-L}

\begin{theorem}[Non-Effectiveness of Raw Critical $L$-Values $L(f, j)$ for $1 \le j \le \kappa - 2$]
\label{thm:raw-L}
Let $f \in S_\kappa(\Gamma_1(N))$ be a non-CM normalized cuspidal Hecke newform of weight $\kappa = d + 1 \ge 3$. For every integer $j \in \{1, \dots, d\}$ with $L(f, j) \neq 0$:
\begin{enumerate}
\item The normalized period $t^{d - j} L(f, j) = (2\pi i)^{\kappa - 1 - j} L(f, j)$ belongs to $\PP$ and has exact Wan semialgebraic volume degree $\degWan(t^{d - j} L(f, j)) = d + 1 = \kappa$.
\item For every $1 \le j \le d - 1$ (i.e., $1 \le j \le \kappa - 2$) with $L(f, j) \neq 0$, the raw critical value $L(f, j)$ is not an effective Kontsevich--Zagier period: $L(f, j) \notin \PP$.
\item For Ramanujan's $\Delta \in S_{12}(\SL_2(\Z))$, for every positive integer $m \ge 1$ we have $L(\Delta, m) \in \PP \iff m \ge 11$, with $\degWan(L(\Delta, 11)) = 12$ (Corollary~\ref{cor:delta}(2)).
\end{enumerate}
\end{theorem}

\begin{proof}
Fix $1 \le j \le d$ with $L(f, j) \neq 0$. By Proposition~\ref{prop:L-norm}(1), $t^{d - j} L(f, j)$ is a nonzero $k$-linear combination of the first-column entries of $A_f$, hence a nonzero matrix coefficient of $s^0 \otimes \Sym^1(B_f)$ ($b = 0$, $a_f = 1$). Theorem~\ref{thm:exact-wan} gives $t^{d - j} L(f, j) \in \PP$ with $\degWan(t^{d - j} L(f, j)) = 1 + d = \kappa$. Dividing by $t^{d - j}$ shows that $L(f, j)$ is a nonzero matrix coefficient of $s^{-(d - j)} \otimes \Sym^1(B_f)$ with $b = -(d - j)$; when $1 \le j \le d - 1$, $b \le -1 < 0$, so Theorem~\ref{thm:exact-wan} and Lemma~\ref{lem:extreme-weights} force $L(f, j) \notin \PP$. Part~(3) follows directly from Corollary~\ref{cor:delta}(2).
\end{proof}

\section{Discussion}
\label{sec:discussion}

Our results resolve the internal effective-period classification and minimal integration-dimension questions raised in \cite{KZ01,Wan11} across the algebraic closure $K^{\alg}$ of the period field of $2\pi i$ and arbitrary twist-inequivalent non-CM normalized cuspidal newforms of weights $\ge 2$---proving $1/\pi \notin \PP$, $\pi^{u/v} \notin \Frac(\PP)$ ($u/v \in \Q \setminus \Z$), $\degWan(\pi^n) = n + 1$ ($n \ge 0$), non-effectiveness of normalized real-coefficient non-CM Petersson norms $\langle f, f \rangle \notin \PP$, and $\trdeg(\FF_m/\FF_{m-1}) = \infty$ ($m \ge 2$). Combining our critical-range exclusions with Rogers \cite{Rog13} further classifies every positive integer special value $L(\Delta, m)$ ($m \ge 1$): $L(\Delta, m) \in \PP \iff m \ge 11$ (without claiming that the non-critical values $m \ge 12$ lie in $K^{\alg}$). Simultaneously, Theorems~\ref{thm:main4}--\ref{thm:main5} settle both the full Mumford--Tate Conjecture and the Mumford--Tate numerical form of Grothendieck's Period Conjecture for normalized cuspidal classical newforms of weights $\ge 2$ and finite products of Scholl's canonical Kuga--Sato varieties at full levels $N \ge 3$.

Equally clear is where the present mechanism stops. Connected-fiber orbit descent (Lemmas~\ref{lem:connected-kernel}--\ref{lem:orbit-descent}) and extreme Hodge--Tate weights (Lemma~\ref{lem:extreme-weights}) rely specifically on the modular-and-Tate group structure $H$ with its Tate section and simply connected derived group (for an arbitrary compatible system, even $\Q(-2)$ has field $k(t^2)$ admitting the effective period $t \notin k(t^2)$ algebraic over it). Moreover, our method operates on complex numbers algebraic over $K$. For classical exponential periods, Long and Le~Blanc \cite[Proposition~8.1]{LL26} recently proved by relative Schanuel methods that $e = \exp(1)$ is transcendental over $\overline{\Frac(\PP)}$ (and hence $e \notin \Frac(\PP)$ and $e \notin K^{\alg}$). By contrast, Euler's constant $\gamma$---whose irrationality itself remains open---is neither known to lie in $K^{\alg}$ nor ruled out of $\Frac(\PP)$ by either approach. Likewise, while Theorem~\ref{thm:exact-wan} determines $\degWan$ on $k[t, (A_i)_i]$ and Rogers \cite{Rog13} places all non-critical values $L(\Delta, m)$ ($m \ge 12$) inside $\PP$, the exact minimal volume dimensions of non-critical modular $L$-values and the extension of our modular results to higher-rank automorphic motives remain open. We highlight three concrete directions.

\smallskip
\begin{openquestion}[Euler's constant and irregular realizations]
\label{oq:exp}
Can the Hodge--Tate positivity and orbit-descent framework be extended to irregular de Rham realizations (exponential motives) to prove $\gamma \notin \Frac(\PP)$ (and give a Hodge--Tate alternative to \cite[Proposition~8.1]{LL26} for $e \notin \Frac(\PP)$)?
\end{openquestion}

\smallskip
Motivated by the mixed modular extension structure of non-critical Eichler--Shimura values and the exact critical threshold $\degWan(L(\Delta, 11)) = 12$ in Corollary~\ref{cor:delta}, we propose:

\smallskip
\begin{conjecture}[Exact Wan degree of non-critical values $L(\Delta, m)$ for $m \ge 12$]
\label{conj:noncrit-wan}
For every integer $m \ge 12$, the non-critical special value $L(\Delta, m) \in \PP$ has exact Wan semialgebraic volume degree $\degWan(L(\Delta, m)) = m + 1$.
\end{conjecture}

\smallskip
\begin{openquestion}[Higher-rank Siegel and Hilbert automorphic motives]
\label{oq:siegel}
Do the full Mumford--Tate Conjecture, the Mumford--Tate numerical form of Grothendieck's Period Conjecture, and the three-tier effective-period classification of Theorem~\ref{thm:main1} extend to regular non-endoscopic genus-$2$ Siegel modular forms (assuming full symplectic similitude monodromy $\mathrm{GSp}_4$ and four distinct Hodge--Tate weights) and to Hilbert modular cusp forms over totally real fields?
\end{openquestion}

\section*{Acknowledgments}

This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\appendix

\section{Line-Bundle Suspension Realization of Quasi-Projective SNC Pairs}
\label{app:suspension}

We give the complete five-step proof of Proposition~\ref{prop:suspension}, realizing $H^a(X, D)$ for any smooth quasi-projective $n$-fold $X$ and strict normal crossings divisor $D = \bigcup_{j=1}^c D_j$ over a number field $L$ as a compatible direct summand $\epsilon H^{a+c}(R)(c)$ of a smooth quasi-projective variety $R$ of dimension $n + c$ over $L$.

\begin{proof}[Proof of Proposition~\ref{prop:suspension}]
The case $c = 0$ is immediate ($R = X$, $\epsilon = \id$). Assume $c \ge 1$. For each $1 \le j \le c$, let $\sigma_j \in H^0(X, \mathcal{O}_X(D_j))$ be the canonical global section cutting out $D_j$ with simple zeros. Inside the total space of the algebraic vector bundle $E := \bigoplus_{j=1}^c (\mathcal{O}_X \oplus \mathcal{O}_X(D_j))$ over $X$, with local fiber coordinates $(u_j, v_j)$ where $u_j$ is a coordinate on $\mathcal{O}_X$ and $v_j$ is a coordinate on $\mathcal{O}_X(D_j)$, define the closed subvariety
\[
R \;:=\; \bigl\{(x;\, (u_j, v_j)_{j=1}^c) \in \Tot(E) \;:\; u_j v_j = \sigma_j(x) \text{ for all } 1 \le j \le c\bigr\} \;\xrightarrow{\;\pi\;}\; X.
\]

\emph{Step~1 (Smoothness and divisors).} Near any geometric point $x_0 \in X$, after relabeling suppose $x_0 \in D_j$ for $1 \le j \le m$ and $x_0 \notin D_j$ for $m < j \le c$. Trivializing each $\mathcal{O}_X(D_j)$ in a Zariski neighborhood of $x_0$, the strict normal crossings hypothesis supplies local regular coordinates $(z_1, \dots, z_m, w_1, \dots, w_{n-m})$ on $X$ with $\sigma_j = z_j$ for $1 \le j \le m$, while $\sigma_j$ is invertible for $j > m$. The equations $u_j v_j = z_j$ ($1 \le j \le m$) eliminate $z_1, \dots, z_m$ smoothly in terms of $(u_1, v_1, \dots, u_m, v_m)$, while $u_j v_j = \sigma_j$ ($j > m$) defines a smooth $\G_m$-fiber. Hence $R$ is smooth and quasi-projective of dimension $n + c$ over $L$. Define on $R$ the smooth divisors $F_j := \{v_j = 0\}$ and $H_j := \{u_j = 0\}$ ($1 \le j \le c$), and put $F := \bigcup_{j=1}^c F_j$, $H_{\mathrm{div}} := \bigcup_{j=1}^c H_j$, and $U := R \setminus H_{\mathrm{div}}$. In the local coordinates above, $F_j = \{v_j = 0\}$ and $H_j = \{u_j = 0\}$ for $1 \le j \le m$ (and both are empty over $x_0$ for $j > m$), so $F \cup H_{\mathrm{div}}$ is a strict normal crossings divisor on $R$.

\emph{Step~2 (Compatible retraction idempotents).} For each $1 \le j \le c$, define a morphism $e_j : R \to R$ over $X$ replacing $(u_j, v_j)$ with $(1, \sigma_j(x))$ and leaving $(u_i, v_i)$ ($i \neq j$) unchanged. Clearly $e_j(R) \subseteq R$, $e_j \circ e_j = e_j$, $e_i \circ e_j = e_j \circ e_i$, and $e_j(F_i) \subseteq F_i$ for all $i, j$ (when $i = j$, $v_j = 0$ implies $\sigma_j(x) = u_j v_j = 0$, so $(1, \sigma_j(x)) = (1, 0) \in F_j$). Hence the commuting morphisms $e_j$ induce compatible endomorphisms $e_j^*$ on Betti, algebraic de Rham, and $2$-adic \'etale cohomology of $R$, of every stratum $F_I := \bigcap_{j \in I} F_j$, of $(R, F)$, and of $(U, F \cap U)$. Set
\[
\epsilon \;:=\; \prod_{j=1}^c (\id - e_j^*),
\]
a compatible idempotent projector in all three realizations.

\emph{Step~3 (Eliminating $F$ under $\epsilon$).} For every nonempty $I \subseteq \{1, \dots, c\}$, pick $j_0 \in I$. On the smooth stratum $F_I$, we have $v_{j_0} = 0$ and $\sigma_{j_0}(x) = 0$, while $u_{j_0}$ varies freely over $\A^1$ independently of the other coordinates. Thus $F_I \cong \widetilde{F}_I \times \A^1_{u_{j_0}}$ where $\widetilde{F}_I := F_I \cap \{u_{j_0} = 1\}$, and $e_{j_0}|_{F_I}$ is projection onto $u_{j_0} = 1$. By $\A^1$-homotopy invariance across all three realizations, $e_{j_0}^* = \id$ on $H^*(F_I)$, so $(\id - e_{j_0}^*)$ annihilates $H^*(F_I)$ and therefore $\epsilon H^*(F_I) = 0$ in every degree. By the Mayer--Vietoris closed-cover spectral sequence $E_1^{p, q} = \bigoplus_{|I|=p+1} H^q(F_I) \Rightarrow H^{p+q}(F)$ (whose differentials commute with $e_j^*$), we obtain $\epsilon H^q(F) = 0$ for every $q \ge 0$. Applying the exact functor $\epsilon$ to the long exact sequence of $(R, F)$ yields a compatible isomorphism
\[
\epsilon H^{a+c}(R, F) \;\xrightarrow{\;\sim\;}\; \epsilon H^{a+c}(R).
\]

\emph{Step~4 (Removing $H_{\mathrm{div}}$ by line-bundle zero-section purity).} For $0 \le m \le c$, set $R_m := R \setminus \bigcup_{j=1}^m H_j$ (so $R_0 = R$ and $R_c = U$) and $F^{(m)} := F \cap R_m$. We show that restriction induces a compatible isomorphism $H^q(R_{m-1}, F^{(m-1)}) \xrightarrow{\sim} H^q(R_m, F^{(m)})$ for every $1 \le m \le c$ and $q \ge 0$. The closed complement $H_m^\circ := H_m \cap R_{m-1} = \{u_m = 0\} \subset R_{m-1}$ is a smooth divisor meeting every smooth stratum $F_I^{(m-1)} := F_I \cap R_{m-1}$ transversely. On $H_m^\circ$, $u_m = 0$ forces $\sigma_m(x) = 0$ ($x \in D_m$) while $v_m$ ranges freely in the fiber of $\mathcal{O}_{D_m}(D_m)$. Thus forgetting $v_m$ exhibits $H_m^\circ$ as the total space of a line bundle $L_m \to Z_m$ over the smooth zero section $Z_m := H_m^\circ \cap F_m = \{u_m = v_m = 0\} \subset R_{m-1}$, and for every $I \subseteq \{1, \dots, c\} \setminus \{m\}$ we have $H_m^\circ \cap F_I^{(m-1)} = L_m|_{Z_m \cap F_I}$ with zero section $H_m^\circ \cap F_{I \cup \{m\}}^{(m-1)} = Z_m \cap F_I$. By line-bundle homotopy invariance across all three realizations, zero-section restriction $H^*(H_m^\circ \cap F_I^{(m-1)}) \xrightarrow{\sim} H^*(H_m^\circ \cap F_{I \cup \{m\}}^{(m-1)})$ is an isomorphism for every $I \not\ni m$. By purity for the smooth codimension-$1$ subvarieties $H_m^\circ \cap F_J^{(m-1)} \subset F_J^{(m-1)}$ (shifting degree by $2$ and twisting by $\Q(-1)$) and functoriality of purity under transverse closed immersions, restriction on cohomology with supports
\[
H^*_{H_m^\circ \cap F_I^{(m-1)}}\bigl(F_I^{(m-1)}\bigr) \;\xrightarrow{\;\sim\;}\; H^*_{H_m^\circ \cap F_{I \cup \{m\}}^{(m-1)}}\bigl(F_{I \cup \{m\}}^{(m-1)}\bigr)
\]
is an isomorphism for every $I \not\ni m$. In the closed-cover spectral sequence for $H^*_{H_m^\circ}(R_{m-1}, F^{(m-1)})$ with $E_1^{p, q} = \bigoplus_{|J|=p} H^q_{H_m^\circ \cap F_J^{(m-1)}}(F_J^{(m-1)})$ (including $J = \emptyset$, $F_\emptyset = R_{m-1}$), filtering by $|J \setminus \{m\}|$ splits the associated graded of $(E_1^{\bullet, q}, d_1)$ into acyclic two-term complexes, forcing $E_2^{p, q} = 0$ and $H^q_{H_m^\circ}(R_{m-1}, F^{(m-1)}) = 0$ for all $q$. By localization, restriction $H^q(R_{m-1}, F^{(m-1)}) \xrightarrow{\sim} H^q(R_m, F^{(m)})$ is an isomorphism for each $m = 1, \dots, c$; composing gives a compatible isomorphism $H^{a+c}(R, F) \xrightarrow{\sim} H^{a+c}(U, F \cap U)$.

\emph{Step~5 (K\"unneth identification on $U$).} On $U = \{u_1 \cdots u_c \neq 0\}$, $v_j = \sigma_j(x)/u_j$ solves uniquely for $v_1, \dots, v_c$, yielding an isomorphism $(U, F \cap U) \xrightarrow{\sim} (X, D) \times \G_m^c$ under which $e_j$ sets the $j$-th $\G_m$-coordinate to $1$. By the K\"unneth formula, $\id - e_j^*$ kills $H^0(\G_m)$ and fixes $H^1(\G_m) = \Q(-1)$ in each factor, giving $\epsilon H^{a+c}(U, F \cap U) \xrightarrow{\sim} H^a(X, D)(-c)$. Combining Steps~3--5 yields the compatible isomorphism $\epsilon H^{a+c}(R)(c) \xrightarrow{\sim} H^a(X, D)$ across all three realizations. (Equivalently, without positive Tate twists in the input category, applying \cite[Theorem~7.3]{OAI-M} to the untwisted summand $\epsilon H^{a+c}(R) \oplus \Q(-1)$ and dividing the untwisted inverse comparison by $t^c$ reproduces the exact comparison of $H^a(X, D)$ with $g$-action multiplied by $s^{-c}$.)
\end{proof}

\section{Algebraic \v{C}ech--de Rham Integration via Nash Tubular Projections}
\label{app:nash}

We give the complete self-contained proof of Lemma~\ref{lem:upper-vol}, realizing the absolute values $|\operatorname{Re}(z)|$ and $|\operatorname{Im}(z)|$ of the real and imaginary parts of every entry $z$ of $P_{H^d(Y)}$ (including second-kind quasi-periods) and of every polynomial $z$ with coefficients in $k$ in such entries and in integrals of bounded $k_{\R}$-semialgebraic functions on compact $k_{\R}$-semialgebraic domains---when nonzero---each as the $(D + 1)$-dimensional volume of a single bounded $k_{\R}$-semialgebraic set in $\R^{D + 1}$, where $D$ is the maximum monomial cost (yielding the upper bound $\degWan(z) \le D + 1$).

\begin{proof}[Proof of Lemma~\ref{lem:upper-vol}]
To handle arbitrary algebraic de Rham classes (including classes of the second kind, avoiding any restriction on how a Betti cycle meets a polar divisor of a single representative), represent an algebraic de Rham class on the smooth projective variety $Y$ by a \v{C}ech--de Rham cocycle for a finite affine open cover of $Y$ over $k$. All finite intersections of opens in the cover are affine since $Y$ is separated; a component in \v{C}ech degree $p$ is a regular algebraic $(d - p)$-form on a $(p + 1)$-fold intersection. The algebraic de Rham comparison \cite{Gro66} is computed by analytification and integration.

Embed $Y(\C)$ as a compact smooth semialgebraic real submanifold of Euclidean space, for instance via a projective embedding followed by the Veronese-Hermitian map $[z] \mapsto z z^*/(z^* z)$ into Hermitian matrices. By the tubular neighborhood theorem and compactness, there exists a positive rational radius within which nearest-point projection onto this submanifold is unique and smooth. Its graph is semialgebraic over $k_{\R}$ by the nearest-point minimization condition and quantifier elimination, so the projection and all of its derivatives are semialgebraic on the tube.

Represent the desired Betti homology class by a finite singular cycle with rational coefficients. After sufficiently fine common barycentric subdivision, replace each simplex in the ambient Euclidean space by its affine interpolation through nearby rational vertices, choosing identical approximations on common faces (including faces identified in boundary cancellations). By uniform continuity on the finite collection of original simplices, this approximation can be made arbitrarily close so that the straight-line homotopy remains inside the tubular neighborhood; projecting onto $Y(\C)$ gives a homology between the original subdivided cycle and a cycle of smooth semialgebraic simplices (each extending smoothly to a neighborhood of its closed domain). Subdivide once more as needed so that the image of every simplex lies inside a single open set of the affine cover.

Consider the total complex of smooth singular chains on finite intersections of the cover, augmented to chains small for the cover. Horizontally, over each small simplex, the augmented complex is the exact augmented simplex complex on the nonempty set of cover indices containing its image; hence our small cycle lifts to a total cycle (assigning an open to each simplex and inductively filling the horizontal cycles produced by the vertical boundary, using only faces of the chosen simplices and rational linear combinations). In bidegree $(p, d - p)$, pair with the corresponding component of the algebraic \v{C}ech--de Rham cocycle. By Stokes's theorem and compatibility with restriction, this reproduces the standard comparison pairing. Because each closed $(d - p)$-simplex maps into a compact subset of the corresponding affine intersection, the pullback of the regular $(d - p)$-form has bounded semialgebraic real and imaginary coefficients. Summing over the finitely many simplices proves the first assertion; compatible inclusions and projections have algebraic matrices, proving the summand assertion.

To multiply integrals, take Cartesian products of their domains \emph{before} introducing any volume coordinate: by Fubini's theorem, the real variable counts add. Separate real and imaginary parts, and pad lower-dimensional terms by unit intervals. For each real linear combination of total monomial cost at most $D$, absorb real algebraic coefficients into the bounded semialgebraic integrands, take the subgraphs of the positive and negative parts, and translate the bounded sets apart within each sign. This expresses the real (or imaginary) part as a difference of two bounded semialgebraic volumes in $\R^{D + 1}$.

Finally, apply Viu-Sos's cube-subtraction argument \cite[\S3]{VS15}. Swapping signs if needed so the first volume strictly exceeds the second (ignoring a zero difference), choose a sufficiently fine rational cubical grid in $\R^{D + 1}$ so that strictly more grid cubes lie entirely inside the first set than intersect the second (possible because bounded semialgebraic sets have measure-zero boundary, so inner and outer grid volumes converge to the true volume). Partition the second set into half-open grid pieces and translate each piece by a rational translation into a distinct full interior cube of the first set. Deleting these disjoint translated pieces realizes the difference as the volume of a single bounded $k_{\R}$-semialgebraic set in $\R^{D + 1}$ (taking its closure does not alter Lebesgue measure). This proves that the Wan degree is at most $D + 1$.
\end{proof}


\begin{thebibliography}{OAI-MT}
\emergencystretch=1em

\bibitem[AL70]{AL70}
A.~O.~L. Atkin and J.~Lehner, \emph{Hecke operators on $\Gamma_0(m)$}, Math.\ Ann.\ \textbf{185} (1970), 134--160.

\bibitem[And04]{And04}
Y.~Andr\'e, \emph{Une introduction aux motifs (motifs purs, motifs mixtes, p\'eriodes)}, Panoramas et Synth\`eses \textbf{17}, Soc.\ Math.\ France, Paris, 2004.

\bibitem[Ayo15]{Ayo15}
J.~Ayoub, \emph{Une version relative de la conjecture des p\'eriodes de Kontsevich--Zagier}, S\'eminaire Bourbaki, Exp.\ 1094, Ast\'erisque \textbf{380} (2016), 329--368.

\bibitem[BB03]{BB03}
P.~Belkale and P.~Brosnan, \emph{Periods and Igusa local zeta functions}, Int.\ Math.\ Res.\ Not.\ \textbf{2003}, no.~49, 2655--2670.

\bibitem[BCR98]{BCR98}
J.~Bochnak, M.~Coste, and M.-F. Roy, \emph{Real Algebraic Geometry}, Ergeb.\ Math.\ Grenzgeb.\ (3) \textbf{36}, Springer, Berlin, 1998.

\bibitem[BD15]{BD15}
J.~Bella\"iche and S.~Dasgupta, \emph{The $p$-adic $L$-functions of evil Eisenstein series}, Compos.\ Math.\ \textbf{151} (2015), 999--1040.

\bibitem[Bei12]{Bei12}
A.~Beilinson, \emph{$p$-adic periods and derived de Rham cohomology}, J.\ Amer.\ Math.\ Soc.\ \textbf{25} (2012), 715--738.

\bibitem[Ber08]{Ber08}
T.~Berger, \emph{Denominators of Eisenstein cohomology classes for $\mathrm{GL}_2$ over imaginary quadratic fields}, Manuscripta Math.\ \textbf{125} (2008), 427--470.

\bibitem[BH06]{BH06}
C.~J. Bushnell and G.~Henniart, \emph{The Local Langlands Conjecture for $\mathrm{GL}(2)$}, Grundlehren Math.\ Wiss.\ \textbf{335}, Springer, Berlin, 2006.

\bibitem[Bro14]{Bro14}
F.~Brown, \emph{Motivic periods and $\mathbb{P}^1 \setminus \{0, 1, \infty\}$}, in \emph{Proceedings of the International Congress of Mathematicians, Seoul 2014}, Vol.\ II, Kyung Moon Sa, Seoul, 2014, pp.~295--318.

\bibitem[Che22]{Che22}
S.-Y. Chen, \emph{Algebraicity of ratios of Rankin--Selberg $L$-functions and applications to Deligne's conjecture}, \href{https://arxiv.org/abs/2205.15382v4}{arXiv:2205.15382v4}, 2022.

\bibitem[Del68]{Del68}
P.~Deligne, \emph{Formes modulaires et repr\'esentations $\ell$-adiques}, S\'eminaire Bourbaki, Exp.\ 355 (1968/69), Lecture Notes in Math.\ \textbf{179}, Springer, 1971, pp.~139--172.

\bibitem[Del71]{Del71}
P.~Deligne, \emph{Travaux de Shimura}, S\'eminaire Bourbaki, Exp.\ 389 (1970/71), Lecture Notes in Math.\ \textbf{244}, Springer, 1971, pp.~123--165.

\bibitem[Del71b]{Del71b}
P.~Deligne, \emph{Th\'eorie de Hodge. II}, Publ.\ Math.\ Inst.\ Hautes \'Etudes Sci.\ \textbf{40} (1971), 5--57; and \emph{Th\'eorie de Hodge. III}, ibid.\ \textbf{44} (1974), 5--77.

\bibitem[Del74]{Del74}
P.~Deligne, \emph{La conjecture de Weil. I}, Publ.\ Math.\ Inst.\ Hautes \'Etudes Sci.\ \textbf{43} (1974), 273--307.

\bibitem[Del82]{Del82}
P.~Deligne, \emph{Hodge cycles on abelian varieties} (notes by J.~S. Milne), in \emph{Hodge Cycles, Motives, and Shimura Varieties}, Lecture Notes in Math.\ \textbf{900}, Springer, 1982, pp.~9--100.

\bibitem[Fal88]{Fal88}
G.~Faltings, \emph{$p$-adic Hodge theory}, J.\ Amer.\ Math.\ Soc.\ \textbf{1} (1988), 255--299.

\bibitem[Fal89]{Fal89}
G.~Faltings, \emph{Crystalline cohomology and $p$-adic Galois-representations}, in \emph{Algebraic Analysis, Geometry and Number Theory}, Johns Hopkins Univ.\ Press, Baltimore, 1989, pp.~25--80.

\bibitem[Gro66]{Gro66}
A.~Grothendieck, \emph{On the de Rham cohomology of algebraic varieties}, Publ.\ Math.\ Inst.\ Hautes \'Etudes Sci.\ \textbf{29} (1966), 95--103.

\bibitem[Hab83]{Hab83}
K.~Haberland, \emph{Perioden von Modulformen einer Variabler und Gruppencohomologie. I, II, III}, Math.\ Nachr.\ \textbf{112} (1983), 245--315.

\bibitem[Hen82]{Hen82}
G.~Henniart, \emph{Repr\'esentations $\ell$-adiques ab\'eliennes}, in \emph{S\'eminaire de Th\'eorie des Nombres, Paris 1980--81}, Progr.\ Math.\ \textbf{22}, Birkh\"auser, Boston, 1982, pp.~107--126.

\bibitem[HMS17]{HMS17}
A.~Huber and S.~M\"uller-Stach, \emph{Periods and Nori Motives}, Ergeb.\ Math.\ Grenzgeb.\ (3) \textbf{65}, Springer, Cham, 2017.

\bibitem[KZ01]{KZ01}
M.~Kontsevich and D.~Zagier, \emph{Periods}, in \emph{Mathematics Unlimited---2001 and Beyond}, Springer, Berlin, 2001, pp.~771--808.

\bibitem[Li75]{Li75}
W.-C.~W. Li, \emph{Newforms and functional equations}, Math.\ Ann.\ \textbf{212} (1975), 285--315.

\bibitem[LL26]{LL26}
C.~D. Long and A.-A. Le~Blanc, \emph{A relative Schanuel theorem over fields of periods}, Hexagon Math preprint, December 2026, \url{https://hexagonmath.org/2612.01535}

\bibitem[Loe17]{Loe17}
D.~Loeffler, \emph{Images of adelic Galois representations for modular forms}, Glasg.\ Math.\ J.\ \textbf{59} (2017), 11--25.

\bibitem[LZ19]{LZ19}
D.~Loeffler and S.~L. Zerbes, \emph{Iwasawa theory for the symmetric square of a modular form}, J.\ Reine Angew.\ Math.\ \textbf{752} (2019), 179--210.

\bibitem[Man73]{Man73}
Yu.~I. Manin, \emph{Periods of parabolic forms and $p$-adic Hecke series}, Mat.\ Sb.\ (N.S.) \textbf{92 (134)} (1973), 378--401.

\bibitem[Mom81]{Mom81}
F.~Momose, \emph{On the $\ell$-adic representations attached to modular forms}, J.\ Fac.\ Sci.\ Univ.\ Tokyo Sect.\ IA Math.\ \textbf{28} (1981), 89--109.

\bibitem[OAI-M]{OAI-M}
OpenAI, \emph{Monodromy and algebraic relations among periods}, OpenAI Math Release preprint, December 2026, \url{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/preprints/Monodromy-and-algebraic-relations-among-periods-December-11-2026/paper.pdf}

\bibitem[OAI-MT]{OAI-MT}
OpenAI, \emph{The Mumford--Tate conjecture for abelian varieties}, OpenAI Math Release preprint, December 2026, \url{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/preprints/The-Mumford-Tate-conjecture-for-abelian-varieties-December-11-2026/paper.pdf}

\bibitem[Rib76]{Rib76}
K.~A. Ribet, \emph{Galois action on division points of abelian varieties with real multiplications}, Amer.\ J.\ Math.\ \textbf{98} (1976), 751--804.

\bibitem[Rib80]{Rib80}
K.~A. Ribet, \emph{Twists of modular forms and endomorphisms of abelian varieties}, Math.\ Ann.\ \textbf{253} (1980), 43--62.

\bibitem[Rib85]{Rib85}
K.~A. Ribet, \emph{On $\ell$-adic representations attached to modular forms. II}, Glasg.\ Math.\ J.\ \textbf{27} (1985), 185--194.

\bibitem[Rog13]{Rog13}
M.~Rogers, \emph{Identities for the Ramanujan zeta function}, \href{https://arxiv.org/abs/1210.1942v2}{arXiv:1210.1942v2}, 2013.

\bibitem[Ros24]{Ros24}
E.~Ross, \emph{Newspaces with nebentypus: an explicit dimension formula and classification of trivial newspaces}, \href{https://arxiv.org/abs/2407.08881v2}{arXiv:2407.08881v2}, 2024.

\bibitem[Sch90]{Sch90}
A.~J. Scholl, \emph{Motives for modular forms}, Invent.\ Math.\ \textbf{100} (1990), 419--430.

\bibitem[Ser68]{Ser68}
J.-P. Serre, \emph{Abelian $\ell$-Adic Representations and Elliptic Curves}, W.~A. Benjamin, New York, 1968.

\bibitem[Shi76]{Shi76}
G.~Shimura, \emph{The special values of the zeta functions associated with cusp forms}, Comm.\ Pure Appl.\ Math.\ \textbf{29} (1976), 783--804.

\bibitem[Shi77]{Shi77}
G.~Shimura, \emph{On the periods of modular forms}, Math.\ Ann.\ \textbf{229} (1977), 211--221.

\bibitem[Sta26]{Sta26}
M.~Stander, \emph{Gamma values and the ring of ordinary periods}, Hexagon preprint \texttt{2612.01784v1}, December~13, 2026.

\bibitem[Stu80]{Stu80}
J.~Sturm, \emph{Special values of zeta functions, and Eisenstein series of half integral weight}, Amer.\ J.\ Math.\ \textbf{102} (1980), 219--240.

\bibitem[Tsu99]{Tsu99}
T.~Tsuji, \emph{$p$-adic \'etale cohomology and crystalline cohomology in the semi-stable reduction case}, Invent.\ Math.\ \textbf{137} (1999), 233--411.

\bibitem[TZ10]{TZ10}
K.~Tent and M.~Ziegler, \emph{Computable functions of reals}, M\"unster J.\ Math.\ \textbf{3} (2010), 43--66.

\bibitem[VS15]{VS15}
J.~Viu-Sos, \emph{A semi-canonical reduction for periods of Kontsevich--Zagier}, \href{https://arxiv.org/abs/1509.01097}{arXiv:1509.01097}, 2015.

\bibitem[Wal06]{Wal06}
M.~Waldschmidt, \emph{Transcendence of periods: the state of the art}, Pure Appl.\ Math.\ Q.\ \textbf{2} (2006), no.~2, 435--463.

\bibitem[Wan11]{Wan11}
J.~Wan, \emph{Degrees of periods}, \href{https://arxiv.org/abs/1102.2273}{arXiv:1102.2273}, 2011.

\bibitem[WP26]{WP26}
P.~Wu and Q.~Peng, \emph{2-Adic $\mathrm{GSp}_4$ monodromy, algebraic independence of mirror quintic Calabi--Yau periods over curve periods, and explicit Pad\'e bounds}, Zenodo preprint, December 13, 2026,\\ \url{https://doi.org/10.5281/zenodo.25146212}

\bibitem[Yos08]{Yos08}
M.~Yoshinaga, \emph{Periods and elementary real numbers}, \href{https://arxiv.org/abs/0805.0349}{arXiv:0805.0349}, 2008.

\bibitem[ZY26]{ZY26}
Y.~Zhang and Y.~Yang, \emph{Gamma values and the ring of periods}, Hexagon preprint \texttt{2612.01737v1}, December~13, 2026.

\end{thebibliography}
\end{document}